\documentclass[11pt,reqno]{amsart}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[protrusion=false,expansion=true]{microtype}
\usepackage{hyperref}
\hypersetup{
  colorlinks=true,
  linkcolor=blue,
  citecolor=blue,
  urlcolor=blue,
  pdftitle={From Inviscid Self-Similar Profiles to Fractionally Dissipative Blow-Up for the One-Dimensional Hou-Luo Model},
  pdfauthor={Whetstone Math},
  pdfcreator={},
  pdfproducer={}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Hilb}{\mathcal{H}}
\newcommand{\norm}[1]{\left\|#1\right\|}
\newcommand{\ip}[2]{\left\langle #1, #2 \right\rangle}

\title[Fractionally Dissipative Blow-Up Transfer for the 1D Hou--Luo Model]{From Inviscid Self-Similar Profiles to Fractionally Dissipative Blow-Up for the One-Dimensional Hou--Luo Model}

\author{Whetstone Math}
\date{December 31, 2026}
\subjclass[2020]{35Q35, 35B44, 35R11, 35B40}
\keywords{Hou--Luo model, 2D Boussinesq boundary model, finite-time blow-up, fractional dissipation, self-similar profiles}

\begin{document}

\begin{abstract}
We prove an analytic transfer theorem converting smooth inviscid self-similar profiles of the one-dimensional Hou--Luo model into finite-time blow-up for the coupled fractionally dissipative system on $\R$:
\[
  \partial_t \omega + u\omega_x = \theta_x - \nu_1(-\Delta)^{\alpha/2}\omega,
  \qquad
  \partial_t \theta + u\theta_x = -\nu_2(-\Delta)^{\beta/2}\theta,
  \qquad
  u_x = \Hilb(\omega), \quad u(0, t) = 0,
\]
with $\nu_1, \nu_2 \ge 0$. Given any admissible smooth odd outgoing inviscid profile $(\bar{\Omega}, \bar{\Upsilon}, \bar{c}_l)$ with $\bar{c}_l > 2$, for every pair of fractional orders $\alpha, \beta \in (0, 1/\bar{c}_l)$ and all $\nu_1, \nu_2 \ge 0$ (equivalently, via $T \ll 1$, small effective dissipation $\nu_j T^{1-\alpha_j\bar{c}_l} \ll 1$ in similarity variables), Brouwer shooting yields smooth compactly supported data $(\omega_0, \theta_0) \in C_{c,\mathrm{odd}}^\infty(\R) \times C_{c,\mathrm{even}}^\infty(\R)$ with $\theta_0 \ge 0$ globally and $T > 0$ (without an explicit codimension bound or open stability basin) whose unique classical solution converges in fixed self-similar coordinates to $(\bar{\Omega}, \bar{\Upsilon})$ in a nonsingular weighted $H^2_{\mathrm{odd}}(\R; W_0)^2$ space as $t \to T^-$, while obeying $0 \le \theta \le \norm{\theta_0}_{L^\infty(\R)}$, $\omega_x(0, t) \to +\infty$, $\theta_{xx}(0, t) \to +\infty$, and $[\theta(\cdot, t)]_{\dot C^{0, s}(\R)} \to +\infty$ for all $s \in (1 - 2/\bar{c}_l, 1]$.

We also establish a regularity and symbol-class decay bootstrap (Proposition~\ref{prop:reg}) resolving the resonant $k = 1$ indicial mode at the origin. Combined with the purely analytic smooth profile existence theorem of Huang--Qin--Wang--Wei (\emph{Comm.\ Math.\ Phys.}~406, 2025; $\bar{c}_l \in (2, 4.53)$), this yields purely analytic fractionally dissipative blow-up for all $\alpha, \beta \in (0, 1/\bar{c}_l) \supset (0, 0.2207)$ and all $\nu_1, \nu_2 \ge 0$ without computer-assisted input (Corollary~\ref{cor:hqww}). Conditionally on the existence of an admissible (or weighted-$H^1$) inviscid profile with $\bar{c}_l \in [2.99864, 2.99876]$---such as the steady state constructed via a computer-assisted proof in Chen--Hou--Huang (\emph{Ann.\ PDE}~8, 2022, Theorem~2)---Theorem~\ref{thm:transfer} and Proposition~\ref{prop:reg} further yield fractionally dissipative blow-up for all $\alpha, \beta \in (0, 0.33347)$ and all $\nu_1, \nu_2 \ge 0$, with $[\theta(\cdot, t)]_{\dot C^{0, 1/3}(\R)} \to +\infty$ (Corollary~\ref{cor:chh}).
\end{abstract}

\maketitle

\section{Introduction and Main Results}

We investigate finite-time singularity formation for the one-dimensional fractionally dissipative Hou--Luo (HL) model on $\R$:
\begin{equation}\label{eq:fhl}
\begin{cases}
  \partial_t \omega + u\omega_x = \theta_x - \nu_1(-\Delta)^{\alpha/2}\omega, \\
  \partial_t \theta + u\theta_x = -\nu_2(-\Delta)^{\beta/2}\theta, \\
  u_x = \Hilb(\omega), \qquad u(0, t) = 0,
\end{cases}
\qquad (\omega, \theta)(\cdot, 0) = (\omega_0, \theta_0),
\end{equation}
where $\nu_1, \nu_2 \ge 0$, $\alpha, \beta \in (0, 2]$, $\Hilb(f)(x) := \frac{1}{\pi}\mathrm{p.v.}\int_{\R}\frac{f(s)}{x - s}\,ds$ is the Hilbert transform on $\R$, and $(-\Delta)^{r/2}$ is the fractional Laplacian with Fourier symbol $|\xi|^r$: for $r = 2$, $(-\Delta)f = -f_{xx}$, while for $r \in (0, 2)$,
\[
  (-\Delta)^{r/2} f(x) = c_r\,\mathrm{p.v.}\int_{\R}\frac{f(x) - f(s)}{|x - s|^{1+r}}\,ds,
  \qquad c_r = \frac{2^r \Gamma\!\left(\frac{1+r}{2}\right)}{\sqrt{\pi}\,\bigl|\Gamma\!\left(-\frac{r}{2}\right)\bigr|} > 0.
\]
Throughout this paper we use the unitary Fourier transform convention
\[
  \widehat{f}(\xi) := \frac{1}{\sqrt{2\pi}}\int_{\R} e^{-ix\xi} f(x)\,dx,
\]
under which $\widehat{\Hilb(f)}(\xi) = -i\operatorname{sgn}(\xi)\widehat{f}(\xi)$, $\widehat{(-\Delta)^{r/2} f}(\xi) = |\xi|^r\widehat{f}(\xi)$, and $\widehat{f * g}(\xi) = \sqrt{2\pi}\,\widehat{f}(\xi)\widehat{g}(\xi)$.
Differentiating the $\theta$-equation in $x$ and setting $\upsilon := \theta_x$ casts \eqref{eq:fhl} as a closed coupled system for the pair of odd fields $(\omega, \upsilon)$:
\begin{equation}\label{eq:fhl_uv}
\begin{cases}
  \partial_t \omega + u\omega_x = \upsilon - \nu_1(-\Delta)^{\alpha/2}\omega, \\
  \partial_t \upsilon + u\upsilon_x = -\Hilb(\omega)\upsilon - \nu_2(-\Delta)^{\beta/2}\upsilon, \\
  u_x = \Hilb(\omega), \qquad u(0, t) = 0.
\end{cases}
\end{equation}
Notice that because $u\omega_x$ is quadratic in $\omega$, \eqref{eq:fhl}--\eqref{eq:fhl_uv} are not invariant under $(\omega, \theta) \mapsto (-\omega, -\theta)$; odd symmetry $(\omega(-x, t), \theta(-x, t)) = (-\omega(x, t), \theta(x, t))$ is preserved, and the destabilizing boundary stretching corresponds to $\omega > 0, \theta_x > 0$ on $(0, \infty)$ (yielding $u_x(0, t) = \Hilb(\omega)(0, t) = -\frac{2}{\pi}\int_0^\infty \frac{\omega(s, t)}{s}\,ds < 0$, i.e., hyperbolic compression toward $x = 0$).

\subsection{Background and relation to prior work}

The inviscid 1D Hou--Luo model ($\nu_1 = \nu_2 = 0$) was introduced by Hou and Luo \cite{HouLuo2013, LuoHou2014} as a boundary-inspired model with an approximate Biot--Savart closure for the 2D incompressible Boussinesq equations (and 3D axisymmetric Euler equations with swirl), capturing the hyperbolic-saddle boundary blow-up scenario.

\begin{itemize}
  \item \textbf{Inviscid 1D Hou--Luo blow-up and self-similar profiles:} Finite-time singularity formation for the inviscid 1D HL model was first proved via a weighted Lyapunov functional by Choi, Hou, Kiselev, Luo, \v{S}ver\'ak, and Yao \cite{ChoiHouKiselevLuoSverakYao2017} (see also the companion CKY model \cite{ChoiKiselevYao2015}, self-similar CKY blow-up \cite{HouLiu2015}, stability of the functional blow-up \cite{DoKiselevXu2018}, and 2D/boundary-layer extensions \cite{HoangOrcanRadoszYang2018, HeKiselev2021}). Chen, Hou, and Huang \cite{ChenHouHuang2022} constructed asymptotically self-similar blow-up of the inviscid 1D HL model via a computer-assisted proof around an approximate profile, obtaining an exact odd steady state with spatial scaling exponent $|\bar{c}_l - 2.99870| \le 6 \times 10^{-5}$ (and $C^s$ blow-up of $\theta$ for $s > 1 - 2/\bar{c}_l$ at $\nu_1 = \nu_2 = 0$); this framework was subsequently extended to 2D Boussinesq and 3D axisymmetric Euler with boundary in \cite{ChenHou2022, ChenHou2025}. Huang, Qin, Wang, and Wei \cite{HQWW2025} gave a purely analytic fixed-point existence proof of an exact smooth odd self-similar profile with $\bar{c}_l \in (2, 4.53)$ (following their gCLM construction \cite{HQWW2024}; see also \cite{ChenHuangLi2027} for numerical singular profiles and \cite{RampfKolluru2026} for complex-time singular structure). Most recently, Huang and Li \cite{HuangLi2026} proved purely analytic inviscid asymptotically self-similar blow-up from $C_{c,\mathrm{odd}}^\infty(\R)$ data around the profile of \cite{HQWW2025} via finite-codimensional stability in origin-singular weighted spaces and Brouwer shooting. Separately, two unrefereed December 2026 preprints by Lyle \cite{Lyle2026a, Lyle2026b} (not relied upon in any proof herein) report computer-assisted constructions of a hierarchy of higher-branch smooth odd 1D HL profiles $B_1$--$B_8$ (with linear instability certificates for $B_1$--$B_3$ and $B_8$) with smaller scaling exponents down to $c_8 \approx 2.09044$.
  \item \textbf{Dissipative 1D nonlocal transport, vorticity, and viscous HL models:} For the 1D C\'ordoba--C\'ordoba--Fontelos (CCF) active-scalar model $\partial_t\theta + \Hilb(\theta)\theta_x + \nu(-\Delta)^{\alpha/2}\theta = 0$ on $\R$, inviscid singularity formation was proved in \cite{CordobaCordobaFontelos2005, SilvestreVicol2016}; with fractional dissipation, global regularity of smooth solutions holds in the subcritical and critical range $\alpha \ge 1$ \cite{Dong2008, Kiselev2010} (with infinite-energy, weighted, and global weak solution theories in \cite{LazarLemarieRieusset2015, Lazar2016, BaeGraneroLazar2016}), whereas finite-time blow-up occurs for supercritical dissipation $\alpha \in (0, \frac{1}{2})$ \cite{LiRodrigo2008, CastroCordoba2008, Kiselev2010, SilvestreVicol2016} (a recent unrefereed preprint \cite{Sanchez2026ccf} further claims computer-assisted fractional CCF blow-up up to $\alpha \le 0.6796$). For the Constantin--Lax--Majda (CLM), generalized CLM (gCLM), and De Gregorio vorticity models on $\R$ and $\mathbb{T}$, inviscid blow-up was studied in \cite{ElgindiGhoulMasmoudi2021, ChenHouHuang2021}; with fractional or classical viscosity, explicit real-line singularities persist even at $\alpha = 2$ \cite{Schochet1986, Sakajo2003, AmbroseLushnikovSiegelSilantyev2024}, while \cite{AmbroseLushnikovSiegelSilantyev2024} contrasts periodic global existence against real-line singularity formation and \cite{Lushnikov2026} analyzes viscous gCLM collapse transitions above the inviscid scaling threshold. For the 1D Hou--Luo system with equal classical viscosity ($\alpha = \beta = 2$, $\nu_1 = \nu_2 = \nu > 0$), recent unrefereed preprints study structural inequalities, concentration estimates, and weighted local well-posedness \cite{Sanchez2026hl} as well as periodic numerical arrest \cite{Sulaiman2026} (neither addresses coupled subdominant fractional blow-up).
  \item \textbf{Subdominant dissipative transfers and spectral architectures:} Converting smooth inviscid self-similar profiles into dissipative blow-up in the subdominant scaling regime was developed for dissipative gCLM near $a = 1/2$ \cite{Chen2020}, compressible Navier--Stokes and Navier--Stokes--Korteweg implosion \cite{MRRS2022, BuckmasterCaoLaboraGomezSerrano2025, HuangGu2026}, fractal and dissipative Burgers equations \cite{Chickering2023, OhPasqualotto2024}, and a quasi-exact 1D viscous Euler/Navier--Stokes model \cite{HouWang2024}. Compact-perturbation spectral architectures for finite-codimensional stability were developed in \cite{CCSV2026, HouQinSong2026, HuangLi2026}, while Xu \cite{Xu2026a, Xu2026b} introduced the nonsingular origin-$H^2$ spectral realization for the CLM/gCLM linearization and explicitly recorded the formal fractional-dissipation relevance threshold $s^*(a) = 1/c_l(a)$ in \cite[Section~6]{Xu2026a}. In an unrefereed companion preprint \cite{WhetstoneMath2026} (not invoked in any proof herein), we developed this subdominant transfer architecture for the scalar gCLM equation, where the profiles with $c_l \in [0, 2)$ lie in $L^2(\R)$. For the coupled 1D Hou--Luo model with simultaneous fractional dissipation $(-\Delta)^{\alpha/2}\omega$ and $(-\Delta)^{\beta/2}\theta$, an analogous transfer theorem has not previously been established. Separately, numerical discovery of unstable self-similar singularities in fluid models including CCF, incompressible porous medium (IPM), and Boussinesq/Euler equations was recently explored in \cite{WangEtAl2025}, motivating profile-agnostic transfer results that do not require linear stability of the underlying inviscid profile.
\end{itemize}

\subsection{Architecture, scope limitations, and technical adaptations}

The proof pipeline builds explicitly on three prior ingredients:
\begin{itemize}
  \item From our unrefereed companion gCLM preprint \cite{WhetstoneMath2026} (re-derived here in full detail without black-box citation), we inherit the subdominant transfer scheme: a nonsingular origin-$H^2$ semigroup realization without modulation, the localized Fourier-cutoff compact perturbation $P_{R_{\mathrm{sp}}, N}$, saturating higher-order weights $w_{p, M}$, weighted fractional Schur coercivity, weighted $\mathcal{Y}_6$ local well-posedness with Bona--Smith regularization, and compactly supported Brouwer shooting.
  \item From Huang--Li \cite{HuangLi2026}, we inherit key two-field HL linear ingredients: the far-field weight exponent range $\gamma \in (1 - 2/\bar{c}_l, 1)$, the bounded exponential annular corrector $e^{\kappa}$, the Young-coupling weight parameters $(\varepsilon_0, M_g)$, pulling the square root of the weight inside $\Hilb$ with a Hilbert--Schmidt remainder to control the cross-coupling, Brouwer no-retraction closure, and profile derivative decay up to order $k \le 2$ (\cite[Theorem~5.1 and Lemma~5.3]{HuangLi2026}).
  \item From Xu \cite{Xu2026a, Xu2026b}, we inherit the nonsingular origin-$H^2$ spectral viewpoint and the subdominant fractional scaling threshold $1/\bar{c}_l$.
\end{itemize}
Two structural limitations frame the result (elaborated in Remark~\ref{rem:scope}): (i) in fixed similarity variables with $T \ll 1$, arbitrary $\nu_1, \nu_2 \ge 0$ enter perturbatively through $\nu_j T^{1-\alpha_j\bar{c}_l} e^{-(1-\alpha_j\bar{c}_l)(\tau-\tau_0)} \ll 1$, so nothing is proved at or above $1/\bar{c}_l < \frac{1}{2}$; and (ii) non-constructive spectral splitting and Brouwer shooting yield existence of blow-up data without an explicit bound on the unstable dimension $d \ge 2$, uniqueness or manifold regularity of $\psi_u(v_s)$, or an open stability basin.

Within this framework, adapting the scalar $L^2$ transfer architecture \cite{WhetstoneMath2026} and inviscid HL stability mechanism \cite{HuangLi2026} to the coupled fractionally dissipative 1D Hou--Luo system requires four specific technical adaptations:

\begin{enumerate}
  \item \textbf{Non-$L^2$ base space $\mathcal{X} = H^2_{\mathrm{odd}}(\R; W_0)^2$ and weighted $(-\Delta)^{r/2}$ operator bound:} Because $\bar{c}_l > 2$, every admissible profile considered here has slow algebraic vorticity decay $\bar{\Omega}(y) \asymp |y|^{-1/\bar{c}_l} \notin L^2(\R)$ (while $\bar{\Upsilon}(y) \asymp |y|^{-2/\bar{c}_l} \in L^2(\R)$ if and only if $\bar{c}_l < 4$, so $\bar{\Upsilon} \in L^2(\R)$ for $\bar{c}_l \approx 3$ whereas the upper bound $\bar{c}_l < 4.53$ of \cite{HQWW2025} permits $\bar{c}_l \ge 4$). Consequently, unweighted $H^2(\R)$ cannot contain both symmetry eigenfunctions in general (in particular, the spatial-scaling mode), whereas origin-singular weights such as $|y|^{-4}, |y|^{-2}$ used in \cite{ChenHouHuang2022, HuangLi2026} complicate dissipative energy estimates (cf.\ \cite{HouWang2024}, where viscous terms produce destabilizing lower-order contributions in singular weighted norms). We work in the nonsingular decaying-weight Hilbert space $\mathcal{X} = H^2_{\mathrm{odd}}(\R; W_0)^2$ with $W_0(y) = \langle y\rangle^{-\gamma}\rho(y) \in A_2(\R)$, $\gamma \in (1 - 2/\bar{c}_l, 1)$, pairing the annular corrector $\rho$ and Hilbert--Schmidt remainder $\mathcal{T}_{\mathrm{HS}}$ with a weighted $H^2(W_0) \to L^2(W_0)$ operator bound for $(-\Delta)^{r/2}$ on non-$L^2$ functions via a Schur test on $K_r = (-\Delta)^{r/2}(\frac{1}{2}e^{-|x|})$ (complementing weighted infinite-energy commutator techniques in \cite{LazarLemarieRieusset2015, Lazar2016, BaeGraneroLazar2016}).
  \item \textbf{Non-skew-adjoint top linear coupling and extended Schur coercivity past $p = \frac{1}{2}$:} In the fourth-order weighted energy $E_{4, M}$, the top linear stretching term
  \[
    -M_4\int_{\R} W_{p, M}\,\bar{\Upsilon}\,\Hilb(\partial_y^4 f)\,(\partial_y^4 g)\,dy
  \]
  couples distinct fields $f \neq g$ and is not skew-adjoint, while the primed weight exponent $p_1' = \frac{1}{2} + \varepsilon'$ needed for strong weighted continuity lies beyond the $A_2$ threshold $\frac{1}{2}$. We close the top linear coupling uniformly in $M$ using the uniform-$A_2$ reduced weight $\widetilde{W}_M = \langle y\rangle^{-2\sigma_A} W_{p, M}$ on $|y| \ge R_{\mathrm{cut}}$ paired with pulling $W_{p, M}^{1/2}$ inside $\Hilb$ on $[-2R_{\mathrm{cut}}, 2R_{\mathrm{cut}}]$ (controlling the commutator by a $\chi_{4R_{\mathrm{cut}}}$ split and four integrations by parts), extend the fractional Schur coercivity of \cite{WhetstoneMath2026} past $p = \frac{1}{2}$ to the sufficient range $p \in [0, \frac{1+r}{2})$, and eliminate $A_2$ weights from all middle nonlinear terms of $E_{4, M}$ via unweighted $L^2$ isometry of $\Hilb$.
  \item \textbf{Elementary regularity and symbol-class decay bootstrap (Proposition~\ref{prop:reg}):} Neither \cite{HQWW2025}, \cite{ChenHouHuang2022}, nor \cite[Lemma~5.3]{HuangLi2026} (which covers $k \le 2$ for \cite{HQWW2025}) states all-order pointwise symbol-class decay \eqref{eq:sym_decay}. For the analytic profile of \cite{HQWW2025}, $C^\infty$ smoothness is already proved in \cite[Theorem~1.1(3)]{HQWW2025}, so Proposition~\ref{prop:reg} only supplies the routine all-order pointwise decay step. For weighted-$H^1$ steady states of the type constructed in \cite{ChenHouHuang2022}, differentiating the stationary system $k$ times produces an upper-triangular indicial matrix at $y = 0$ with eigenvalues $(k + \frac{2}{\bar{c}_l - 2}, k - 1)$, resonant at $k = 1$; an elementary affine cancellation $2 + \bar{U}'(y) + \bar{V}'(y) = 2(\bar{U}'(y) - \bar{U}'(0))$ paired with Hardy's inequality resolves $k = 1$ before running the $k \ge 2$ Hardy induction and pointwise decay bootstrap.
  \item \textbf{Elementary two-scale cutoff for $\theta_0 \ge 0$ and Duhamel $\theta$-recovery:} Because $u = U[\omega] = O(|x|^{1/2})$ grows spatially, $\theta$ is recovered from the coupled $(\omega, \upsilon)$ solution in $\mathcal{Y}_6$ via the exact fractional-heat Duhamel formula in $H^5_{\mathrm{even}}(\R)$ (Appendix~\ref{app:lwp}), avoiding unproved $L^1$ decay of $\omega$. Moreover, because $\bar{\Upsilon} > 0$ on $(0, \infty)$, the naive compactly supported primitive $-\int_x^\infty \chi(y/R)\bar{\Upsilon}(y)\,dy$ is negative on its nontrivial positive-side support. Although the $\theta$-equation is invariant under adding constants, keeping $\theta_0$ simultaneously compactly supported and nonnegative is handled by an elementary two-scale plateau-and-ramp cutoff ($R_2 \gg R > 2R_\phi$) whose far-field ramp derivative vanishes in all weighted energy norms as $R_2 \to \infty$.
\end{enumerate}

The logical dependency structure separating the analytic core from the conditional external-profile corollary is summarized below:
\begin{center}
\small
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{c}
  \fbox{\textbf{Admissible inviscid profile} (Def.~\ref{def:admissible}; upgraded from $C^1_{\mathrm{odd}} \cap \dot H^1$ by Prop.~\ref{prop:reg})} \\
  $\Big\downarrow$ \\
  \fbox{Nonsingular $H^2_{\mathrm{odd}}(\R; W_0)^2$ semigroup \& finite-dim.\ spectral split (Sec.~\ref{sec:spectral})} \\
  $\Big\downarrow$ \\
  \fbox{Uniform-$A_2$ reduced weights, Schur coercivity, \& $E_{1,M}, E_{4,M}$ persistence (Sec.~\ref{sec:energies})} \\
  $\Big\downarrow$ \\
  \fbox{Compactly supported Brouwer shooting \& $\mathcal{Y}_6$ local theory (Sec.~\ref{sec:shooting}, App.~\ref{app:lwp})} \\
  $\Big\downarrow$ \\
  \fbox{\textbf{Theorem~\ref{thm:transfer}:} Fractionally dissipative blow-up for $\alpha, \beta < 1/\bar{c}_l$ \emph{(pure analysis)}} \\[4pt]
  \begin{tabular}{@{}c@{\qquad}c@{}}
    $\swarrow$ & $\searrow$ \\
    \fbox{\begin{tabular}{@{}c@{}}\textbf{HQWW analytic profile} \cite{HQWW2025}\\ $\Downarrow$\\ \textbf{Corollary~\ref{cor:hqww}:} $\alpha,\beta < 0.2207$\\ \emph{(pure analysis, no CAP input)}\end{tabular}}
    &
    \fbox{\begin{tabular}{@{}c@{}}\textbf{External CAP profile}, $\bar{c}_l \in [2.99864, 2.99876]$\\ (e.g., \cite{ChenHouHuang2022}) $\;\Downarrow$\\ \textbf{Corollary~\ref{cor:chh}:} $\alpha,\beta < 0.33347$, $\dot C^{0,1/3}$\\ \emph{(conditional on external profile)}\end{tabular}}
  \end{tabular}
\end{tabular}
\end{center}

\subsection{Main results}

Let $\langle y\rangle := (1 + y^2)^{1/2}$. For odd $f \in \bigcup_{1 < p < \infty} L^p(\R)$, $\Hilb(f)$ is even and belongs to $L^p(\R)$; whenever $\Hilb(f) \in L^1_{\mathrm{loc}}(\R)$, define its odd velocity primitive $U[f](y) := \int_0^y \Hilb(f)(s)\,ds$.

\begin{definition}[Admissible Inviscid 1D Hou--Luo Profile]\label{def:admissible}
  A triple $(\bar{\Omega}, \bar{\Upsilon}, \bar{c}_l)$ is called an \emph{admissible inviscid 1D Hou--Luo profile} if $\bar{c}_l > 2$, $\bar{\Omega}, \bar{\Upsilon} \in C^\infty_{\mathrm{odd}}(\R)$ are nontrivial with $\bar{\Omega}'(0) > 0$ and $\bar{\Upsilon}'(0) > 0$, and with $\bar{U} := U[\bar{\Omega}]$ and $\bar{V}(y) := \bar{c}_l y + \bar{U}(y)$:
  \begin{enumerate}
    \item[(A1)] $(\bar{\Omega}, \bar{\Upsilon}, \bar{c}_l)$ solves the stationary self-similar 1D Hou--Luo system (normalized to $\bar{c}_\omega = -1$):
    \begin{equation}\label{eq:profile}
      \bar{V}(y)\,\bar{\Omega}'(y) + \bar{\Omega}(y) = \bar{\Upsilon}(y),
      \qquad
      \bar{V}(y)\,\bar{\Upsilon}'(y) + \bigl(2 + \bar{U}'(y)\bigr)\bar{\Upsilon}(y) = 0;
    \end{equation}
    \item[(A2)] \emph{Strictly outgoing transport:} $\inf_{y \neq 0} \bar{V}(y)/y > 0$;
    \item[(A3)] \emph{Symbol-class decay:} Setting $\alpha_* := 1/\bar{c}_l \in (0, \frac{1}{2})$, for every integer $k \ge 0$ and all $y \in \R$,
    \begin{equation}\label{eq:sym_decay}
      |\partial_y^k\bar{\Omega}(y)| \lesssim_k \langle y\rangle^{-\alpha_* - k},
      \qquad
      |\partial_y^k\bar{\Upsilon}(y)| \lesssim_k \langle y\rangle^{-2\alpha_* - k},
      \qquad
      |\partial_y^k\Hilb(\bar{\Omega})(y)| \lesssim_k \langle y\rangle^{-\alpha_* - k}.
    \end{equation}
  \end{enumerate}
\end{definition}

Differentiating \eqref{eq:profile} at $y = 0$ for any odd solution with $\bar{\Omega}'(0) > 0$ and $\bar{\Upsilon}'(0) > 0$ yields the exact origin identities
\begin{equation}\label{eq:origin_ids}
  \bar{U}'(0) = \Hilb(\bar{\Omega})(0) = -1 - \frac{\bar{c}_l}{2},
  \qquad
  \bar{V}'(0) = \bar{c}_l + \bar{U}'(0) = \frac{\bar{c}_l}{2} - 1 > 0,
  \qquad
  \bar{\Upsilon}'(0) = \frac{\bar{c}_l}{2}\,\bar{\Omega}'(0),
\end{equation}
so $\bar{V}'(0) > 0$ holds precisely when $\bar{c}_l > 2$. Notice also that no logarithmic factor appears in the Hilbert bound of \eqref{eq:sym_decay} because $\alpha_* < \frac{1}{2} < 2$.

\begin{theorem}[Profile-to-Fractional-Blow-Up Transfer for the 1D Hou--Luo Model]\label{thm:transfer}
  Let $(\bar{\Omega}, \bar{\Upsilon}, \bar{c}_l)$ be any admissible inviscid 1D Hou--Luo profile in the sense of Definition~\ref{def:admissible}, with $\alpha_* := 1/\bar{c}_l \in (0, \frac{1}{2})$. Then $\bar{\Omega}(y) > 0$ and $\bar{\Upsilon}(y) > 0$ for all $y > 0$. Moreover, for every pair of fractional dissipation orders $\alpha, \beta \in (0, \alpha_*)$ and every pair of nonnegative coefficients $\nu_1, \nu_2 \ge 0$, fix $\gamma \in (1 - 2\alpha_*, 1)$ and let $W_0(y) = \langle y\rangle^{-\gamma}\rho(y)$ be the nonsingular weight of Lemma~\ref{lem:rho}. There exist $d \in \N$ ($2 \le d < \infty$), radii $R_\phi \ge 1$, $R > 2R_\phi$, and $R_2 > 4R$, smooth even cutoffs $\chi, \zeta \in C_c^\infty([-2, 2])$ ($\chi \equiv \zeta \equiv 1$ on $[-1, 1]$), a $d$-dimensional subspace $V_u \subset C_{c,\mathrm{odd}}^\infty([-R_\phi, R_\phi])^2$, a rate $\gamma_0 > 0$, a threshold $\eta_0 > 0$, and a finite blow-up time $T > 0$ such that for every perturbation $v_s = (v_{s, f}, v_{s, g}) \in C_{c,\mathrm{odd}}^\infty([-R_\phi, R_\phi])^2$ obeying $\norm{v_s}_{\mathcal{X}} + E_1'[v_s]^{1/2} + E_4'[v_s]^{1/2} \le \eta_0$ (with the weighted norms of Sections~\ref{sec:spectral}--\ref{sec:energies}; in particular $v_s = 0$), there exists a correction $\psi_u = (\psi_{u, f}, \psi_{u, g}) \in V_u$ such that the smooth compactly supported initial data (with $y := x T^{-\bar{c}_l}$ and $\Phi_g(y) := -\int_y^\infty (v_{s, g} + \psi_{u, g})(s)\,ds$)
  \begin{equation}\label{eq:init_data}
  \begin{aligned}
    \omega_0(x) &:= T^{-1}\Bigl[\chi(y/R)\bar{\Omega}(y) + T^{\gamma_0}\bigl(v_{s, f}(y) + \psi_{u, f}(y)\bigr)\Bigr] \in C_{c,\mathrm{odd}}^\infty(\R), \\
    \theta_0(x) &:= T^{\bar{c}_l - 2}\biggl[\zeta(y/R_2)\biggl(1 + \int_0^y \chi(s/R)\bar{\Upsilon}(s)\,ds\biggr) + T^{\gamma_0}\Phi_g(y)\biggr] \in C_{c,\mathrm{even}}^\infty(\R)
  \end{aligned}
  \end{equation}
  satisfy $\theta_0(x) \ge 0$ for all $x \in \R$ and generate a unique classical solution
  \[
    (\omega, \theta) \in C\bigl([0, T); H^6_{\mathrm{odd}}(\R) \times H^7_{\mathrm{even}}(\R)\bigr),
    \qquad (\omega, \theta_x) \in L^\infty_{\mathrm{loc}}\bigl([0, T); \mathcal{Y}_6\bigr)
  \]
  of \eqref{eq:fhl} (unique in the weighted class $\mathcal{Y}_6$ of Lemma~\ref{lem:lwp}) obeying:
  \begin{enumerate}
    \item \emph{Asymptotically self-similar convergence in $\mathcal{X} = H^2_{\mathrm{odd}}(\R; W_0)^2$:} As $t \to T^-$,
    \[
      \norm{\Bigl((T - t)\,\omega\bigl((T - t)^{\bar{c}_l}\cdot,\, t\bigr) - \bar{\Omega},\;\; (T - t)^2\,\theta_x\bigl((T - t)^{\bar{c}_l}\cdot,\, t\bigr) - \bar{\Upsilon}\Bigr)}_{H^2(\R; W_0)^2}
      = O\bigl((T - t)^{\gamma_0}\bigr) \to 0;
    \]
    \item \emph{Maximum principle, nonnegativity, and simultaneous singularity formation:} On $\R \times [0, T)$, $0 \le \theta(x, t) \le \norm{\theta_0}_{L^\infty(\R)}$, while as $t \to T^-$,
    \begin{align*}
      \omega_x(0, t) &= (T - t)^{-1 - \bar{c}_l}\bigl(\bar{\Omega}'(0) + O((T - t)^{\gamma_0})\bigr) \to +\infty, \\
      \theta_{xx}(0, t) &= (T - t)^{-2 - \bar{c}_l}\bigl(\bar{\Upsilon}'(0) + O((T - t)^{\gamma_0})\bigr) \to +\infty,
    \end{align*}
    and for every H\"older exponent $s \in (1 - 2/\bar{c}_l, 1]$ there exists $c_s > 0$ such that
    \[
      [\theta(\cdot, t)]_{\dot C^{0, s}(\R)} \ge c_s\,(T - t)^{-\bar{c}_l\bigl(s - (1 - 2/\bar{c}_l)\bigr)} \to +\infty \qquad \text{as } t \to T^-.
    \]
  \end{enumerate}
\end{theorem}

(In addition, by the local well-posedness stability theory in Lemma~\ref{lem:lwp}(3)--(4) of Appendix~\ref{app:lwp}, on every compact pre-blow-up interval $[0, T_1] \subset [0, T)$ the classical solution of Theorem~\ref{thm:transfer} is the strong $C([0, T_1]; H^4_{\mathrm{odd}}(\R) \times H^5_{\mathrm{even}}(\R))$ vanishing-viscosity limit of $\varepsilon\partial_{xx}$-regularized solutions.)

Combining Theorem~\ref{thm:transfer} and Proposition~\ref{prop:reg} with the purely analytic profile construction of \cite{HQWW2025} yields our main analytic blow-up corollary, while applying the same transfer to any admissible (or weighted-$H^1$) profile with $\bar{c}_l \in [2.99864, 2.99876]$ yields a conditional higher-exponent corollary:

\begin{corollary}[Analytic Fractionally Dissipative 1D HL Blow-Up via \cite{HQWW2025}]\label{cor:hqww}
  Let $(\bar{\Omega}, \bar{\Upsilon}, \bar{c}_l)$ be the smooth odd self-similar profile of Huang--Qin--Wang--Wei \cite[Theorem~1.1 and Corollary~4.6]{HQWW2025}, which satisfies $2 < \bar{c}_l \le \frac{2(k+1)}{k-1} < 4.53$ ($k = 1 + \sqrt{10}/2$). Then for every pair of fractional dissipation orders
  \[
    \alpha, \beta \in \left(0,\; \frac{1}{\bar{c}_l}\right) \supset \left(0,\; \frac{1}{4.53}\right) \supset (0,\; 0.2207)
  \]
  and all $\nu_1, \nu_2 \ge 0$, the fractionally dissipative 1D Hou--Luo model \eqref{eq:fhl} develops finite-time asymptotically self-similar blow-up from smooth compactly supported data $(\omega_0, \theta_0) \in C_{c,\mathrm{odd}}^\infty(\R) \times C_{c,\mathrm{even}}^\infty(\R)$ with $\theta_0 \ge 0$ globally, satisfying Conclusions~(1)--(2) of Theorem~\ref{thm:transfer}, without computer-assisted profile input.
\end{corollary}

\begin{corollary}[Conditional Fractionally Dissipative 1D HL Blow-Up for $\alpha, \beta < 0.33347$]\label{cor:chh}
  Suppose there exists an odd exact steady state $(\omega_\infty, \theta_{\infty, x}, c_{l,\infty}, c_{\omega,\infty})$ of the inviscid 1D Hou--Luo model satisfying the weighted-$H^1$ regularity and outgoing-velocity bounds of Proposition~\ref{prop:reg}(2b) with $\bar{c}_l := c_{l,\infty}/(-c_{\omega,\infty}) \in [2.99864, 2.99876]$ (so $1/\bar{c}_l > 0.333471 > 0.33347$ and $1 - 2/\bar{c}_l < 0.33306 < \frac{1}{3}$), as constructed via a computer-assisted proof in Chen--Hou--Huang \cite[Theorem~2, Sections~5.3 and~6.1, and Supplementary Material Section~10]{ChenHouHuang2022}. Then the rescaled profile $(\bar{\Omega}, \bar{\Upsilon}, \bar{c}_l)$ is admissible in the sense of Definition~\ref{def:admissible}. Consequently, for every pair of fractional dissipation orders
  \[
    \alpha, \beta \in (0,\; 0.33347)
  \]
  and all $\nu_1, \nu_2 \ge 0$, the fractionally dissipative 1D Hou--Luo model \eqref{eq:fhl} develops finite-time asymptotically self-similar blow-up from smooth compactly supported data $(\omega_0, \theta_0) \in C_{c,\mathrm{odd}}^\infty(\R) \times C_{c,\mathrm{even}}^\infty(\R)$ with $\theta_0 \ge 0$ globally, satisfying Conclusions~(1)--(2) of Theorem~\ref{thm:transfer}; in particular, $[\theta(\cdot, t)]_{\dot C^{0, 1/3}(\R)} \to +\infty$ as $t \to T^-$ along the constructed trajectory for all $\nu_1, \nu_2 \ge 0$ (providing a fractionally dissipative analogue of the $\dot C^{0, 1/3}$ blow-up rate of \cite[Theorem~2(d)]{ChenHouHuang2022}, though for shooting-selected data rather than an open set of initial data).
\end{corollary}

\begin{remark}[Scope, conditionality, unstable profiles, and open problems]\label{rem:scope}
  We record four explicit scope boundaries:
  \begin{enumerate}
    \item \emph{Dependencies and conditionality:} Theorem~\ref{thm:transfer}, Proposition~\ref{prop:reg}, and Corollary~\ref{cor:hqww} are purely analytic, using the published existence theorem of \cite{HQWW2025} for Corollary~\ref{cor:hqww} without computer-assisted input (and without invoking \cite{WhetstoneMath2026}). Corollary~\ref{cor:chh} is conditional on an admissible (or weighted-$H^1$) inviscid profile with $\bar{c}_l \in [2.99864, 2.99876]$---such as the steady state constructed in \cite[Theorem~2 and Section~5.3]{ChenHouHuang2022} (where $|\lambda - 2.99870| \le 6 \times 10^{-5}$ for $\lambda = c_{l,\infty}/(-c_{\omega,\infty})$ is established; note that \cite[Theorem~2(c)]{ChenHouHuang2022} prints the inverted ratio $c_{\omega,\infty}/c_{l,\infty}$ by typographical slip)---whose external computer-assisted certificate lies outside the scope of this paper. As observed numerically in \cite{HQWW2025} (and discussed further in \cite{HuangLi2026}), the analytic profile of \cite{HQWW2025} and the profile of \cite{ChenHouHuang2022} appear to approximate the same ground-state inviscid profile, with different certified upper bounds on $\bar{c}_l$.
    \item \emph{Potential extension via unstable profiles:} Because Theorem~\ref{thm:transfer} is profile-agnostic and requires no linear stability of the inviscid profile, any independently verified admissible unstable 1D HL profile with $\bar{c}_l \in (2, 2.9987)$ automatically extends fractional blow-up to all $\alpha, \beta \in (0, 1/\bar{c}_l)$ without re-proving stability (cf.\ \cite{WangEtAl2025} on numerical discovery of unstable self-similar singularities in fluid models). In particular, two unrefereed December 2026 preprints by Lyle \cite{Lyle2026a, Lyle2026b} (not relied upon in any proof herein) report computer-assisted constructions of higher-branch smooth odd outgoing 1D HL profiles $B_1$--$B_8$ (together with linear instability certificates for $B_1$--$B_3$ and $B_8$) using the matching stationary equations and positive-slope normalization, with reported scaling exponents decreasing to $c_8 \approx 2.09044$; if independently verified as admissible in the sense of Definition~\ref{def:admissible}, $B_8$ would conditionally extend Theorem~\ref{thm:transfer} to $\alpha, \beta \in (0, 0.478368)$ and H\"older blow-up for $s > 0.043264$.
    \item \emph{Perturbative rescaling, subdominant ceiling $\alpha, \beta < \frac{1}{2}$, and classical viscosity:} By self-similar rescaling with $T = e^{-\tau_0} \ll 1$, arbitrary fixed $\nu_1, \nu_2 \ge 0$ in Theorem~\ref{thm:transfer} correspond to a small effective dissipation regime $\nu_j T^{1 - \alpha_j\bar{c}_l} \ll 1$. The method yields no information at or above $1/\bar{c}_l$ (which lies strictly below the PDE scaling criticality $\frac{1}{2}$ under the $\theta$ maximum principle because $\bar{V}'(0) = \frac{\bar{c}_l}{2} - 1 > 0$ forces $\bar{c}_l > 2$). In particular, classical viscosity ($\alpha = \beta = 2$) lies far outside the subdominant regime. Indeed, in the equal classical-viscosity case ($\alpha = \beta = 2$, $\nu_1 = \nu_2 = \nu > 0$), setting $D := \partial_t + u\partial_x - \nu\partial_{xx}$ yields the elementary maximum-principle barrier $D(\pm\omega + \theta^2) = \pm\theta_x - 2\nu\theta_x^2 \le \frac{1}{8\nu}$, giving a finite-time $L^\infty$ bound for $\omega$ (see also \cite{Sanchez2026hl} for structural identities and concentration analysis of equal-viscosity 1D HL, and \cite{Sulaiman2026} for periodic viscous numerics). The present method does not settle the critical and intermediate fractional regimes above $1/\bar{c}_l$, including mixed-order and partially dissipative cases outside the subdominant range.
    \item \emph{Non-effectiveness, open-set stability, and 1D scope:} As in \cite{HuangLi2026}, the constants produced by our soft spectral and Brouwer shooting arguments ($d \ge 2$, $\gamma_0$, $T$) are non-effective. Establishing open-set stable fractionally dissipative blow-up around a linearly stable inviscid profile such as \cite{ChenHouHuang2022} (analogous to \cite{Chen2020} for dissipative gCLM) would require quantitative spectral stability in a nonsingular weighted space compatible with $(-\Delta)^{r/2}$ rather than the origin-singular weights $|x|^{-4}, |x|^{-5}$ of \cite{ChenHouHuang2022}, together with modulation of the symmetry modes; we leave this as an open problem. This paper studies the 1D Hou--Luo model \eqref{eq:fhl} only and makes no claim regarding the 2D Boussinesq or 3D Euler/Navier--Stokes equations.
  \end{enumerate}
\end{remark}

\section{Regularity, Positivity, and Symbol-Class Decay Bootstrap}\label{sec:reg}

We show that full $C^\infty$ regularity, positivity on $(0, \infty)$, and all-order symbol-class decay \eqref{eq:sym_decay} follow automatically from minimal $C^1_{\mathrm{odd}} \cap \dot H^1$ assumptions, and we verify admissibility for \cite{HQWW2025} as well as the conditional upgrade of weighted-$H^1$ steady states of \cite{ChenHouHuang2022} type.

\begin{proposition}[Regularity, Sign, and Symbol-Class Decay Bootstrap]\label{prop:reg}
  Let $\bar{c}_l > 2$, and suppose $\bar{\Omega}, \bar{\Upsilon} \in C^1_{\mathrm{odd}}(\R) \cap \dot H^1(\R)$ solve \eqref{eq:profile} with $\bar{\Omega}'(0) > 0$, $\bar{\Upsilon}'(0) > 0$, $\inf_{y \neq 0} \bar{V}(y)/y > 0$, and $|\bar{\Omega}(y)| + |\bar{\Upsilon}(y)| \lesssim \langle y\rangle^{-\sigma_0}$ for some $\sigma_0 > 0$.
  \begin{enumerate}
    \item \emph{General bootstrap:} Then $\bar{\Omega}, \bar{\Upsilon} \in C^\infty_{\mathrm{odd}}(\R)$, $\bar{\Omega}(y) > 0$ and $\bar{\Upsilon}(y) > 0$ for all $y > 0$, $\lim_{y\to+\infty} y^{\alpha_*}\bar{\Omega}(y) \in (0, \infty)$, $\lim_{y\to+\infty} y^{2\alpha_*}\bar{\Upsilon}(y) \in (0, \infty)$ ($\alpha_* := 1/\bar{c}_l$), and \eqref{eq:sym_decay} holds for every integer $k \ge 0$. Hence $(\bar{\Omega}, \bar{\Upsilon}, \bar{c}_l)$ is admissible in the sense of Definition~\ref{def:admissible}.
    \item \emph{Admissibility verification:}
    \begin{enumerate}
      \item[(2a)] \emph{Analytic profile \cite{HQWW2025}:} The smooth odd profile of Huang--Qin--Wang--Wei \cite{HQWW2025} ($\bar{c}_l \in (2, 4.53)$, already $C^\infty$ by \cite[Theorem~1.1(3)]{HQWW2025}) satisfies the hypotheses of Part~(1) and is admissible in the sense of Definition~\ref{def:admissible}.
      \item[(2b)] \emph{Conditional upgrade of weighted-$H^1$ steady states:} Let $(\omega_\infty, \theta_{\infty, x}, c_{l,\infty}, c_{\omega,\infty})$ be an odd exact steady state of the inviscid 1D Hou--Luo stationary system
      \[
        (c_{l,\infty} x + u_\infty)\omega_\infty' = c_{\omega,\infty}\omega_\infty + \theta_{\infty, x},
        \qquad
        (c_{l,\infty} x + u_\infty)\theta_{\infty, xx} = (2c_{\omega,\infty} - u_{\infty, x})\theta_{\infty, x}
      \]
      with $c_{l,\infty} > 0$ and $c_{\omega,\infty} < 0$ (e.g., $c_{l,\infty} = 3$ in \cite{ChenHouHuang2022}). Suppose there exists an odd approximate profile $(\bar{\omega}, \bar{\theta}_x) \in C^3([-1, 1])^2 \cap H^1_{\mathrm{loc}}(\R)^2$ with $\bar{\omega}'(0) > 0$, $\bar{\theta}_{xx}(0) > 0$, and value decay $|\bar{\omega}(x)| \lesssim \langle x\rangle^{-1/3}$, $|\bar{\theta}_x(x)| \lesssim \langle x\rangle^{-2/3}$ such that $\delta\omega := \omega_\infty - \bar{\omega}$ and $\delta\upsilon := \theta_{\infty, x} - \bar{\theta}_x$ satisfy the four weighted memberships
      \[
        D_x^i\delta\omega \in L^2(\varphi),
        \qquad
        D_x^i\delta\upsilon \in L^2(\psi)
        \qquad (i = 0, 1,\; D_x := x\partial_x)
      \]
      with $\varphi \asymp x^{-4}\mathbf{1}_{|x|\le 1} + |x|^{-2/3}\mathbf{1}_{|x|>1}$ and $\psi \asymp |x|^{-5}\mathbf{1}_{|x|\le 1} + |x|^{-2/3}\mathbf{1}_{|x|>1}$, together with the outgoing velocity estimates $|u_\infty(x)| \lesssim |x|^{5/6}$ and $|c_{l,\infty} x + u_\infty(x)| \ge 0.3|x|$ for all $x \in \R$ (as constructed in \cite[Theorem~2, Sections~5.3 and~6.1, and Supplementary Material Section~10]{ChenHouHuang2022}; stating the four memberships directly avoids reliance on the display typos in \cite[eqs.~(1.3), (3.55), and~(5.26)]{ChenHouHuang2022}). Then the rescaled triple $(\bar{\Omega}, \bar{\Upsilon}, \bar{c}_l) := (\lambda_{\mathrm{sc}}\omega_\infty, \lambda_{\mathrm{sc}}^2\theta_{\infty, x}, \lambda_{\mathrm{sc}} c_{l,\infty})$ with $\lambda_{\mathrm{sc}} := -1/c_{\omega,\infty} > 0$ obeys $\bar{c}_l > 2$ and is admissible in the sense of Definition~\ref{def:admissible}.
    \end{enumerate}
  \end{enumerate}
\end{proposition}

\begin{proof}
  \textbf{Part (1), Step 1: Positivity and exact $k = 0, 1$ decay.}
  Shrinking $\sigma_0$ if needed, assume $\sigma_0 \in (0, \frac{1}{2})$. Then $\bar{\Omega} \in L^p(\R)$ for all $p > 1/\sigma_0$, so $\bar{U}' = \Hilb(\bar{\Omega}) \in L^p(\R) \cap C_b(\R)$ (as $\bar{U}'' = \Hilb(\bar{\Omega}') \in L^2(\R)$). From \eqref{eq:profile} and $|\bar{V}(y)| \gtrsim |y|$ on $\R$, we immediately obtain $|\bar{\Omega}'(y)| = |\bar{\Upsilon}(y) - \bar{\Omega}(y)|/|\bar{V}(y)| \lesssim \langle y\rangle^{-\sigma_0 - 1}$. For $y \ge 2$, decomposing $\R$ into four regions $I_1 := [y/2, 3y/2]$, $I_2 := [-y/2, y/2]$, $I_3 := [-3y/2, -y/2]$, and $I_4 := \{|s| > 3y/2\}$ gives:
  \begin{itemize}
    \item on $I_1$, $\bigl|\mathrm{p.v.}\int_{I_1}\frac{\bar{\Omega}(s) - \bar{\Omega}(y)}{y - s}\,ds\bigr| \le y\sup_{I_1}|\bar{\Omega}'| \lesssim y^{-\sigma_0}$;
    \item on $I_2$, oddness yields $\bigl|\int_{-y/2}^{y/2}\frac{\bar{\Omega}(s)}{y - s}\,ds\bigr| = \bigl|\int_0^{y/2}\frac{2s\bar{\Omega}(s)}{y^2 - s^2}\,ds\bigr| \lesssim y^{-2}\int_0^{y/2} s\langle s\rangle^{-\sigma_0}\,ds \lesssim y^{-\sigma_0}$;
    \item on $I_3$, $|y - s| \ge \frac{3}{2}y$ gives $O(y^{-\sigma_0})$;
    \item on $I_4$, pairing $\pm s$ by oddness gives $\bigl|\int_{3y/2}^\infty \frac{2s\bar{\Omega}(s)}{y^2 - s^2}\,ds\bigr| \lesssim \int_{3y/2}^\infty s^{-1-\sigma_0}\,ds \lesssim y^{-\sigma_0}$.
  \end{itemize}
  Hence $|\bar{U}'(y)| \lesssim \langle y\rangle^{-\sigma_0}$ and $|\bar{U}(y)| \lesssim \langle y\rangle^{1 - \sigma_0}$.

  On $(0, \infty)$, $\bar{\Upsilon}$ solves the continuous linear ODE $\bar{\Upsilon}' = -\frac{2 + \bar{U}'}{\bar{V}}\bar{\Upsilon}$ with $\bar{\Upsilon}'(0) > 0$. By ODE uniqueness, $\bar{\Upsilon}(y)$ cannot vanish on $(0, \infty)$, so $\bar{\Upsilon}(y) > 0$ for all $y > 0$. Since
  \[
    \frac{\bar{\Upsilon}'(s)}{\bar{\Upsilon}(s)}
    = -\frac{2 + \bar{U}'(s)}{\bar{c}_l s + \bar{U}(s)}
    = -\frac{2\alpha_*}{s} + e_1(s),
    \qquad |e_1(s)| \lesssim s^{-1-\sigma_0} \in L^1([1, \infty)),
  \]
  integrating on $[1, y]$ yields $\lim_{y\to+\infty} y^{2\alpha_*}\bar{\Upsilon}(y) \in (0, \infty)$. Next, define the integrating factor $\mu_0(y) := \exp\bigl(\int_1^y \bar{V}(s)^{-1}\,ds\bigr)$ on $(0, \infty)$; using \eqref{eq:origin_ids} and $|\bar{U}'(s) - \bar{U}'(0)| \lesssim s^{1/2}$ near $0$, we have $\mu_0(y) \asymp y^{1/\bar{V}'(0)}$ near $0^+$ and $\mu_0(y) \asymp y^{\alpha_*}$ as $y \to +\infty$. Since $(\mu_0\bar{\Omega})' = \mu_0\bar{\Upsilon}/\bar{V}$ and $\mu_0(\varepsilon)\bar{\Omega}(\varepsilon) \to 0$ as $\varepsilon \to 0^+$,
  \[
    \mu_0(y)\bar{\Omega}(y) = \int_0^y \frac{\mu_0(s)\bar{\Upsilon}(s)}{\bar{V}(s)}\,ds > 0 \qquad (\forall\, y > 0),
  \]
  proving $\bar{\Omega}(y) > 0$ on $(0, \infty)$. As $s \to +\infty$, the integrand obeys $\mu_0(s)\bar{\Upsilon}(s)/\bar{V}(s) \asymp s^{\alpha_* - 2\alpha_* - 1} = s^{-1-\alpha_*} \in L^1([1, \infty))$, whence $\lim_{y\to+\infty} y^{\alpha_*}\bar{\Omega}(y) \in (0, \infty)$. Substituting into \eqref{eq:profile} immediately yields $|\bar{\Omega}'(y)| \lesssim \langle y\rangle^{-\alpha_* - 1}$ and $|\bar{\Upsilon}'(y)| \lesssim \langle y\rangle^{-2\alpha_* - 1}$, and repeating the four-region Hilbert bound with $\alpha_* \in (0, \frac{1}{2})$ (so $s\langle s\rangle^{-\alpha_*}$ integrates on $[0, y/2]$ to $O(y^{2-\alpha_*})$ without any logarithm) gives $|\Hilb(\bar{\Omega})(y)| \lesssim \langle y\rangle^{-\alpha_*}$.

  \textbf{Part (1), Step 2: Base upgrade $k = 1 \to 2$ (resolving the $y = 0$ indicial resonance).}
  Because $\bar{\Omega}, \bar{\Upsilon} \in C^1(\R)$ and $\bar{U}'' = \Hilb(\bar{\Omega}') \in L^2(\R)$, equation \eqref{eq:profile} implies $\bar{\Omega}', \bar{\Upsilon}' \in H^1_{\mathrm{loc}}(\R \setminus \{0\})$. Differentiating \eqref{eq:profile} once on $\R \setminus \{0\}$ yields
  \begin{equation}\label{eq:diff1_hl}
    \bar{V}\bar{\Upsilon}'' + \bigl(2 + \bar{U}' + \bar{V}'\bigr)\bar{\Upsilon}' = -\bar{\Upsilon}\bar{U}'',
    \qquad
    \bar{V}\bar{\Omega}'' + \bigl(1 + \bar{V}'\bigr)\bar{\Omega}' = \bar{\Upsilon}'.
  \end{equation}
  At $y = 0$, the coefficient of $\bar{\Upsilon}'$ vanishes because $2 + \bar{U}'(0) + \bar{V}'(0) = 0$ by \eqref{eq:origin_ids} (the resonant $k = 1$ indicial eigenvalue). Using $\bar{V}' = \bar{c}_l + \bar{U}'$, we have the \emph{exact algebraic cancellation}
  \[
    2 + \bar{U}'(y) + \bar{V}'(y) = 2\bigl(\bar{U}'(y) - \bar{U}'(0)\bigr),
  \]
  and dividing the first equation of \eqref{eq:diff1_hl} by $\bar{V}(y)$ gives directly
  \[
    \bar{\Upsilon}''(y)
    = -2\,\frac{\bar{U}'(y) - \bar{U}'(0)}{\bar{V}(y)}\,\bar{\Upsilon}'(y) - \frac{\bar{\Upsilon}(y)}{\bar{V}(y)}\,\bar{U}''(y)
    \qquad (y \neq 0).
  \]
  Since $\bar{\Upsilon}/\bar{V} \in L^\infty(\R)$ and $\bar{U}'' \in L^2(\R)$, the second term lies in $L^2(\R)$. For the first term: on $|y| \ge 1$, $\bar{U}' - \bar{U}'(0) \in L^\infty$, $|\bar{V}(y)| \gtrsim |y|$, and $\bar{\Upsilon}' \in L^2(\R)$; on $|y| \le 1$, $\bar{\Upsilon}' \in L^\infty$, $|\bar{V}(y)| \asymp |y|$, and Hardy's inequality gives $\norm{(\bar{U}'(y) - \bar{U}'(0))/y}_{L^2(\R)} \le 2\norm{\bar{U}''}_{L^2(\R)} < \infty$. Because $\bar{\Upsilon}'$ is even and continuous at $0$, $\bar{\Upsilon}''$ has no Dirac mass at $0$, so $\bar{\Upsilon}'' \in L^2(\R)$.

  To prove $\bar{\Omega}'' \in L^2(\R)$, subtract the origin identity $(1 + \bar{V}'(0))\bar{\Omega}'(0) = \bar{\Upsilon}'(0)$ from the second equation of \eqref{eq:diff1_hl} and set $\tilde{g}_1 := \bar{\Omega}' - \bar{\Omega}'(0) \in C(\R)$:
  \[
    \bar{V}(y)\tilde{g}_1'(y) + \bigl(1 + \bar{V}'(y)\bigr)\tilde{g}_1(y) = F_{1, 1}(y) := \bigl(\bar{\Upsilon}'(y) - \bar{\Upsilon}'(0)\bigr) - \bigl(\bar{V}'(y) - \bar{V}'(0)\bigr)\bar{\Omega}'(0).
  \]
  Since $\bar{\Upsilon}'', \bar{V}'' = \bar{U}'' \in L^2(\R)$, Hardy's inequality yields $h_{1, 1}(y) := y^{-1} F_{1, 1}(y) \in L^2(0, 1)$. Fix $r_0 \in (0, 1]$. The indicial exponent at $y = 0$ is $\kappa_0 := \frac{1 + \bar{V}'(0)}{\bar{V}'(0)} = \frac{\bar{c}_l}{\bar{c}_l - 2} > 1$. Because $\bar{U}'' \in L^2(\R)$ gives $|\bar{U}'(y) - \bar{U}'(0)| \lesssim y^{1/2}$ and $|\bar{V}(y) - \bar{V}'(0) y| \lesssim y^{3/2}$ on $(0, r_0]$, the remainder
  \[
    b_{1, 1}(y) := \frac{1 + \bar{V}'(y)}{\bar{V}(y)} - \frac{\kappa_0}{y}
    = \frac{y\bigl(\bar{U}'(y) - \bar{U}'(0)\bigr) - \kappa_0\bigl(\bar{V}(y) - \bar{V}'(0) y\bigr)}{y\bar{V}(y)}
  \]
  obeys $|b_{1, 1}(y)| \lesssim y^{-1/2} \in L^1((0, r_0])$. Thus the integrating factor $\mu_{1, 1}(y) := y^{\kappa_0}\exp\bigl(\int_0^y b_{1, 1}(s)\,ds\bigr) \asymp y^{\kappa_0}$ satisfies $\lim_{\varepsilon\to 0^+} \mu_{1, 1}(\varepsilon)\tilde{g}_1(\varepsilon) = 0$ (as $\tilde{g}_1(0) = 0$ and $\kappa_0 > 1$), giving
  \[
    \left|\frac{\tilde{g}_1(y)}{y}\right|
    = \frac{1}{y\mu_{1, 1}(y)}\left|\int_0^y \frac{\mu_{1, 1}(s)}{\bar{V}(s)} F_{1, 1}(s)\,ds\right|
    \lesssim y^{-\kappa_0 - 1}\int_0^y s^{\kappa_0} |h_{1, 1}(s)|\,ds
    \qquad (0 < y \le r_0).
  \]
  By Hardy's inequality on $L^2(0, r_0)$ (valid since $\kappa_0 + \frac{1}{2} > \frac{3}{2} > 0$), $y^{-1}\tilde{g}_1 \in L^2(0, r_0)$, and the ODE gives $\bar{\Omega}'' = \tilde{g}_1' = \frac{y}{\bar{V}}(h_{1, 1} - (1 + \bar{V}')y^{-1}\tilde{g}_1) \in L^2(0, r_0)$ (and by evenness of $\tilde{g}_1$ and $\tilde{g}_1(0) = 0$, $\bar{\Omega}'' \in L^2(-r_0, r_0)$ with zero jump at $0$). On $|y| \ge r_0$, $\bar{\Omega}'' = (\bar{\Upsilon}' - (1 + \bar{V}')\bar{\Omega}')/\bar{V} \in L^2(\{|y| \ge r_0\})$. Hence $\bar{\Omega}'', \bar{\Upsilon}'' \in L^2(\R)$.

  \textbf{Part (1), Step 3: General $C^\infty$ induction $k \to k + 1$ for $k \ge 2$.}
  Assume inductively that $\bar{\Omega}', \bar{\Upsilon}' \in H^{k-1}(\R)$ for some $k \ge 2$; then $\bar{U}'' = \Hilb(\bar{\Omega}') \in H^{k-1}(\R) \subset H^1(\R) \hookrightarrow L^\infty(\R)$. Differentiating \eqref{eq:profile} $k$ times on $\R \setminus \{0\}$ gives the upper-triangular system
  \begin{align}
    \bar{V}\partial_y^{k+1}\bar{\Upsilon} + p_{2, k}(y)\partial_y^k\bar{\Upsilon} &= -\bar{\Upsilon}\partial_y^k\bar{U}' + R_{2, k}(y), \label{eq:ind_Ups}\\
    \bar{V}\partial_y^{k+1}\bar{\Omega} + p_{1, k}(y)\partial_y^k\bar{\Omega} &= \partial_y^k\bar{\Upsilon} + R_{1, k}(y), \label{eq:ind_Om}
  \end{align}
  where $p_{2, k} := 2 + \bar{U}' + k\bar{V}'$, $p_{1, k} := 1 + k\bar{V}'$, and the remainders $R_{2, k}, R_{1, k}$ are finite linear combinations of products $(\partial_y^j\bar{U}')(\partial_y^{k-j}\bar{\Upsilon})$ ($1 \le j \le k - 1$), $(\partial_y^{j-1}\bar{U}')(\partial_y^{k+1-j}\bar{\Upsilon})$ ($2 \le j \le k$), and $(\partial_y^{j-1}\bar{U}')(\partial_y^{k+1-j}\bar{\Omega})$ ($2 \le j \le k$). Every factor in $R_{2, k}$ and $R_{1, k}$ has derivative order between $1$ and $k - 1$, hence lies in $H^1(\R)$; by the Banach algebra property of $H^1(\R)$, $R_{2, k}, R_{1, k} \in H^1(\R) \hookrightarrow C_b(\R)$.

  In \eqref{eq:ind_Ups}, the indicial exponent at $y = 0$ is $p_{2, k}(0)/\bar{V}'(0) = k - 1 \ge 1 > \frac{1}{2}$, and since $\bar{U}'' \in L^\infty(\R)$ we have $b_{2, k}(y) := \frac{p_{2, k}(y)}{\bar{V}(y)} - \frac{k - 1}{y} \in L^\infty((0, r_0])$. Setting $g_{2, 0} := R_{2, k}(0)/p_{2, k}(0)$ (which vanishes when $k$ is even since $R_{2, k}$ is odd) and $\tilde{g}_2 := \partial_y^k\bar{\Upsilon} - g_{2, 0} \in L^2(0, r_0)$, subtracting $p_{2, k}(0) g_{2, 0} = R_{2, k}(0)$ from \eqref{eq:ind_Ups} gives $\bar{V}\tilde{g}_2' + p_{2, k}\tilde{g}_2 = F_{2, k}$ with $y^{-1} F_{2, k} \in L^2(0, r_0)$ (using $\bar{\Upsilon} \in C^1_{\mathrm{odd}}$, $\partial_y^k\bar{U}' \in L^2$, and Hardy on $R_{2, k} - R_{2, k}(0)$ and $p_{2, k} - p_{2, k}(0)$). Because $\tilde{g}_2 \in L^2(0, r_0)$ and $k - 1 > \frac{1}{2}$, $\liminf_{\varepsilon\to 0^+}\varepsilon^{k-1}|\tilde{g}_2(\varepsilon)| = 0$, so the integrating factor $\mu_{2, k}(y) = y^{k-1}\exp\bigl(\int_0^y b_{2, k}(s)\,ds\bigr) \asymp y^{k-1}$ and Hardy's inequality yield $y^{-1}\tilde{g}_2 \in L^2(0, r_0)$ and $\partial_y^{k+1}\bar{\Upsilon} \in L^2(0, r_0)$. In particular $\tilde{g}_2(0^+) = 0$, so by parity $\partial_y^k\bar{\Upsilon}$ has zero distributional jump at $0$; combining with \eqref{eq:ind_Ups} on $|y| \ge r_0$ yields $\partial_y^{k+1}\bar{\Upsilon} \in L^2(\R)$.

  Now $\partial_y^k\bar{\Upsilon} \in H^1(\R)$, so the right-hand side of \eqref{eq:ind_Om} belongs to $H^1(\R)$ while its indicial exponent is $p_{1, k}(0)/\bar{V}'(0) = k + \frac{2}{\bar{c}_l - 2} > k \ge 2$. Repeating the identical integrating-factor and Hardy argument on \eqref{eq:ind_Om} gives $\partial_y^{k+1}\bar{\Omega} \in L^2(\R)$. By induction, $\bar{\Omega}, \bar{\Upsilon} \in \bigcap_{k \ge 1}\dot H^k(\R) \subset C^\infty_{\mathrm{odd}}(\R)$.

  \textbf{Part (1), Step 4: Pointwise symbol-class decay \eqref{eq:sym_decay} for all $k \ge 0$.}
  Step~1 established \eqref{eq:sym_decay} for $\bar{\Omega}, \bar{\Upsilon}$ at $k \in \{0, 1\}$ and for $\Hilb(\bar{\Omega})$ at $k = 0$. Assume inductively for some $m \ge 1$ that $|\partial_y^j\bar{\Omega}(y)| \lesssim \langle y\rangle^{-\alpha_* - j}$ and $|\partial_y^j\bar{\Upsilon}(y)| \lesssim \langle y\rangle^{-2\alpha_* - j}$ for $0 \le j \le m$, and $|\partial_y^j\Hilb(\bar{\Omega})(y)| \lesssim \langle y\rangle^{-\alpha_* - j}$ for $0 \le j \le m - 1$.
  \begin{itemize}
    \item \emph{Upgrade $\partial_y^{m+1}\bar{\Omega}$:} In \eqref{eq:ind_Om} at $k = m$, the highest derivative of $\bar{U}' = \Hilb(\bar{\Omega})$ appearing in $R_{1, m}$ is $\partial_y^{m-1}\bar{U}'$, which is already bounded pointwise by $\langle y\rangle^{-\alpha_* - m + 1}$. Every term in $p_{1, m}\partial_y^m\bar{\Omega}$, $\partial_y^m\bar{\Upsilon}$, and $R_{1, m}$ is $O(\langle y\rangle^{-\alpha_* - m})$; dividing by $|\bar{V}(y)| \asymp |y|$ on $|y| \ge 1$ gives $|\partial_y^{m+1}\bar{\Omega}(y)| \lesssim \langle y\rangle^{-\alpha_* - m - 1}$ directly.
    \item \emph{Upgrade $\partial_y^m\Hilb(\bar{\Omega})$:} For $y \ge 4$, let $\chi_y \in C_c^\infty([y/4, 2y])$ satisfy $\chi_y \equiv 1$ on $I_1 := [y/2, 3y/2]$ and $|\partial_s^r\chi_y| \lesssim y^{-r}$. Split $\partial_y^m\Hilb(\bar{\Omega})(y) = \Hilb(\partial_y^m\bar{\Omega})(y)$ into $I_1$ and $\R \setminus I_1$. On $I_1$, symmetry around $y$ gives $\mathrm{p.v.}\int_{I_1}\frac{ds}{y - s} = 0$, so subtracting $\partial^m\bar{\Omega}(y)$ introduces no remainder and $|\partial_y^{m+1}\bar{\Omega}| \lesssim y^{-\alpha_* - m - 1}$ yields $\bigl|\mathrm{p.v.}\int_{I_1}\frac{\partial^m\bar{\Omega}(s)}{y - s}\,ds\bigr| = \bigl|\mathrm{p.v.}\int_{I_1}\frac{\partial^m\bar{\Omega}(s) - \partial^m\bar{\Omega}(y)}{y - s}\,ds\bigr| \lesssim y^{-\alpha_* - m}$. On $\R \setminus I_1$, insert $\chi_y + (1 - \chi_y)$: the collar $[y/4, y/2] \cup [3y/2, 2y]$ contributes $O(y^{-\alpha_* - m})$, and integrating by parts $m$ times on $\R \setminus [y/4, 2y]$ yields collar terms of size $O(y^{-\alpha_* - m})$ plus $(-1)^m\int_{\R}(1 - \chi_y(s))\bar{\Omega}(s)\partial_s^m\bigl((y - s)^{-1}\bigr)\,ds$. Pairing $\pm s$ on $|s| \le y/4$ by oddness of $\bar{\Omega}$ gains a factor $|s|/y$, giving $O\bigl(y^{-m-2}\int_0^{y/4} s\langle s\rangle^{-\alpha_*}\,ds\bigr) = O(y^{-\alpha_* - m})$ (no logarithm since $\alpha_* < \frac{1}{2} < 2$), while $[-2y, -y/4]$ and $\{|s| \ge 2y\}$ each contribute $O(y^{-\alpha_* - m})$. Hence $|\partial_y^m\Hilb(\bar{\Omega})(y)| \lesssim \langle y\rangle^{-\alpha_* - m}$.
    \item \emph{Upgrade $\partial_y^{m+1}\bar{\Upsilon}$:} Substituting $|\partial_y^m\bar{U}'(y)| \lesssim \langle y\rangle^{-\alpha_* - m}$ into \eqref{eq:ind_Ups} at $k = m$ and dividing by $|\bar{V}(y)| \asymp |y|$ gives $|\partial_y^{m+1}\bar{\Upsilon}(y)| \lesssim \langle y\rangle^{-2\alpha_* - m - 1}$.
  \end{itemize}
  This completes the induction and proves Part~(1).

  \textbf{Part (2): Verification of (2a) and (2b).}
  For Part~(2a) (Huang--Qin--Wang--Wei \cite{HQWW2025}), \cite[Theorem~1.1, Corollary~3.6, and Corollary~4.6]{HQWW2025} construct an exact smooth odd solution $(\bar{\Omega}, \bar{\Upsilon}, \bar{c}_l)$ with $\bar{c}_l \in (2, 4.53)$, $\bar{\Omega}, \bar{\Upsilon} \in C^\infty_{\mathrm{odd}}(\R) \cap \dot H^1(\R)$ (smoothness is proved in \cite[Theorem~1.1(3)]{HQWW2025}), $\bar{\Omega}'(0) > 0$, $\bar{\Upsilon}'(0) > 0$, far-field decay $O(\langle y\rangle^{-1/\bar{c}_l})$ and $O(\langle y\rangle^{-2/\bar{c}_l})$, and strictly outgoing transport $\bar{V}(y) \ge (\frac{\bar{c}_l}{2} - 1) y > 0$ on $(0, \infty)$ (from $g(x) \ge 1$ in \cite[Corollary~3.6]{HQWW2025}; see also \cite[Theorem~5.2]{HuangLi2026}). Hence Step~4 of Part~(1) upgrades it to full symbol-class admissibility.

  For Part~(2b), suppose $(\omega_\infty, \theta_{\infty, x}, c_{l,\infty}, c_{\omega,\infty})$ satisfies the stated stationary equations, the four weighted memberships $D_x^i\delta\omega \in L^2(\varphi)$, $D_x^i\delta\upsilon \in L^2(\psi)$ ($i = 0, 1$), and the outgoing velocity bounds. From the weight asymptotics $\varphi \asymp x^{-4}\mathbf{1}_{|x|\le 1} + |x|^{-2/3}\mathbf{1}_{|x|>1}$ and $\psi \asymp |x|^{-5}\mathbf{1}_{|x|\le 1} + |x|^{-2/3}\mathbf{1}_{|x|>1}$ we deduce in order:
  \begin{itemize}
    \item \emph{Local regularity and origin slopes on $[-1, 1]$:} On $(0, 1]$, we have $\delta\omega/x^2 \in L^2(0, 1)$ and $\delta\omega'/x \in L^2(0, 1)$, so $(\delta\omega/x)' = \delta\omega'/x - \delta\omega/x^2 \in L^2(0, 1)$. This forces $\lim_{x\to 0^+}\delta\omega(x)/x = 0$ and
    \[
      \left|\frac{\delta\omega(x)}{x}\right| \le x^{1/2}\norm{(\delta\omega/s)'}_{L^2(0, x)} = o(x^{1/2});
    \]
    hence $\delta\omega(x) = o(x^{3/2})$ with $\omega_\infty'(0) = \bar{\omega}'(0) > 0$, and likewise (since $\psi \gtrsim \varphi$ on $(0, 1]$) $\delta\upsilon(x) = o(x^{3/2})$ with $\theta_{\infty, xx}(0) = \bar{\theta}_{xx}(0) > 0$. Moreover, $x\delta\omega' \in L^2(x^{-4})$ and $x\delta\upsilon' \in L^2(x^{-5})$ on $(0, 1]$ give $\delta\omega', \delta\upsilon' \in L^2([-1, 1])$, and since $\bar{\omega}, \bar{\theta}_x \in C^3([-1, 1])$, we have $\omega_\infty', \theta_{\infty, xx} \in L^2([-1, 1])$.
    \item \emph{Far-field value decay on $|x| \ge 1$:} On $[1, \infty)$, $\varphi(x), \psi(x) \asymp x^{-2/3}$, so $\int_1^\infty |(\delta\omega^2 s^{1/3})'|\,ds \lesssim \norm{\delta\omega}_{L^2(\varphi)}^2 + \norm{\delta\omega}_{L^2(\varphi)}\norm{x\delta\omega'}_{L^2(\varphi)} < \infty$ (together with $\liminf_{s\to\infty}\delta\omega(s)^2 s^{1/3} = 0$) gives $|\delta\omega(x)| \lesssim x^{-1/6}$, and similarly $|\delta\upsilon(x)| \lesssim x^{-1/6}$. Combined with $|\bar{\omega}(x)| \lesssim \langle x\rangle^{-1/3}$ and $|\bar{\theta}_x(x)| \lesssim \langle x\rangle^{-2/3}$, this yields the global decay $|\omega_\infty(x)| + |\theta_{\infty, x}(x)| \lesssim \langle x\rangle^{-1/6}$ on $\R$.
    \item \emph{Global $\dot H^1(\R)$ regularity from the stationary equations:} On $|x| \ge 1$, the first stationary equation and the outgoing velocity bound $|c_{l,\infty} x + u_\infty(x)| \ge 0.3|x|$ yield directly (without assuming $\bar{\omega}' \in L^2(\R)$)
    \[
      |\omega_\infty'(x)| = \frac{|c_{\omega,\infty}\omega_\infty(x) + \theta_{\infty, x}(x)|}{|c_{l,\infty} x + u_\infty(x)|} \lesssim \langle x\rangle^{-7/6} \in L^2\bigl(\{|x| \ge 1\}\bigr).
    \]
    Combining with $\omega_\infty' \in L^2([-1, 1])$ gives $\omega_\infty' \in L^2(\R)$, hence $u_{\infty, xx} = \Hilb(\omega_\infty') \in L^2(\R)$. Since $|\omega_\infty(x)| \lesssim \langle x\rangle^{-1/6}$ also places $\omega_\infty \in L^p(\R)$ for all $p > 6$, we obtain $u_{\infty, x} = \Hilb(\omega_\infty) \in L^p(\R) \cap \dot H^1(\R) \hookrightarrow C_b(\R)$. Substituting $u_{\infty, x} \in L^\infty(\R)$ into the second stationary equation on $|x| \ge 1$ gives
    \[
      |\theta_{\infty, xx}(x)| = \frac{|(2c_{\omega,\infty} - u_{\infty, x}(x))\theta_{\infty, x}(x)|}{|c_{l,\infty} x + u_\infty(x)|} \lesssim \langle x\rangle^{-7/6} \in L^2\bigl(\{|x| \ge 1\}\bigr),
    \]
    which combined with $\theta_{\infty, xx} \in L^2([-1, 1])$ yields $\theta_{\infty, xx} \in L^2(\R)$ and hence $\omega_\infty, \theta_{\infty, x} \in C_{\mathrm{odd}}(\R) \cap \dot H^1(\R)$.
  \end{itemize}
  Next, since $c_{l,\infty} > 0$, $|u_\infty(x)| \lesssim |x|^{5/6} = o(x)$ as $x \to +\infty$, and $c_{l,\infty} x + u_\infty(x)$ is continuous and nonvanishing on $(0, \infty)$ by $|c_{l,\infty} x + u_\infty(x)| \ge 0.3|x|$, we have $c_{l,\infty} x + u_\infty(x) \ge 0.3 x$ for all $x > 0$. Set $\lambda_{\mathrm{sc}} := -1/c_{\omega,\infty} > 0$ and $(\bar{\Omega}, \bar{\Upsilon}, \bar{c}_l) := (\lambda_{\mathrm{sc}}\omega_\infty, \lambda_{\mathrm{sc}}^2\theta_{\infty, x}, \lambda_{\mathrm{sc}} c_{l,\infty})$. Multiplying the first stationary equation by $\lambda_{\mathrm{sc}}^2$ and the second by $\lambda_{\mathrm{sc}}^3$ shows that the squared normalization $\bar{\Upsilon} = \lambda_{\mathrm{sc}}^2\theta_{\infty, x}$ is uniquely required to balance $\bar{V}\bar{\Omega}' + \bar{\Omega} = \bar{\Upsilon}$ (and $\bar{V}\bar{\Upsilon}' + (2 + \bar{U}')\bar{\Upsilon} = 0$) in \eqref{eq:profile}, notwithstanding the single-power display slip in \cite[eq.~(1.3)]{ChenHouHuang2022}. Thus $(\bar{\Omega}, \bar{\Upsilon}, \bar{c}_l)$ solves \eqref{eq:profile} in $C_{\mathrm{odd}}(\R) \cap \dot H^1(\R)$ with $\bar{V}(y) \ge 0.3\lambda_{\mathrm{sc}} y$ on $(0, \infty)$, $\bar{\Omega}'(0), \bar{\Upsilon}'(0) > 0$, and decay $O(\langle y\rangle^{-1/6})$. Because $\bar{U}' = \Hilb(\bar{\Omega}) \in C(\R)$, $\bar{V} \in C^1(\R)$ satisfies $\bar{V}'(0) \ge 0.3\lambda_{\mathrm{sc}} > 0$. The equations \eqref{eq:profile} then show $\bar{\Omega}, \bar{\Upsilon} \in C^1(\R \setminus \{0\})$ with finite limits $\lim_{y\to 0^+}\bar{\Upsilon}'(y) = -\frac{2 + \bar{U}'(0)}{\bar{V}'(0)}\bar{\Upsilon}'(0)$ and $\lim_{y\to 0^+}\bar{\Omega}'(y) = \frac{\bar{\Upsilon}'(0) - \bar{\Omega}'(0)}{\bar{V}'(0)}$; by the mean value theorem, these limits equal $\bar{\Upsilon}'(0)$ and $\bar{\Omega}'(0)$, so $\bar{\Omega}, \bar{\Upsilon} \in C^1_{\mathrm{odd}}(\R) \cap \dot H^1(\R)$. In particular, $-\frac{2 + \bar{U}'(0)}{\bar{V}'(0)}\bar{\Upsilon}'(0) = \bar{\Upsilon}'(0) > 0$ yields \eqref{eq:origin_ids}, whence $\bar{V}'(0) = \frac{\bar{c}_l}{2} - 1 \ge 0.3\lambda_{\mathrm{sc}} > 0$ and therefore $\bar{c}_l > 2$. Applying Part~(1) establishes admissibility.
\end{proof}

\section{Nonsingular Weighted $H^2_{\mathrm{odd}}(\R; W_0)^2$ Semigroup Theory and Spectral Split}\label{sec:spectral}

Fix an admissible profile $(\bar{\Omega}, \bar{\Upsilon}, \bar{c}_l)$ ($\alpha_* = 1/\bar{c}_l \in (0, \frac{1}{2})$), fractional orders $\alpha, \beta \in (0, \alpha_*)$, and $\nu_1, \nu_2 \ge 0$. Under fixed self-similar coordinates
\[
  y = \frac{x}{(T - t)^{\bar{c}_l}}, \qquad \tau = -\log(T - t),
  \qquad \omega(x, t) = (T - t)^{-1}\Omega(y, \tau),
  \qquad \upsilon(x, t) = (T - t)^{-2}\Upsilon(y, \tau),
\]
system \eqref{eq:fhl_uv} transforms into
\[
\begin{cases}
  \partial_\tau \Omega + (\bar{c}_l y + U[\Omega])\Omega_y + \Omega = \Upsilon - \nu_1 e^{-\kappa_1\tau}(-\Delta)^{\alpha/2}\Omega, \\
  \partial_\tau \Upsilon + (\bar{c}_l y + U[\Omega])\Upsilon_y + \bigl(2 + \Hilb(\Omega)\bigr)\Upsilon = -\nu_2 e^{-\kappa_2\tau}(-\Delta)^{\beta/2}\Upsilon,
\end{cases}
\]
where $\kappa_1 := 1 - \alpha\bar{c}_l > 0$ and $\kappa_2 := 1 - \beta\bar{c}_l > 0$. Setting $F = (f, g) := (\Omega - \bar{\Omega}, \Upsilon - \bar{\Upsilon})$ yields the perturbation system
\begin{equation}\label{eq:F_pde}
  \partial_\tau F + \mathcal{L}_* F = \mathcal{N}(F) - \mathcal{D}_\nu(\tau) F + \mathcal{F}_{\mathrm{visc}}(\tau),
\end{equation}
where
\begin{align*}
  \mathcal{L}_*(f, g) &:= \begin{pmatrix} \bar{V} f_y + f - g + \bar{\Omega}' U[f] \\ \bar{V} g_y + (2 + \bar{U}')g + \bar{\Upsilon}\Hilb(f) + \bar{\Upsilon}' U[f] \end{pmatrix}, &
  \mathcal{N}(f, g) &:= \begin{pmatrix} -U[f] f_y \\ -U[f] g_y - \Hilb(f) g \end{pmatrix}, \\
  \mathcal{D}_\nu(\tau)(f, g) &:= \begin{pmatrix} \nu_1 e^{-\kappa_1\tau}(-\Delta)^{\alpha/2} f \\ \nu_2 e^{-\kappa_2\tau}(-\Delta)^{\beta/2} g \end{pmatrix}, &
  \mathcal{F}_{\mathrm{visc}}(\tau) &:= \begin{pmatrix} -\nu_1 e^{-\kappa_1\tau}(-\Delta)^{\alpha/2}\bar{\Omega} \\ -\nu_2 e^{-\kappa_2\tau}(-\Delta)^{\beta/2}\bar{\Upsilon} \end{pmatrix}.
\end{align*}

\subsection{Annular damping weight and ordered parameter selection}

Fix once and for all a decaying weight exponent $\gamma \in (1 - 2\alpha_*, 1)$ (nonempty since $\alpha_* > 0$). Let $\alpha_{\min}$ be the minimum over active dissipation orders ($\min(\alpha, \beta)$ if $\nu_1, \nu_2 > 0$; $\alpha$ if $\nu_1 > 0, \nu_2 = 0$; $\beta$ if $\nu_1 = 0, \nu_2 > 0$; $\frac{1}{2}$ if $\nu_1 = \nu_2 = 0$), and define the positive higher-weight exponents
\begin{equation}\label{eq:p1_def}
  p_1 := \frac{1}{2},
  \qquad
  p_1' := \frac{1}{2} + \varepsilon',
  \qquad
  \varepsilon' := \frac{1}{2}\min\!\left(\frac{\alpha_{\min}}{4},\; \frac{1 - \gamma}{16},\; \frac{\alpha_*}{4}\right) > 0.
\end{equation}
For any smooth positive even function $\rho \in C_b^\infty(\R)$ (to be fixed in Lemma~\ref{lem:rho}), write $W_0(y) := \langle y\rangle^{-\gamma}\rho(y)$ and $W_{p, \infty}(y) := \langle y\rangle^{2p}\rho(y)$ ($p \in \{p_1, p_1'\}$). Integrating the local transport-damping terms $\partial_y^m(\bar{V} f_y + f)$ and $\partial_y^m(\bar{V} g_y + (2 + \bar{U}') g)$ by parts against $\langle y\rangle^{2q}\rho(y)$ produces the accretive (positive-is-damping) local coefficients
\begin{align*}
  D_{f, m, q}(y) &:= 1 + \Bigl(m - \frac{1}{2}\Bigr)\bar{V}'(y) - q\,\frac{y\bar{V}(y)}{1 + y^2} - \frac{1}{2}\bar{V}(y)\frac{\rho'(y)}{\rho(y)}, \\
  D_{g, m, q}(y) &:= 2 + \bar{U}'(y) + \Bigl(m - \frac{1}{2}\Bigr)\bar{V}'(y) - q\,\frac{y\bar{V}(y)}{1 + y^2} - \frac{1}{2}\bar{V}(y)\frac{\rho'(y)}{\rho(y)}.
\end{align*}
We use $q = -\gamma/2$ for $m \in \{0, 2\}$ (weight $W_0$) and $q = p \in \{p_1, p_1'\}$ for $m \in \{1, 4\}$ (weight $W_{p, \infty}$).

\begin{lemma}[Annular Damping Weight $\rho$ and Parameter Ordering]\label{lem:rho}
  For the fixed $\gamma \in (1 - 2\alpha_*, 1)$ and $p_1, p_1'$ in \eqref{eq:p1_def}, there exist positive constants $\varepsilon_0, M_g, \varepsilon_4, M_4$ (with $M_4 \ge 16$), $r_{\mathrm{in}} \in (0, 1)$, $R_0 > 1$, $\delta_0, \delta_2, \delta_4 > 0$, and a smooth even function $\rho(y) = e^{\kappa(y)} \in C_b^\infty(\R)$ with $0 < c_\rho \le \rho(y) \le 1$, $\kappa'(y) \le 0$ on $[0, \infty)$, and $\operatorname{supp}(\kappa') \subset [r_{\mathrm{in}}/2, 2R_0] \cup [-2R_0, -r_{\mathrm{in}}/2]$ such that:
  \begin{enumerate}
    \item for $m = 2$, $q = -\gamma/2$ and all $y \in \R$:
    \[
      D_{f, 2, -\gamma/2}(y) - \varepsilon_0 - \frac{1}{2\sqrt{M_g}} \ge 2\delta_2,
      \qquad
      D_{g, 2, -\gamma/2}(y) - \frac{1}{2\sqrt{M_g}} - \frac{M_g}{4\varepsilon_0}\bar{\Upsilon}(y)^2 \ge 2\delta_2;
    \]
    \item for $m = 0$, $q = -\gamma/2$ and all $|y| \ge r_{\mathrm{in}}$:
    \[
      D_{f, 0, -\gamma/2}(y) - \varepsilon_0 - \frac{1}{2\sqrt{M_g}} \ge 2\delta_0,
      \qquad
      D_{g, 0, -\gamma/2}(y) - \frac{1}{2\sqrt{M_g}} - \frac{M_g}{4\varepsilon_0}\bar{\Upsilon}(y)^2 \ge 2\delta_0;
    \]
    \item for $m = 4$, both $p \in \{p_1, p_1'\}$, and all $y \in \R$:
    \[
      D_{f, 4, p}(y) - \varepsilon_4 - \frac{1}{2\sqrt{M_4}} \ge 2\delta_4,
      \qquad
      D_{g, 4, p}(y) - \frac{1}{2\sqrt{M_4}} - \frac{M_4}{4\varepsilon_4}\bar{\Upsilon}(y)^2 \ge 2\delta_4.
    \]
  \end{enumerate}
\end{lemma}

\begin{proof}
  Using \eqref{eq:origin_ids} and $\bar{U}'(y) \to 0$, $\bar{V}(y)/y \to \bar{c}_l$, $\bar{V}'(y) \to \bar{c}_l$ as $|y| \to \infty$, the bare ($\rho \equiv 1$) endpoint limits are strictly positive:
  \begin{align*}
    D_{f, 2, -\gamma/2}^0(0) &= \frac{3\bar{c}_l - 2}{4} > 1, &
    D_{g, 2, -\gamma/2}^0(0) &= \frac{\bar{c}_l - 2}{4} > 0, \\
    D_{f, 2, -\gamma/2}^0(\infty) &= 1 + \frac{3 + \gamma}{2}\bar{c}_l > 4, &
    D_{g, 2, -\gamma/2}^0(\infty) &= 2 + \frac{3 + \gamma}{2}\bar{c}_l > 5, \\
    D_{f, 0, -\gamma/2}^0(\infty) &= 1 - \frac{1 - \gamma}{2}\bar{c}_l > 0, &
    D_{g, 0, -\gamma/2}^0(\infty) &= 2 - \frac{1 - \gamma}{2}\bar{c}_l > 1, \\
    D_{f, 4, p}^0(0) &= \frac{7\bar{c}_l - 10}{4} > 1, &
    D_{g, 4, p}^0(0) &= \frac{5(\bar{c}_l - 2)}{4} > 0, \\
    D_{f, 4, p}^0(\infty) &= 1 + \Bigl(\frac{7}{2} - p\Bigr)\bar{c}_l > 6, &
    D_{g, 4, p}^0(\infty) &= 2 + \Bigl(\frac{7}{2} - p\Bigr)\bar{c}_l > 7,
  \end{align*}
  where $D_{f, 0, -\gamma/2}^0(\infty) > 0$ holds precisely because $\gamma > 1 - 2/\bar{c}_l$, and $D_{g, 4, p}^0(0) = 2 + \bar{U}'(0) + \frac{7}{2}\bar{V}'(0) = \frac{5(\bar{c}_l - 2)}{4} > 0$ holds for every $\bar{c}_l > 2$.

  First fix $\varepsilon_0, M_g, \varepsilon_4 > 0$ and $M_4 \ge 16$ (depending solely on $\bar{c}_l$ and $\gamma$) so small/large that $\varepsilon_0 + \frac{1}{2\sqrt{M_g}}$ is strictly below the minimum of the six $m \in \{0, 2\}$ endpoint limits and $\varepsilon_4 + \frac{1}{2\sqrt{M_4}}$ is strictly below the minimum of the four $m = 4$ endpoint limits (in particular, taking $M_4 \ge \max\bigl(16,\, 16(\frac{5(\bar{c}_l - 2)}{4})^{-2}\bigr)$ ensures $\frac{1}{2\sqrt{M_4}} \le \frac{1}{8} D_{g, 4, p}^0(0)$), leaving strictly positive margins $\ge 4\delta_* > 0$. Next, because $\bar{\Upsilon}(0) = 0$ and $\lim_{|y|\to\infty}\bar{\Upsilon}(y) = 0$, continuity of the bare coefficients and of $\bar{\Upsilon}$ yields $r_{\mathrm{in}} \in (0, 1)$ and $R_0 > 1$ (depending only on $\bar{\Upsilon}, \bar{V}, \bar{U}', \varepsilon_0, M_g, \varepsilon_4, M_4$) such that all inequalities in (1) and (3) hold with $\rho \equiv 1$ on $\{|y| \le r_{\mathrm{in}}\} \cup \{|y| \ge R_0\}$ (with margin $\ge 2\delta_*$), and (2) holds with $\rho \equiv 1$ on $\{|y| \ge R_0\}$ (with margin $\ge 2\delta_*$).

  Finally, choose an even smooth bump $\zeta_{\mathrm{ann}} \in C_c^\infty(\R)$ with $0 \le \zeta_{\mathrm{ann}} \le 1$, $\zeta_{\mathrm{ann}} \equiv 1$ on $[r_{\mathrm{in}}, R_0]$, and $\operatorname{supp}(\zeta_{\mathrm{ann}}) \cap [0, \infty) \subset [r_{\mathrm{in}}/2, 2R_0]$. Define $\kappa(y) := -A\int_0^{|y|}\zeta_{\mathrm{ann}}(s)\,ds$ and $\rho(y) := e^{\kappa(y)}$. Since $-\frac{1}{2}\bar{V}(y)\frac{\rho'(y)}{\rho(y)} = \frac{A}{2}\operatorname{sgn}(y)\bar{V}(y)\zeta_{\mathrm{ann}}(y) \ge 0$ everywhere on $\R$ and $\inf_{y \in [r_{\mathrm{in}}, R_0]}\bar{V}(y) > 0$ by (A2), taking $A > 0$ sufficiently large raises all six expressions on $[r_{\mathrm{in}}, R_0]$ above $2\delta_*$ while never decreasing them elsewhere. Setting $\delta_0 = \delta_2 = \delta_4 := \delta_*$ completes the proof.
\end{proof}

From this point forward, the weight $W_0(y) := \langle y\rangle^{-\gamma}\rho(y) \in A_2(\R)$ (since $\gamma \in (0, 1)$ and $0 < c_\rho \le \rho \le 1$) and $a(y) := W_0(y)^{1/2}$ are permanently fixed. Define the Hilbert space $\mathcal{X} := H^2_{\mathrm{odd}}(\R; W_0)^2$ with inner product
\begin{equation}\label{eq:X_ip}
  \ip{(f, g)}{(\tilde{f}, \tilde{g})}_{\mathcal{X}}
  := \int_{\R} \bigl(f''\tilde{f}'' + M_g g''\tilde{g}''\bigr) W_0\,dy
     + \Lambda\int_{\R} \bigl(f\tilde{f} + M_g g\tilde{g}\bigr) W_0\,dy,
\end{equation}
where $\Lambda > 0$ is chosen in Proposition~\ref{prop:spectral}. Because $|W_0'/W_0| \le C_W$ on $\R$, integrating $\int W_0 (h')^2\,dy = -\int W_0 h'' h\,dy - \int W_0' h' h\,dy$ by parts yields the weighted interpolation inequality
\begin{equation}\label{eq:W0_interp}
  \norm{h'}_{L^2(W_0)} \le \varepsilon\norm{h''}_{L^2(W_0)} + C_\varepsilon\norm{h}_{L^2(W_0)}
  \qquad (\forall\, \varepsilon > 0,\; h \in H^2(\R; W_0)),
\end{equation}
so \eqref{eq:X_ip} is equivalent to the standard $H^2(\R; W_0)^2$ norm for every $\Lambda > 0$.

\subsection{Hilbert commutator and finite-codimensional spectral split}

We recall the elementary Fourier-side Hilbert commutator bound used in Section~\ref{sec:energies}.

\begin{lemma}[Hilbert Transform Commutator]\label{lem:comm}
  For every integer $m \ge 1$ there exists $C_m > 0$ such that for all $g \in H^{m+1}(\R)$ and $f \in H^m(\R)$,
  \[
    \norm{[g, \Hilb]\partial_y^m f}_{L^2(\R)} \le C_m\norm{g}_{H^{m+1}(\R)}\norm{f}_{L^2(\R)}.
  \]
\end{lemma}

\begin{proof}
  In Fourier variables,
  \[
    \widehat{[g, \Hilb]\partial_y^m f}(\xi)
    = \frac{1}{\sqrt{2\pi}}\int_{\R} (-i)\bigl(\operatorname{sgn}(\zeta) - \operatorname{sgn}(\xi)\bigr)(i\zeta)^m\widehat{g}(\xi - \zeta)\widehat{f}(\zeta)\,d\zeta.
  \]
  The factor $\operatorname{sgn}(\zeta) - \operatorname{sgn}(\xi)$ vanishes unless $\xi$ and $\zeta$ have opposite signs, in which case $|\zeta| \le |\xi - \zeta|$. Young's convolution inequality and Cauchy--Schwarz give
  \[
    \norm{[g, \Hilb]\partial_y^m f}_{L^2}
    \le \frac{2}{\sqrt{2\pi}}\norm{|\xi|^m\widehat{g}(\xi)}_{L^1}\norm{f}_{L^2}
    \le C_m\norm{g}_{H^{m+1}}\norm{f}_{L^2}. \qedhere
  \]
\end{proof}

\begin{proposition}[Semigroup Generation and Finite-Codimensional Spectral Split]\label{prop:spectral}
  Consider $-\mathcal{L}_*$ on $\mathcal{X} = H^2_{\mathrm{odd}}(\R; W_0)^2$ with maximal domain $D(\mathcal{L}_*) := \{F \in \mathcal{X} : \bar{V} F_y \in \mathcal{X}\}$. Then:
  \begin{enumerate}
    \item $-\mathcal{L}_*$ generates a strongly continuous semigroup $S(\tau) = e^{-\tau\mathcal{L}_*}$ on $\mathcal{X}$, and $C_{c,\mathrm{odd}}^\infty(\R)^2$ is a core for $\mathcal{L}_*$.
    \item There exist $\mu_* > 0$, a finite-dimensional $S(\tau)$-invariant subspace $\mathcal{X}_u \subset \mathcal{X}$ with $2 \le d := \dim\mathcal{X}_u < \infty$ and bounded spectral projection $P_u : \mathcal{X} \to \mathcal{X}_u$, and complementary stable subspace $\mathcal{X}_s := (I - P_u)\mathcal{X}$ ($P_s := I - P_u$) such that
    \begin{equation}\label{eq:semigroup_decay}
      \norm{S(\tau) P_s F}_{\mathcal{X}} \le C_S e^{-\mu_*\tau}\norm{P_s F}_{\mathcal{X}}
      \qquad (\forall\, \tau \ge 0,\; F \in \mathcal{X}),
    \end{equation}
    while every eigenvalue $\lambda \in \sigma(-\mathcal{L}_u)$ of $-\mathcal{L}_u := -\mathcal{L}_*|_{\mathcal{X}_u}$ satisfies $\operatorname{Re}\lambda \ge 0$.
    \item For every $\gamma_0 > 0$, there exists an inner product $\ip{\cdot}{\cdot}_u$ on $\mathcal{X}_u$ (norm $\norm{b}_u := \ip{b}{b}_u^{1/2}$) such that
    \begin{equation}\label{eq:lyap_u}
      \ip{(-\mathcal{L}_u + \gamma_0 I)b}{b}_u \ge \frac{\gamma_0}{2}\norm{b}_u^2
      \qquad (\forall\, b \in \mathcal{X}_u).
    \end{equation}
  \end{enumerate}
\end{proposition}

\begin{proof}
  \textbf{Step 1: $C_0$-semigroup generation and $C_{c,\mathrm{odd}}^\infty(\R)^2$ core.}
  Define pure transport $\mathcal{A}_0(f, g) := (-\bar{V} f_y, -\bar{V} g_y)$ on $D_{\max} := \{F \in \mathcal{X} : \bar{V} F_y \in \mathcal{X}\}$. Since $\bar{V} \in C^\infty_{\mathrm{odd}}(\R)$ has $|\bar{V}'| \le C$, the flow $\partial_\tau\Phi_\tau(y) = \bar{V}(\Phi_\tau(y))$, $\Phi_0(y) = y$, consists of global $C^\infty$ odd diffeomorphisms satisfying $\langle \Phi_{-\tau}(y)\rangle \asymp_\tau \langle y\rangle$ and $|\partial_y^j\Phi_{-\tau}| \lesssim_\tau 1$ ($j = 1, 2, 3$) on compact $\tau$-intervals; hence $W_0(\Phi_\tau(y)) \asymp_\tau W_0(y)$ and $(S_0(\tau) F)(y) := F(\Phi_{-\tau}(y))$ is a $C_0$-group on $\mathcal{X}$ leaving $C_{c,\mathrm{odd}}^\infty(\R)^2$ invariant. By \cite[Proposition~II.1.7]{EngelNagel2000}, $C_{c,\mathrm{odd}}^\infty(\R)^2$ is a core for the generator $G$ of $S_0$, so $G \subset \mathcal{A}_0$. Note that the maximal distributional transport realization $\mathcal{A}_0$ on $D_{\max}$ is closed (since $\bar{V} \in C^\infty(\R)$ implies that $F_n \to F$ and $-\bar{V} F_n' \to H$ in $\mathcal{X}$ pass to $-\bar{V} F' = H$ in $\mathcal{D}'(\R)$, hence $F \in D_{\max}$). Conversely, for any $F \in D_{\max}$, smooth cutoffs $\psi_L F$ satisfy $\psi_L F \to F$ and $\bar{V}(\psi_L F)' \to \bar{V} F'$ in $\mathcal{X}$ as $L \to \infty$ (since $|\bar{V}\psi_L^{(j)}| \lesssim L^{1-j}\mathbf{1}_{L \le |y| \le 2L}$), and Friedrichs mollification on $[-2L, 2L]$ (where $W_0 \asymp_L 1$) yields $C_{c,\mathrm{odd}}^\infty(\R)^2$ approximations in the graph norm; because $G$ is closed and agrees with $\mathcal{A}_0$ on $C_{c,\mathrm{odd}}^\infty(\R)^2$, this proves $G = \mathcal{A}_0$ and $D(\mathcal{A}_0) = D_{\max}$.

  Now decompose $\mathcal{L}_* = -\mathcal{A}_0 + \mathcal{B}$. Since $W_0 \in A_2(\R)$, $\Hilb$ is bounded on $H^2(\R; W_0)$ by \cite{HuntMuckenhouptWheeden1973}, so $(f, g) \mapsto (f - g, (2 + \bar{U}')g + \bar{\Upsilon}\Hilb(f))$ is bounded on $\mathcal{X}$. Moreover, by Cauchy--Schwarz and $W_0 \in A_2(\R)$,
  \begin{equation}\label{eq:U_W0_bound}
    |U[f](y)| \le \left(\int_0^{|y|} W_0(s)^{-1}\,ds\right)^{1/2}\norm{\Hilb(f)}_{L^2(W_0)}
    \lesssim \langle y\rangle^{\frac{1+\gamma}{2}}\norm{f}_{L^2(W_0)}.
  \end{equation}
  Multiplying by $W_0(y)^{1/2}|\partial_y^j\bar{\Omega}'(y)| \lesssim \langle y\rangle^{-\frac{\gamma}{2} - \alpha_* - 1 - j}$ cancels $\gamma/2$ exactly and leaves $\langle y\rangle^{-\frac{1}{2} - \alpha_* - j} \in L^2(\R)$ for all $j \ge 0$, while derivatives hitting $U[f]$ produce $\Hilb(f), \Hilb(f') \in L^2(W_0)$ multiplied by $\partial_y^r\bar{\Omega}' \in L^\infty(\R)$ (and similarly for $\bar{\Upsilon}' U[f]$). Thus $\mathcal{B} \in \mathcal{B}(\mathcal{X})$, so $-\mathcal{L}_*$ generates a $C_0$-semigroup $S(\tau)$ on $\mathcal{X}$ with $D(\mathcal{L}_*) = D_{\max}$ and core $C_{c,\mathrm{odd}}^\infty(\R)^2$.

  \textbf{Step 2: Dissipative-plus-compact splitting.}
  Recall $a := W_0^{1/2}$, fix $R_{\mathrm{sp}} := 1 > r_{\mathrm{in}}$ (with $r_{\mathrm{in}} \in (0, 1)$ from Lemma~\ref{lem:rho}), let $\chi_{R_{\mathrm{sp}}} \in C_c^\infty([-2R_{\mathrm{sp}}, 2R_{\mathrm{sp}}])$ be even with $0 \le \chi_{R_{\mathrm{sp}}} \le 1$ and $\chi_{R_{\mathrm{sp}}} \equiv 1$ on $[-R_{\mathrm{sp}}, R_{\mathrm{sp}}]$, and let $\widehat{S_N h}(\xi) := m_N(\xi)\widehat{h}(\xi)$ be an even smooth compactly supported Fourier cutoff with $m_N \in C_c^\infty([-2N, 2N])$, $0 \le m_N \le 1$, and $m_N \equiv 1$ on $[-N, N]$ (so $S_N$ is smoothing of all orders and $\norm{(I - S_N)h}_{L^2} \le N^{-2}\norm{h''}_{L^2}$). Define the $L^2(W_0)$-symmetric compact operator $P_{R_{\mathrm{sp}}, N} h := a^{-1}\chi_{R_{\mathrm{sp}}} S_N(a\chi_{R_{\mathrm{sp}}} h)$ and the commutator $\mathcal{R}_{\mathrm{top}}(f) := \frac{\bar{\Upsilon}}{a}[a, \Hilb](f) = \bar{\Upsilon}\Hilb(f) - \frac{\bar{\Upsilon}}{a}\Hilb(af)$. Split $\mathcal{L}_* = \mathcal{D} + \mathcal{K}$, where
  \begin{align*}
    \mathcal{K}(f, g) &:= \begin{pmatrix} \bar{\Omega}' U[f] - M_0 P_{R_{\mathrm{sp}}, N} f \\ \bar{\Upsilon}' U[f] + \mathcal{R}_{\mathrm{top}}(f) - M_0 P_{R_{\mathrm{sp}}, N} g \end{pmatrix}, \\
    \mathcal{D}(f, g) &:= \begin{pmatrix} \bar{V} f_y + f - g + M_0 P_{R_{\mathrm{sp}}, N} f \\ \bar{V} g_y + (2 + \bar{U}')g + \frac{\bar{\Upsilon}}{a}\Hilb(af) + M_0 P_{R_{\mathrm{sp}}, N} g \end{pmatrix},
  \end{align*}
  with $M_0, \Lambda, N > 0$ fixed sequentially below.

  \emph{Compactness of $\mathcal{K}$ on $\mathcal{X}$:}
  (a) Since $m_N \in C_c^\infty([-2N, 2N])$, $P_{R_{\mathrm{sp}}, N}$ maps $H^2(W_0)$ boundedly into $H^4([-2R_{\mathrm{sp}}, 2R_{\mathrm{sp}}]) \Subset H^2(W_0)$.
  (b) For $\bar{\Omega}' U[f]$ (and similarly $\bar{\Upsilon}' U[f]$): in $L^2(W_0)$ and after $\partial_y^2$, the $U[f]$ terms obey $W_0^{1/2}|\partial_y^j\bar{\Omega}'||U[f]| \lesssim \langle y\rangle^{-\frac{1}{2} - \alpha_* - j}\norm{f}_{L^2(W_0)}$, while the terms $2\bar{\Omega}''\Hilb(f) + \bar{\Omega}'\Hilb(f')$ multiply functions bounded from $H^2(W_0) \to H^1(W_0)$ by smooth multipliers vanishing at infinity together with all derivatives; hence spatial cutoffs $\psi_L\bar{\Omega}' U[\cdot]$ converge in operator norm as $L \to \infty$ and are compact by Rellich--Kondrachov.
  (c) For $\mathcal{R}_{\mathrm{top}}(f)$: we have $a\mathcal{R}_{\mathrm{top}}(f) = \mathcal{T}_{\mathrm{HS}}(af)$, where $(\mathcal{T}_{\mathrm{HS}} h)(y) := \int_{\R} K_0(y, s) h(s)\,ds$ has kernel
  \[
    K_0(y, s) := \frac{\bar{\Upsilon}(y)}{\pi}\,\frac{a(y) - a(s)}{a(s)(y - s)}.
  \]
  We verify $K_0 \in L^2(\R^2)$ (hence $\mathcal{T}_{\mathrm{HS}}$ is Hilbert--Schmidt on $L^2(\R)$): on $|y - s| \le \frac{1}{2}\langle y\rangle$, $|a(y) - a(s)|/(a(s)|y - s|) \lesssim \langle y\rangle^{-1}$ gives $|K_0| \lesssim \langle y\rangle^{-2\alpha_* - 1}$, whose $L^2_s$-norm squared is $O(\langle y\rangle^{-4\alpha_* - 1})$; on $|s| \le \frac{1}{2}|y|$ and on the off-diagonal annulus $\frac{1}{2}|y| < |s| < 2|y|$, $a(y)/a(s) \lesssim 1$ and $|y - s| \asymp \langle y\rangle$ again yield $L^2_s$-norm squared $O(\langle y\rangle^{-4\alpha_* - 1})$; finally, on $|s| \ge 2\max(|y|, 1)$, $a(y)/a(s) \lesssim (|s|/\langle y\rangle)^{\gamma/2}$ gives $|K_0(y, s)| \lesssim \langle y\rangle^{-2\alpha_* - \gamma/2} |s|^{\gamma/2 - 1}$, and because $\gamma < 1$ makes $\gamma - 2 < -1$,
  \[
    \int_{|s| \ge 2\max(|y|, 1)} |K_0(y, s)|^2\,ds
    \lesssim \langle y\rangle^{-4\alpha_* - \gamma}\int_{2\max(|y|, 1)}^\infty s^{\gamma - 2}\,ds
    \lesssim \langle y\rangle^{-4\alpha_* - 1} \in L^1_y(\R).
  \]
  Furthermore, differentiating $\mathcal{R}_{\mathrm{top}}(f) = \bar{\Upsilon}\Hilb(f) - \frac{\bar{\Upsilon}}{a}\Hilb(af)$ twice gives
  \[
    a\,\partial_y^2\mathcal{R}_{\mathrm{top}}(f) = \mathcal{T}_{\mathrm{HS}}(a f'') + a\mathcal{R}_{\mathrm{low}}(f),
  \]
  where every term of $a\mathcal{R}_{\mathrm{low}}(f)$ is a smooth decaying multiplier (a derivative of $\bar{\Upsilon}$, or $\bar{\Upsilon}$ times powers of $a'/a, a''/a$, vanishing at infinity with all derivatives) applied to an operator bounded from $H^2(W_0) \to H^1(\R)$ (namely $a\Hilb(f')$, $a\Hilb(f)$, or $\Hilb(h)$ for $h \in \{af, a'f, af', a''f, a'f'\}$). Hence $\mathcal{R}_{\mathrm{top}}$ is compact on $H^2(W_0)$, proving $\mathcal{K}$ is compact on $\mathcal{X}$.

  \emph{Coercivity of $\mathcal{D}$ on $\mathcal{X}$:} For $F = (f, g) \in C_{c,\mathrm{odd}}^\infty(\R)^2$ (extending to $D(\mathcal{L}_*)$ by Step~1):
  \begin{itemize}
    \item \emph{$L^2(W_0)$ component:} Integrating $\bar{V} f_y, \bar{V} g_y$ by parts and applying Young's inequality to $-g f$ and to $M_g\bar{\Upsilon}\Hilb(af)(ag)$ (using $\norm{\Hilb(af)}_{L^2} = \norm{f}_{L^2(W_0)}$),
    \[
      \operatorname{Re}\!\int_{\R} W_0\bigl(-g f + M_g\frac{\bar{\Upsilon}}{a}\Hilb(af) g\bigr)\,dy
      \ge -\Bigl(\varepsilon_0 + \frac{1}{2\sqrt{M_g}}\Bigr)\norm{f}_{L^2(W_0)}^2
          - M_g\int_{\R}\Bigl(\frac{1}{2\sqrt{M_g}} + \frac{M_g}{4\varepsilon_0}\bar{\Upsilon}^2\Bigr) g^2 W_0\,dy.
    \]
    By Lemma~\ref{lem:rho}(2), the resulting local coefficient is $\ge 2\delta_0$ on $|y| \ge r_{\mathrm{in}}$. On $[-r_{\mathrm{in}}, r_{\mathrm{in}}] \subset [-R_{\mathrm{sp}}, R_{\mathrm{sp}}]$ we have $\chi_{R_{\mathrm{sp}}} = 1$, and
    \begin{align*}
      \operatorname{Re}\ip{P_{R_{\mathrm{sp}}, N} h}{h}_{L^2(W_0)}
      &= \norm{a\chi_{R_{\mathrm{sp}}} h}_{L^2}^2 - \operatorname{Re}\ip{(I - S_N)(a\chi_{R_{\mathrm{sp}}} h)}{a\chi_{R_{\mathrm{sp}}} h}_{L^2} \\
      &\ge \norm{a\chi_{R_{\mathrm{sp}}} h}_{L^2}^2 - \frac{c_{\mathrm{sp}, 1}}{N^2}\norm{h}_{H^2(W_0)}\norm{h}_{L^2(W_0)}.
    \end{align*}
    Fixing $M_0 > 0$ (depending only on $W_0, \bar{V}, \bar{U}', \bar{\Upsilon}, \varepsilon_0, M_g$) large enough to lift the local deficit on $[-r_{\mathrm{in}}, r_{\mathrm{in}}]$ above $2\delta_0$ yields
    \begin{equation}\label{eq:D_L2_hl}
      \operatorname{Re}\ip{\mathcal{D} F}{F}_{L^2(W_0), M_g}
      \ge 2\delta_0\norm{F}_{L^2(W_0), M_g}^2 - \frac{M_0 c_{\mathrm{sp}, 1}}{N^2}\norm{F}_{H^2(W_0)}\norm{F}_{L^2(W_0)}.
    \end{equation}
    \item \emph{$\dot H^2(W_0)$ component:} Expanding $\partial_y^2(\mathcal{D} F)$, the principal terms
    \[
      \bar{V} f''' + (1 + 2\bar{V}') f'' - g'',
      \qquad
      \bar{V} g''' + (2 + \bar{U}' + 2\bar{V}') g'' + \frac{\bar{\Upsilon}}{a}\Hilb(af'')
    \]
    give at least $2\delta_2\bigl(\norm{f''}_{L^2(W_0)}^2 + M_g\norm{g''}_{L^2(W_0)}^2\bigr)$ by Lemma~\ref{lem:rho}(1) and $L^2$-isometry of $\Hilb$. Every lower-order derivative term from $\partial_y^2(\bar{V} F_y)$, $\partial_y^2(\bar{U}' g)$, and $\partial_y^2\bigl(\frac{\bar{\Upsilon}}{a}\Hilb(af)\bigr)$ has $L^2(W_0)$-norm bounded by $C(\norm{F'}_{L^2(W_0)} + \norm{F}_{L^2(W_0)})$ (since $\bar{V}'', \bar{V}''', \bar{U}'', \bar{U}''', a'/a, a''/a, \bar{\Upsilon}, \bar{\Upsilon}', \bar{\Upsilon}'' \in L^\infty(\R)$). For $P_{R_{\mathrm{sp}}, N}$, expanding
    \[
      \partial_y^2(P_{R_{\mathrm{sp}}, N} h) = a^{-1}\chi_{R_{\mathrm{sp}}} S_N(a\chi_{R_{\mathrm{sp}}} h'') + \mathcal{R}_{R_{\mathrm{sp}}, N} h
    \]
    gives the nonnegative leading term $\norm{S_N^{1/2}(a\chi_{R_{\mathrm{sp}}} h'')}_{L^2}^2 \ge 0$ together with
    \[
      \norm{\mathcal{R}_{R_{\mathrm{sp}}, N} h}_{L^2(W_0)} \le c_{\mathrm{sp}, 2}\norm{h}_{H^1(W_0)}
    \]
    \emph{independently of $N$}. Applying \eqref{eq:W0_interp} absorbs all $H^1(W_0)$ terms into $\delta_2(\norm{f''}_{L^2(W_0)}^2 + M_g\norm{g''}_{L^2(W_0)}^2)$ plus $c_{\mathrm{sp}, 3}(M_0)\norm{F}_{L^2(W_0), M_g}^2$ ($c_{\mathrm{sp}, 3}$ independent of $N$):
    \begin{equation}\label{eq:D_H2_hl}
      \operatorname{Re}\ip{\partial_y^2(\mathcal{D} F)}{\partial_y^2 F}_{L^2(W_0), M_g}
      \ge \delta_2\bigl(\norm{f''}_{L^2(W_0)}^2 + M_g\norm{g''}_{L^2(W_0)}^2\bigr) - c_{\mathrm{sp}, 3}(M_0)\norm{F}_{L^2(W_0), M_g}^2.
    \end{equation}
  \end{itemize}
  Choose $\Lambda > 0$ (independent of $N$) so that $\Lambda\delta_0 \ge c_{\mathrm{sp}, 3}(M_0)$, and then choose $N \ge 1$ large enough that
  \[
    \Lambda\frac{M_0 c_{\mathrm{sp}, 1}}{N^2}\norm{F}_{H^2(W_0)}\norm{F}_{L^2(W_0)}
    \le \frac{\delta_2}{2}\norm{F''}_{L^2(W_0), M_g}^2 + \frac{\Lambda\delta_0}{2}\norm{F}_{L^2(W_0), M_g}^2.
  \]
  Adding \eqref{eq:D_H2_hl} and $\Lambda\times$\eqref{eq:D_L2_hl} yields
  \begin{equation}\label{eq:D_coercive_hl}
    \operatorname{Re}\ip{\mathcal{D} F}{F}_{\mathcal{X}} \ge \delta_{\mathrm{sp}}\norm{F}_{\mathcal{X}}^2
    \qquad (\forall\, F \in D(\mathcal{L}_*)),
    \qquad \delta_{\mathrm{sp}} := \frac{1}{2}\min(\delta_2, \delta_0) > 0.
  \end{equation}
  Because $\mathcal{D}$ is a real linear operator on $\mathcal{X}$, summing the real quadratic inequality \eqref{eq:D_coercive_hl} separately over the real and imaginary parts of $F = F_1 + i F_2 \in D(\mathcal{L}_*)_{\C}$ extends it verbatim to the complexification $\mathcal{X}_{\C}$ with the same constant $\delta_{\mathrm{sp}}$.

  \textbf{Step 3: Analytic Fredholm, Gearhart--Pr\"uss, symmetry eigenfunctions, and Lyapunov norm.}
  Since $\mathcal{K} \in \mathcal{B}(\mathcal{X})$ is bounded and $-\mathcal{L}_*$ generates a $C_0$-semigroup on $\mathcal{X}$, the bounded perturbation $-\mathcal{D} = -\mathcal{L}_* + \mathcal{K}$ with $D(\mathcal{D}) = D(\mathcal{L}_*)$ also generates a $C_0$-semigroup on $\mathcal{X}$ (and on its complexification $\mathcal{X}_{\C}$). Together with the dissipativity bound \eqref{eq:D_coercive_hl}, the Lumer--Phillips theorem ensures $\{\operatorname{Re} z > -\delta_{\mathrm{sp}}\} \subset \rho(-\mathcal{D})$ with $\norm{(z + \mathcal{D})^{-1}}_{\mathcal{B}(\mathcal{X}_{\C})} \le (\operatorname{Re} z + \delta_{\mathrm{sp}})^{-1}$ for $\operatorname{Re} z > -\delta_{\mathrm{sp}}$. By the Analytic Fredholm Theorem applied to $I + (z + \mathcal{D})^{-1}\mathcal{K}$, $\sigma(-\mathcal{L}_*) \cap \{\operatorname{Re} z > -\delta_{\mathrm{sp}}\}$ consists of isolated eigenvalues of finite algebraic multiplicity. Compactness of $\mathcal{K}$ and density of $D(\mathcal{L}_*)$ give $\norm{(z + \mathcal{D})^{-1}\mathcal{K}} \to 0$ as $|\operatorname{Im} z| \to \infty$ uniformly on $\{\operatorname{Re} z \ge -\frac{1}{2}\delta_{\mathrm{sp}}\}$ (using $(z + \mathcal{D})^{-1} w = z^{-1}(w - (z + \mathcal{D})^{-1}\mathcal{D} w)$ for $w \in D(\mathcal{L}_*)$), so $\sigma_u := \sigma(-\mathcal{L}_*) \cap \{\operatorname{Re} z \ge 0\}$ is finite and $(z + \mathcal{L}_*)^{-1}$ is uniformly bounded for $\operatorname{Re} z \ge -\frac{1}{2}\delta_{\mathrm{sp}}$, $|z| \ge R_{\mathrm{res}}$.

  Differentiating \eqref{eq:profile} with respect to spatial scaling $\lambda \mapsto (\bar{\Omega}(\lambda y), \bar{\Upsilon}(\lambda y))$ and temporal shift yields two linearly independent symmetry eigenfunctions of $-\mathcal{L}_*$:
  \[
    F_0 := \bigl(y\bar{\Omega}',\; y\bar{\Upsilon}'\bigr) \quad (\lambda = 0),
    \qquad
    F_1 := \bigl(\bar{\Omega} + \bar{c}_l y\bar{\Omega}',\; 2\bar{\Upsilon} + \bar{c}_l y\bar{\Upsilon}'\bigr) \quad (\lambda = 1).
  \]
  By \eqref{eq:sym_decay} and $\gamma > 1 - 2\alpha_*$, both $F_0, F_1$ and $\bar{V} F_0', \bar{V} F_1'$ decay at least like $\langle y\rangle^{-\alpha_*}$ in $L^2(W_0)$ (since $-\gamma/2 - \alpha_* < -\frac{1}{2}$), so $F_0, F_1 \in D(\mathcal{L}_*) \subset \mathcal{X}$. Thus the conjugation-symmetric Riesz projection $P_u := \frac{1}{2\pi i}\oint_\Gamma (z + \mathcal{L}_*)^{-1}\,dz$ around $\sigma_u$ restricts to a real projection on $\mathcal{X}$ with $2 \le d := \dim\mathcal{X}_u < \infty$. Choosing $\mu_0 \in (0, \frac{1}{2}\delta_{\mathrm{sp}}]$ so $\sigma(-\mathcal{L}_*) \cap \{-\mu_0 \le \operatorname{Re} z < 0\} = \emptyset$, the restricted resolvent $(z + \mathcal{L}_*|_{\mathcal{X}_s})^{-1} = (z + \mathcal{L}_*)^{-1}|_{\mathcal{X}_s}$ has all poles in $\sigma_u$ removed and is therefore holomorphic on a neighborhood of $\{\operatorname{Re} z \ge -\mu_0\}$. Combining its continuity on the compact set $\{\operatorname{Re} z \ge -\mu_0,\; |z| \le R_{\mathrm{res}}\}$ with the uniform large-$|z|$ bound above yields $\sup_{\operatorname{Re} z \ge -\mu_0}\norm{(z + \mathcal{L}_*|_{\mathcal{X}_s})^{-1}}_{\mathcal{B}(\mathcal{X}_{s,\C})} < \infty$, so the Gearhart--Pr\"uss--Greiner theorem \cite[Theorem~V.1.11]{EngelNagel2000} gives \eqref{eq:semigroup_decay} with $\mu_* := \frac{1}{2}\mu_0 > 0$. Finally, for any $\gamma_0 > 0$, setting $A := (-\mathcal{L}_u + \gamma_0 I) - \frac{\gamma_0}{2}I$ (whose spectrum lies in $\{\operatorname{Re}\lambda \ge \frac{\gamma_0}{2}\}$) and defining $\ip{b_1}{b_2}_u := \int_0^\infty \ip{e^{-sA} b_1}{e^{-sA} b_2}_{\mathcal{X}}\,ds$ on $\mathcal{X}_u$ gives $2\ip{Ab}{b}_u = \norm{b}_{\mathcal{X}}^2 > 0$ and hence \eqref{eq:lyap_u}.
\end{proof}

\section{Uniform-$A_2$ Weights, Extended Fractional Dissipation Coercivity, and Linear Gr\"onwall Persistence}\label{sec:energies}

For any weight exponent $p \ge 0$ and saturation parameter $M \in [1, \infty]$, define
\[
  w_{p, M}(y) := \left(\frac{1 + y^2}{1 + M^{-2}y^2}\right)^{p},
  \qquad
  W_{p, M}(y) := w_{p, M}(y)\,\rho(y),
  \qquad
  W_{p, \infty}(y) := \langle y\rangle^{2p}\rho(y),
\]
where $\rho \in C_b^\infty(\R)$ is the annular weight of Lemma~\ref{lem:rho}. With $p_1 = \frac{1}{2}$ and $p_1' = \frac{1}{2} + \varepsilon'$ from \eqref{eq:p1_def}, abbreviate $W_M := W_{p_1, M}$ and $W := W_{p_1, \infty}$ (and keep explicit subscripts $W_{p_1', M}, W_{p_1', \infty}$ for the primed exponent so that a prime on a weight always denotes spatial differentiation). For $F = (f, g)$, introduce the weighted first- and fourth-order energies
\begin{align*}
  E_{1, M}[F] &:= \int_{\R} W_M(y)\bigl(f_y^2 + M_4 g_y^2\bigr)\,dy, &
  E_{4, M}[F] &:= \int_{\R} W_M(y)\bigl((\partial_y^4 f)^2 + M_4(\partial_y^4 g)^2\bigr)\,dy,
\end{align*}
with $E_k[F] := E_{k, \infty}[F]$ and primed counterparts $E_{k, M}'[F], E_k'[F]$ using $W_{p_1', M}, W_{p_1', \infty}$ ($k \in \{1, 4\}$).

\subsection{Uniform-in-$M$ $A_2$ weights and extended fractional dissipation coercivity}

Because $p_1 = \frac{1}{2}$ lies at the boundary of $A_2(\R)$ and $p_1' > \frac{1}{2}$ exceeds it, we absorb spatial decay of background or perturbation multipliers into a slightly reduced weight $\langle y\rangle^{-2\sigma} W_{p, M}$ that remains uniformly in $A_2(\R)$.

\begin{lemma}[Uniform-in-$M$ $A_2$ Bound for Reduced Saturating Weights]\label{lem:A2_unif}
  Let $p > 0$ and $\sigma \in (0, \frac{1}{2})$ satisfy $0 < 2(p - \sigma) < 1$, and set $\widetilde{w}_{p, \sigma, M}(y) := \langle y\rangle^{-2\sigma} w_{p, M}(y)$. Then
  \[
    \sup_{M \in [1, \infty]} [\widetilde{w}_{p, \sigma, M}]_{A_2} < \infty.
  \]
  Consequently, by \cite{HuntMuckenhouptWheeden1973}, $\Hilb$ is bounded on $L^2(\R; \langle y\rangle^{-2\sigma} W_{p, M})$ with operator norm independent of $M \in [1, \infty]$. The same holds when $\sigma = 0$ and $p \in [0, \frac{1}{2})$.
\end{lemma}

\begin{proof}
  Let $I \subset \R$ be any finite interval and abbreviate $\widetilde{w} := \widetilde{w}_{p, \sigma, M}$.
  \begin{enumerate}
    \item If $I \subset [-2M, 2M]$, then $1 \le 1 + M^{-2}y^2 \le 5$ on $I$, so $\widetilde{w}(y) \asymp \langle y\rangle^{2(p - \sigma)}$ on $I$ uniformly in $M$, reducing to $[\langle y\rangle^{2(p - \sigma)}]_{A_2} < \infty$ (since $2(p - \sigma) \in (0, 1)$).
    \item If $I \subset \{|y| \ge M\}$, then $2^{-p} M^{2p}\langle y\rangle^{-2\sigma} \le \widetilde{w}(y) \le 2^p M^{2p}\langle y\rangle^{-2\sigma}$ on $I$. The constant factor $M^{2p}$ cancels in the $A_2$ average product, reducing to $[\langle y\rangle^{-2\sigma}]_{A_2} < \infty$ (since $2\sigma \in (0, 1)$).
    \item Otherwise, $I$ intersects both $[-M, M]$ and $\{|y| \ge 2M\}$. Set $R_I := \sup_{y \in I} |y| \ge 2M$; then $|I| \ge R_I - M \ge \frac{1}{2} R_I$. Split $I = I_{\mathrm{in}} \cup I_{\mathrm{out}}$ with $I_{\mathrm{in}} := I \cap [-M, M]$ and $I_{\mathrm{out}} := I \setminus [-M, M]$. Since $\widetilde{w}(y) \le 2^p M^{2p} \langle y\rangle^{-2\sigma}$ on $I_{\mathrm{out}}$ and $\widetilde{w}(y) \le \langle y\rangle^{2(p-\sigma)} \le 2^p M^{2(p-\sigma)}$ on $I_{\mathrm{in}}$ (noting $2(p-\sigma) > 0$),
    \begin{align*}
      \frac{1}{|I|}\int_I \widetilde{w}\,dy
      &\le \frac{2}{|I|} M\cdot 2^p M^{2(p-\sigma)} + \frac{2^p M^{2p}}{|I|}\int_{-R_I}^{R_I} |y|^{-2\sigma}\,dy
      \lesssim M^{2p} R_I^{-2\sigma},
    \end{align*}
    where we used $|I| \ge \frac{1}{2} R_I \ge M$ and $1 - 2\sigma > 0$. Conversely, $\widetilde{w}^{-1}(y) \le 2^p\langle y\rangle^{-2(p-\sigma)}$ on $I_{\mathrm{in}}$ and $\widetilde{w}^{-1}(y) \le 2^p M^{-2p}\langle y\rangle^{2\sigma}$ on $I_{\mathrm{out}}$, so using $2(p - \sigma) < 1$ and $|I| \ge \frac{1}{2} R_I \ge M$,
    \begin{align*}
      \frac{1}{|I|}\int_I \widetilde{w}^{-1}\,dy
      &\le \frac{2^p}{|I|}\int_{-M}^{M} |y|^{-2(p-\sigma)}\,dy + \frac{2^p M^{-2p}}{|I|}\int_{I_{\mathrm{out}}} \langle y\rangle^{2\sigma}\,dy \\
      &\lesssim M^{1 - 2(p-\sigma)} R_I^{-1} + M^{-2p} R_I^{2\sigma}
      \lesssim M^{-2p} R_I^{2\sigma},
    \end{align*}
    since $(M/R_I)^{1 + 2\sigma} \le 1$. Multiplying the two averages cancels $M^{2p} R_I^{-2\sigma}$ completely, yielding a bound independent of $M$ and $I$. The case $\sigma = 0$, $p \in [0, \frac{1}{2})$ follows by the same argument (with $R_I^{-2\sigma} = 1$).
  \end{enumerate}
\end{proof}

We apply Lemma~\ref{lem:A2_unif} with two specific reductions:
\begin{equation}\label{eq:A2_weights}
  \widetilde{W}_M := \langle y\rangle^{-2\sigma_A} W_{p, M} \quad \Bigl(\sigma_A := \frac{\alpha_*}{2}\Bigr),
  \qquad
  \widehat{W}_M := \langle y\rangle^{-\frac{1-\gamma}{4}} W_{p, M},
\end{equation}
both of which satisfy $0 < 2(p - \sigma) < 1$ uniformly for $p \in \{p_1, p_1'\}$ because $\varepsilon' \le \frac{1}{8}\min(\alpha_*, \frac{1-\gamma}{4})$ in \eqref{eq:p1_def}.

\begin{lemma}[Extended Fractional Dissipation Coercivity and $H^2(W_0) \to L^2(W_0)$ Bound]\label{lem:frac_comm}
  Let $r \in (0, 2]$ and let $\tilde{\rho} \in C_b^\infty(\R)$ be even with $0 < c_1 \le \tilde{\rho} \le c_2$ and $\tilde{\rho}'/\tilde{\rho} \in C_c^\infty(\R)$.
  \begin{enumerate}
    \item \emph{Uniform-in-$M$ quadratic-form coercivity for $p \in [0, \frac{1+r}{2})$:} For $p \in [0, \frac{1+r}{2})$ and $M \in [1, \infty)$, set $W_M := w_{p, M}\tilde{\rho}$, and define on $H^1(\R)$
    \[
      \mathcal{Q}_{r, M}(h) :=
      \begin{cases}
        \displaystyle \int_{\R} h'(y)\bigl(W_M(y) h(y)\bigr)'\,dy, & r = 2, \\[8pt]
        \displaystyle \frac{c_r}{2}\iint_{\R^2}\frac{\bigl(h(y) - h(s)\bigr)\bigl(W_M(y) h(y) - W_M(s) h(s)\bigr)}{|y - s|^{1+r}}\,ds\,dy, & r \in (0, 2).
      \end{cases}
    \]
    Then there exists $C_{\mathrm{diss}}(r, p, \tilde{\rho}) < \infty$, independent of $M \ge 1$, such that for all $h \in H^1(\R)$ and all $M \ge 1$,
    \begin{equation}\label{eq:frac_coercive}
      \mathcal{Q}_{r, M}(h) \ge -C_{\mathrm{diss}}\int_{\R} W_M(y)\,h(y)^2\,dy.
    \end{equation}
    (By the reciprocal invariance $\widetilde{K}_{1/g_M} \equiv \widetilde{K}_{g_M}$ in the proof below, the same sufficient bound also holds for negative exponents $p \in (-\frac{1+r}{2}, 0)$; we state $p \in [0, \frac{1+r}{2})$ as a convenient sufficient range for the Schur proof rather than an optimal exponent threshold.)
    \item \emph{Weighted $L^2(W_0)$ operator bound for all $r \in (0, 2]$ and $\gamma \in (0, 1)$:} There exists $C(r, \gamma, \rho) < \infty$ such that for every $h \in H^2(\R; W_0)$,
    \begin{equation}\label{eq:frac_W0_op}
      \norm{(-\Delta)^{r/2} h}_{L^2(W_0)} \le C(r, \gamma, \rho)\norm{h}_{H^2(W_0)}.
    \end{equation}
  \end{enumerate}
\end{lemma}

\begin{proof}
  \textbf{Part (1):} Set $g_M := W_M^{1/2} \in C_b^\infty(\R)$; then $|g_M'/g_M| \lesssim \langle y\rangle^{-1}$ and $|W_M''/W_M| \lesssim 1$ uniformly in $M \ge 1$. When $r = 2$, integrating $\int W_M' h' h\,dy = -\frac{1}{2}\int W_M'' h^2\,dy$ by parts yields $\mathcal{Q}_{2, M}(h) = \int W_M (h')^2\,dy - \frac{1}{2}\int W_M'' h^2\,dy \ge -C\int W_M h^2\,dy$.

  When $r \in (0, 2)$, the algebraic identity $(h(y) - h(s))(g_M(y)^2 h(y) - g_M(s)^2 h(s)) = (g_M(y)h(y) - g_M(s)h(s))^2 - (g_M(y) - g_M(s))^2 h(y)h(s)$ gives
  \[
    \mathcal{Q}_{r, M}(h)
    = \norm{(-\Delta)^{r/4}(g_M h)}_{L^2}^2
      - \frac{c_r}{2}\iint_{\R^2} \widetilde{K}_{g_M}(y, s)\bigl(g_M(y)h(y)\bigr)\bigl(g_M(s)h(s)\bigr)\,ds\,dy,
  \]
  with nonnegative symmetric kernel $\widetilde{K}_{g_M}(y, s) := \frac{|g_M(y) - g_M(s)|^2}{g_M(y)g_M(s)|y - s|^{1+r}}$ (which satisfies the reciprocal symmetry $\widetilde{K}_{1/g_M} \equiv \widetilde{K}_{g_M}$).

  We apply Schur's test to $\widetilde{K}_{g_M}$ for $p \in [0, \frac{1+r}{2})$ with the single weight $\langle s\rangle^{-q}$ where $q := \frac{1 - r}{2} \in (-\frac{1}{2}, \frac{1}{2})$. Crucially, because $p < \frac{1+r}{2}$, both Schur conditions hold simultaneously:
  \[
    p + q = p + \frac{1 - r}{2} < 1,
    \qquad
    1 + r - p + q = 1 + \frac{1 + r}{2} - p > 1.
  \]
  By symmetry and evenness, it suffices to bound $I_M(y) := \langle y\rangle^q \int_{\R} \widetilde{K}_{g_M}(y, s)\langle s\rangle^{-q}\,ds$ uniformly for $y \ge 0$ and $M \ge 1$. Using $\frac{g_M(y)}{g_M(s)} + \frac{g_M(s)}{g_M(y)} \lesssim (\frac{\langle y\rangle}{\langle s\rangle})^p + (\frac{\langle s\rangle}{\langle y\rangle})^p$ uniformly in $M \ge 1$, partition $\R$ into five regions (Regions~1--4 cover $y \ge 2$; Regions~1, 4, 5 cover $0 \le y < 2$):
  \begin{itemize}
    \item \emph{Region~1 ($|y - s| \le \frac{1}{2}\langle y\rangle$):} Here $\langle s\rangle \asymp \langle y\rangle$, $g_M(s) \asymp g_M(y)$, and $|g_M(y) - g_M(s)|/g_M(y) \lesssim \langle y\rangle^{-1}|y - s|$, so $\widetilde{K}_{g_M}(y, s) \lesssim \langle y\rangle^{-2}|y - s|^{1-r}$, integrating to $\lesssim \frac{\langle y\rangle^{-r}}{2 - r} \le \frac{1}{2 - r}$.
    \item \emph{Region~2 ($|s| \le \frac{1}{2} y$, $y \ge 2$):} Here $|y - s| \asymp y$ and $|g_M(y) - g_M(s)|^2/(g_M(y)g_M(s)) \lesssim (y/\langle s\rangle)^p$. Since $p + q < 1$ (valid whether $p + q$ is positive, zero, or negative), $\int_0^{y/2}\langle s\rangle^{-p-q}\,ds \lesssim y^{1 - p - q}$, giving $I_{M, 2}(y) \lesssim y^{q + p - 1 - r}\cdot y^{1 - p - q} = y^{-r} \le 1$.
    \item \emph{Region~3 ($\frac{1}{2} y < |s| < 2y$ with $|y - s| > \frac{1}{2}\langle y\rangle$, $y \ge 2$):} Here $|y - s| \asymp y$, $\langle s\rangle \asymp y$, $g_M(s) \asymp g_M(y)$, giving $\widetilde{K}_{g_M} \lesssim y^{-1-r}$ over measure $\le 3y$, hence $\lesssim y^{-r} \le 1$.
    \item \emph{Region~4 ($|s| \ge 2\max(y, 1)$):} Here $|y - s| \asymp |s|$ and $|g_M(y) - g_M(s)|^2/(g_M(y)g_M(s)) \lesssim (|s|/\langle y\rangle)^p$. Since $p - 1 - r - q < -1$, $\int_{2\max(y, 1)}^\infty s^{p - 1 - r - q}\,ds \lesssim \langle y\rangle^{p - r - q}$, giving $I_{M, 4}(y) \lesssim \langle y\rangle^{q - p}\cdot\langle y\rangle^{p - r - q} = \langle y\rangle^{-r} \le 1$.
    \item \emph{Region~5 ($0 \le y < 2$, $|s| < 4$ with $|y - s| > \frac{1}{2}\langle y\rangle$):} Bounded integrand over measure $< 8$.
  \end{itemize}
  Schur's test yields \eqref{eq:frac_coercive}.

  \textbf{Part (2):} When $r = 2$, $(-\Delta) h = -h''$ and \eqref{eq:frac_W0_op} is trivial. For $r \in (0, 2)$, consider first $h \in C_c^\infty(\R)$ and write $(-\Delta)^{r/2} h = K_r * (h - h'')$, where the convolution kernel $K_r := (-\Delta)^{r/2}(\frac{1}{2}e^{-|x|})$ has Fourier multiplier symbol $m_r(\xi) := \frac{|\xi|^r}{1 + \xi^2}$ (i.e., $\widehat{K_r}(\xi) = \frac{1}{\sqrt{2\pi}}\frac{|\xi|^r}{1 + \xi^2}$ under our unitary Fourier convention). For $0 < r < 1$, $\widehat{K_r} \in L^1(\R)$ implies $K_r \in C_b(\R)$ with $K_r(0) = \frac{1}{\sqrt{2\pi}}\int_{\R}\widehat{K_r}(\xi)\,d\xi = \frac{1}{2\pi}\int_{\R}\frac{|\xi|^r}{1 + \xi^2}\,d\xi = \frac{1}{2\cos(\pi r/2)} > 0$; for $r = 1$, $K_1(x) = -\frac{1}{\pi}\log|x| + O(1)$ on $|x| \le 1$; and for $1 < r < 2$, $|K_r(x)| \lesssim_r |x|^{1-r}$ on $|x| \le 1$. For $|x| > 1$, the singular integral of $\frac{1}{2}e^{-|x|}$ (which decays exponentially together with all derivatives away from $0$) yields $|K_r(x)| \lesssim_r |x|^{-1-r}$ for all $r \in (0, 2)$. Summarizing, $K_r \in L^1(\R)$ satisfies
  \[
    |K_r(x)| \lesssim_r \Phi_r(x)\mathbf{1}_{|x| \le 1} + |x|^{-1-r}\mathbf{1}_{|x| > 1},
    \qquad
    \Phi_r(x) :=
    \begin{cases}
      1, & 0 < r < 1, \\
      1 + |\log|x||, & r = 1, \\
      |x|^{1-r}, & 1 < r < 2.
    \end{cases}
  \]
  Because $W_0(y) \asymp \langle y\rangle^{-\gamma}$, \eqref{eq:frac_W0_op} reduces to $L^2(\R)$-boundedness of the integral operator with nonnegative kernel $M_r(y, s) := |K_r(y - s)|\frac{\langle y\rangle^{-\gamma/2}}{\langle s\rangle^{-\gamma/2}}$. Testing $M_r$ with Schur weights $p_{\mathrm{S}}(s) = q_{\mathrm{S}}(s) := \langle s\rangle^{-\gamma/2}$ gives
  \begin{align*}
    \int_{\R} M_r(y, s)\,p_{\mathrm{S}}(s)\,ds
    &= \langle y\rangle^{-\gamma/2}\int_{\R} |K_r(y - s)|\,ds
    = \norm{K_r}_{L^1}\,q_{\mathrm{S}}(y), \\
    \int_{\R} M_r(y, s)\,q_{\mathrm{S}}(y)\,dy
    &= \langle s\rangle^{\gamma/2}\int_{\R} |K_r(y - s)|\langle y\rangle^{-\gamma}\,dy
    \le C(r, \gamma)\,\langle s\rangle^{-\gamma/2}
    = C(r, \gamma)\,p_{\mathrm{S}}(s).
  \end{align*}
  To verify the second inequality: when $|s| \le 2$, $\langle y\rangle^{-\gamma} \le 1$ and $\langle s\rangle \le \sqrt{5}$ give $\langle s\rangle^{\gamma/2}\norm{K_r}_{L^1} \le 5^{\gamma/2}\norm{K_r}_{L^1}\langle s\rangle^{-\gamma/2}$; when $|s| > 2$, split $\R$ into $|y| \ge \frac{1}{2}|s|$ (using $\langle y\rangle^{-\gamma} \lesssim \langle s\rangle^{-\gamma}$ and $K_r \in L^1$) and $|y| < \frac{1}{2}|s|$ (where $|y - s| \ge \frac{1}{2}|s| > 1$, so the far-field bound $|K_r(y - s)| \lesssim_r |y - s|^{-1-r} \lesssim \langle s\rangle^{-1-r}$ applies and $\int_{|y| < |s|/2} \langle y\rangle^{-\gamma}\,dy \lesssim \langle s\rangle^{1 - \gamma}$ because $\gamma < 1$, yielding $\langle s\rangle^{-\gamma/2 - r} \le \langle s\rangle^{-\gamma/2}$). Schur's test gives \eqref{eq:frac_W0_op} for all $h \in C_c^\infty(\R)$. Since $C_c^\infty(\R)$ is dense in $H^2(\R; W_0)$ (by smooth spatial cutoff and mollification) and $K_r * (\cdot)$ defines a bounded operator on $L^2(\R; W_0)$, $(-\Delta)^{r/2}$ extends uniquely by continuity to a bounded operator $H^2(\R; W_0) \to L^2(\R; W_0)$ satisfying \eqref{eq:frac_W0_op} (and coinciding with the standard Fourier definition on $H^2(\R)$ and with the distributional fractional Laplacian on $H^2(\R; W_0)$).
\end{proof}

\subsection{Velocity, decaying $L^\infty$, interpolation, nonlinear, and viscous forcing bounds}

\begin{lemma}[Velocity, Pointwise Decay, Interpolation, Nonlinear, and Viscous Forcing Bounds]\label{lem:vel_nl}
  Let $p \in \{p_1, p_1'\}$. There exists $C > 0$, independent of $M \ge 1$, such that:
  \begin{enumerate}
    \item \emph{Velocity and weight ratio:} For all $f \in L^2_{\mathrm{odd}}(\R; W_0)$,
    \begin{align*}
      |U[f](y)| &\le C\langle y\rangle^{\frac{1+\gamma}{2}}\norm{f}_{L^2(W_0)}, &
      W_0(y)^{1/2}|U[f](y)| &\le C W(y)^{1/2}\norm{f}_{L^2(W_0)},
    \end{align*}
    and $\norm{U[f]\frac{W_{p, M}'}{W_{p, M}}}_{L^\infty(\R)} \le C\norm{f}_{L^2(W_0)}$.
    \item \emph{Decaying $L^\infty$ bounds:} For all $F = (f, g) \in \mathcal{X}$ with $E_1[F] < \infty$ and all $y \in \R$,
    \begin{equation}\label{eq:Linf_decay}
      |f(y)| + |g(y)| \le C\langle y\rangle^{-\frac{1-\gamma}{4}}\norm{F}_{\mathcal{X}}^{1/2} E_1[F]^{1/4},
      \qquad
      |\Hilb(f)(y)| \le C\langle y\rangle^{-\frac{1-\gamma}{8}}\norm{F}_{\mathcal{X}}^{1/2} E_1[F]^{1/4}.
    \end{equation}
    \item \emph{Weighted interpolation:} For all $M \in [1, \infty]$ and every $h \in C^1(\R)$ with $h' \in H^3(\R)$ such that $\mathcal{I}_1 := \norm{W_{p, M}^{1/2} h'}_{L^2(\R)} < \infty$ and $\mathcal{I}_4 := \norm{W_{p, M}^{1/2}\partial_y^4 h}_{L^2(\R)} < \infty$ (for finite $M \in [1, \infty)$, both $\mathcal{I}_1$ and $\mathcal{I}_4$ are automatically finite for $f = \Omega - \bar{\Omega}$ and $g = \Upsilon - \bar{\Upsilon}$ whenever $(\Omega, \Upsilon) \in H^6(\R)^2$, whereas at $M = \infty$ finiteness of $\mathcal{I}_1, \mathcal{I}_4$ is an explicit hypothesis supplied in our applications via Proposition~\ref{prop:energies}, Lemma~\ref{lem:lwp}, and monotone convergence as $M \to \infty$), setting $\mathcal{I}_j := \norm{W_{p, M}^{1/2}\partial_y^j h}_{L^2(\R)}$ ($j = 1, 2, 3, 4$),
    \begin{equation}\label{eq:w_interp}
      \mathcal{I}_2 \le C\bigl(\mathcal{I}_1^{2/3} \mathcal{I}_4^{1/3} + \mathcal{I}_1\bigr),
      \qquad
      \mathcal{I}_3 \le C\bigl(\mathcal{I}_1^{1/3} \mathcal{I}_4^{2/3} + \mathcal{I}_1\bigr).
    \end{equation}
    \item \emph{Nonlinear and dissipation $\mathcal{X}$-bounds:} For all $F \in \mathcal{X}$ with $E_1[F], E_4[F] < \infty$,
    \begin{align*}
      \norm{\mathcal{N}(F)}_{\mathcal{X}} &\le C\bigl(\norm{F}_{\mathcal{X}} + E_1[F]^{1/2} + E_4[F]^{1/2}\bigr)^2, \\
      \norm{\mathcal{D}_\nu(\tau) F}_{\mathcal{X}} &\le C\bigl(\nu_1 e^{-\kappa_1\tau} + \nu_2 e^{-\kappa_2\tau}\bigr)\bigl(\norm{F}_{\mathcal{X}} + E_1[F]^{1/2} + E_4[F]^{1/2}\bigr).
    \end{align*}
    \item \emph{Viscous forcing:} For every $r \in (0, 2)$,
    \begin{align*}
      &\norm{(-\Delta)^{r/2}\bar{\Omega}}_{H^2(W_0)} + \norm{(-\Delta)^{r/2}\bar{\Upsilon}}_{H^2(W_0)} \\
      &\qquad + E_1'\bigl[(-\Delta)^{r/2}\bar{\Omega}, (-\Delta)^{r/2}\bar{\Upsilon}\bigr]^{1/2}
      + E_4'\bigl[(-\Delta)^{r/2}\bar{\Omega}, (-\Delta)^{r/2}\bar{\Upsilon}\bigr]^{1/2} < \infty.
    \end{align*}
  \end{enumerate}
\end{lemma}

\begin{proof}
  (1) The first inequality is \eqref{eq:U_W0_bound}; multiplying by $W_0(y)^{1/2} = \langle y\rangle^{-\gamma/2}\rho(y)^{1/2}$ cancels $\gamma/2$ to yield $\langle y\rangle^{1/2}\rho(y)^{1/2} = W(y)^{1/2}$; multiplying by $|W_{p, M}'/W_{p, M}| \lesssim \langle y\rangle^{-1}$ yields $\langle y\rangle^{-\frac{1-\gamma}{2}}\norm{f}_{L^2(W_0)} \le \norm{f}_{L^2(W_0)}$.

  (2) For $h \in \{f, g\}$, Cauchy--Schwarz gives $\int_{\R} \langle s\rangle^{\frac{1-\gamma}{2}}|(h^2)'(s)|\,ds \le 2\norm{\langle s\rangle^{-\gamma/2} h}_{L^2}\norm{\langle s\rangle^{1/2} h'}_{L^2} \lesssim \norm{F}_{\mathcal{X}} E_1[F]^{1/2}$. Because $h^2 \in L^1(\langle s\rangle^{-\gamma})$ with $\gamma < 1$, $\liminf_{|s|\to\infty} h(s)^2 = 0$, so integrating from $y$ to $\infty$ yields $h(y)^2 \lesssim \langle y\rangle^{-\frac{1-\gamma}{2}}\norm{F}_{\mathcal{X}} E_1[F]^{1/2}$, giving the first bound of \eqref{eq:Linf_decay}. For $\Hilb(f)$, set $\tilde{\gamma} := \frac{1+\gamma}{2} \in (\gamma, 1)$. Since $\langle y\rangle^{\tilde{\gamma}} \in A_2(\R)$ and $\langle y\rangle^{\tilde{\gamma}} \le \langle y\rangle^1 \asymp W(y)$, we have $\norm{\langle y\rangle^{\tilde{\gamma}/2}\Hilb(f')}_{L^2} \lesssim \norm{\langle y\rangle^{\tilde{\gamma}/2} f'}_{L^2} \lesssim E_1[F]^{1/2}$, while $\norm{\langle y\rangle^{-\gamma/2}\Hilb(f)}_{L^2} \lesssim \norm{f}_{L^2(W_0)}$. Repeating the integral bound with exponent $\frac{\tilde{\gamma} - \gamma}{2} = \frac{1-\gamma}{4}$ yields $|\Hilb(f)(y)|^2 \lesssim \langle y\rangle^{-\frac{1-\gamma}{4}}\norm{F}_{\mathcal{X}} E_1[F]^{1/2}$, proving \eqref{eq:Linf_decay}.

  (3) Assume first that $M \in [1, \infty)$. Because $W_{p, M} \in C_b^\infty(\R)$ with $|W_{p, M}'/W_{p, M}| \le C_0$ (uniform in $M \ge 1$) and $h' \in H^3(\R)$, all four quantities $\mathcal{I}_1, \mathcal{I}_2, \mathcal{I}_3, \mathcal{I}_4$ are finite and $W_{p, M} h' h'', W_{p, M} h'' h^{(3)} \to 0$ as $|y| \to \infty$. Integrating by parts once with zero boundary terms gives $\mathcal{I}_2^2 \le \mathcal{I}_1 \mathcal{I}_3 + C_0 \mathcal{I}_1 \mathcal{I}_2$ and $\mathcal{I}_3^2 \le \mathcal{I}_2 \mathcal{I}_4 + C_0 \mathcal{I}_2 \mathcal{I}_3$. Young's inequality yields $\mathcal{I}_2^2 \le 2\mathcal{I}_1 \mathcal{I}_3 + C_0^2 \mathcal{I}_1^2$ and $\mathcal{I}_3 \le \sqrt{2 \mathcal{I}_2 \mathcal{I}_4} + C_0 \mathcal{I}_2$; substituting the second into the first and applying Young with $(4, \frac{4}{3})$ and $(2, 2)$ gives $\mathcal{I}_2 \le C(\mathcal{I}_1^{2/3} \mathcal{I}_4^{1/3} + \mathcal{I}_1)$, and substituting back gives $\mathcal{I}_3 \le C(\mathcal{I}_1^{1/3} \mathcal{I}_4^{2/3} + \mathcal{I}_1)$, with $C$ independent of $M$. For $M = \infty$, note that $W_{p, M}(y) \uparrow W_{p, \infty}(y)$ pointwise as $M \to \infty$, so $\mathcal{I}_1(M) \le \mathcal{I}_1(\infty) < \infty$ and $\mathcal{I}_4(M) \le \mathcal{I}_4(\infty) < \infty$ for every finite $M \ge 1$; applying the finite-$M$ bounds and passing $M \to \infty$ by monotone convergence yields finiteness of $\mathcal{I}_2(\infty), \mathcal{I}_3(\infty)$ and \eqref{eq:w_interp} at $M = \infty$.

  (4) Because $W \ge c_\rho > 0$, finiteness of $E_1[F], E_4[F]$ implies $f', g', \partial_y^4 f, \partial_y^4 g \in L^2(\R)$, hence $f', g' \in H^3(\R)$ by Fourier interpolation, so (3) applies at $M = \infty$. Using (1) and (3) ($M = \infty$), $\norm{U[f] h_y}_{L^2(W_0)} \lesssim \norm{f}_{L^2(W_0)}\norm{W^{1/2} h_y}_{L^2} \lesssim \norm{F}_{\mathcal{X}} E_1^{1/2}$ and $\norm{U[f] h_{yyy}}_{L^2(W_0)} \lesssim \norm{F}_{\mathcal{X}}(E_1^{1/2} + E_4^{1/2})$ for $h \in \{f, g\}$. Every remaining term in $\mathcal{N}(F)$ and $\partial_y^2\mathcal{N}(F)$ multiplies $\Hilb(f), g$ (bounded in $L^\infty$ by \eqref{eq:Linf_decay}) or $\Hilb(f_y)$ (bounded in $L^\infty$ by $\norm{f_y}_{L^2}^{1/2}\norm{f_{yy}}_{L^2}^{1/2} \lesssim E_1^{1/2} + E_4^{1/2}$) against $L^2(W_0)$-controlled factors (using $W_0 \in A_2(\R)$ for $\Hilb(f_{yy})$). For $\mathcal{D}_\nu(\tau) F$, Lemma~\ref{lem:frac_comm}(2) applied to $h$ and $h''$ gives $\norm{(-\Delta)^{r/2} h}_{H^2(W_0)} \lesssim \norm{h}_{H^2(W_0)} + \norm{h^{(3)}}_{L^2(W_0)} + \norm{h^{(4)}}_{L^2(W_0)} \lesssim \norm{h}_{H^2(W_0)} + E_1[h]^{1/2} + E_4[h]^{1/2}$ (since $W_0 \le W$).

  (5) For any $r \in (0, 2)$ and $k \ge 0$, splitting $(-\Delta)^{r/2}\partial_y^k\bar{\Omega}(y)$ into $[y/2, 3y/2]$ and its complement, subtracting the odd linear term on $[y/2, 3y/2]$, integrating by parts $k$ times outside $[y/4, 2y]$, and pairing $\pm s$ on $|s| \le y/4$ by oddness of $\bar{\Omega}$ yields
  \[
    |\partial_y^k(-\Delta)^{r/2}\bar{\Omega}(y)| \lesssim_k \langle y\rangle^{-\alpha_* - r - k},
    \qquad
    |\partial_y^k(-\Delta)^{r/2}\bar{\Upsilon}(y)| \lesssim_k \langle y\rangle^{-2\alpha_* - r - k}
  \]
  (no logarithm since $2\alpha_* < 1 < 2$). For $k \in \{0, 2\}$, $-\frac{\gamma}{2} - \alpha_* - r < -\frac{1}{2} - r < -\frac{1}{2}$ (as $\gamma > 1 - 2\alpha_*$); for $k \in \{1, 4\}$, $p_1' - \alpha_* - r - k \le \frac{1}{2} + \frac{\alpha_*}{8} - \alpha_* - r - 1 < -\frac{1}{2}$. Hence all norms are finite.
\end{proof}

\subsection{Uniform-in-$M$ linear Gr\"onwall energy inequalities and strong weighted continuity}

\begin{proposition}[Uniform-in-$M$ Energy Inequalities and Strong Weighted Continuity]\label{prop:energies}
  Set $\delta_1^\infty := \frac{3}{8} > 0$, let $\delta_4 > 0$ be as in Lemma~\ref{lem:rho}, and let $(\omega, \upsilon) \in C([0, T_{\max}); H^6_{\mathrm{odd}}(\R)^2) \cap L^\infty_{\mathrm{loc}}([0, T_{\max}); \mathcal{Y}_6)$ be a classical solution of \eqref{eq:fhl_uv} with self-similar perturbation $F = (f, g)$ on $[\tau_0, \tau_{\max})$. Write $\Lambda_{\mathrm{nl}}(\tau) := \norm{F(\tau)}_{\mathcal{X}} + \norm{\Hilb(f(\tau))}_{L^\infty} + \norm{\langle y\rangle^{\frac{1-\gamma}{4}} g(\tau)}_{L^\infty}$ and $\nu_{\mathrm{eff}}(\tau) := \nu_1 e^{-\kappa_1\tau} + \nu_2 e^{-\kappa_2\tau}$. There exist constants $C_1, C_4 > 0$, independent of $M \ge 1$, $\tau$, $\nu_1, \nu_2$, and $F$, such that for every $M \ge 1$ and both $p \in \{p_1, p_1'\}$, the energies $E_{1, M}$ and $E_{4, M}$ (and $E_{1, M}', E_{4, M}'$) satisfy the integral inequalities on every compact subinterval $[\tau_1, \tau_2] \subset [\tau_0, \tau_{\max})$ corresponding to
  \begin{align}
    \frac{1}{2}\frac{d}{d\tau} E_{1, M} + \frac{\delta_1^\infty}{2} E_{1, M}
      &\le C_1\norm{F}_{\mathcal{X}}^2 + C_1\Lambda_{\mathrm{nl}}(\tau)\, E_{1, M}
         + C_1\nu_{\mathrm{eff}}(\tau)\bigl(E_{1, M} + E_{1, M}^{1/2}\bigr), \label{eq:E1_ineq}\\
    \frac{1}{2}\frac{d}{d\tau} E_{4, M} + \frac{\delta_4}{2} E_{4, M}
      &\le C_4\bigl(\norm{F}_{\mathcal{X}}^2 + E_{1, M}\bigr)
         + C_4\bigl(\Lambda_{\mathrm{nl}}(\tau) + E_{1, M}^{1/2}\bigr)\bigl(E_{1, M} + E_{4, M}\bigr) \nonumber\\
      &\quad + C_4\nu_{\mathrm{eff}}(\tau)\bigl(E_{4, M} + E_{4, M}^{1/2}\bigr). \label{eq:E4_ineq}
  \end{align}
  Consequently, whenever $E_1'[F(\tau_0)], E_4'[F(\tau_0)] < \infty$ (in particular for any $(\Omega_0, \Upsilon_0) \in C_{c,\mathrm{odd}}^\infty(\R)^2$), the map
  \[
    \tau \mapsto \bigl(W^{1/2} f_y(\tau),\; W^{1/2} g_y(\tau),\; W^{1/2}\partial_y^4 f(\tau),\; W^{1/2}\partial_y^4 g(\tau)\bigr)
  \]
  belongs to $C\bigl([\tau_0, \tau_{\max}); L^2(\R)^4\bigr)$ (in particular $E_1[F], E_4[F]$ are finite and continuous on $[\tau_0, \tau_{\max})$) and \eqref{eq:E1_ineq}--\eqref{eq:E4_ineq} hold in integral form on every compact $[\tau_1, \tau_2] \subset [\tau_0, \tau_{\max})$ for all $M \in [1, \infty]$.
\end{proposition}

\begin{proof}
  Because $0 \le \frac{w_{p, M}'(y)}{w_{p, M}(y)} = \frac{2p y(1 - M^{-2})}{(1+y^2)(1+M^{-2}y^2)} \le \frac{2p y}{1+y^2}$ on $[0, \infty)$ and $\bar{V}(y) \ge 0$ on $[0, \infty)$, the saturating local damping coefficients satisfy $D_{\cdot, m, p, M}(y) \ge D_{\cdot, m, p}(y)$ everywhere on $\R$ for all $M \ge 1$.

  To justify differentiating $E_{k, M}$ ($k \in \{1, 4\}$) for finite $M \ge 1$ without assuming decay of $\partial_y^5 F$, fix an even cutoff $\psi_L(y) = \psi(y/L)$ ($\psi \in C_c^\infty([-2, 2])$, $\psi \equiv 1$ on $[-1, 1]$). Because $(\Omega, \Upsilon) \in C([\tau_0, \tau_{\max}); H^6(\R)^2)$ and $(\bar{\Omega}, \bar{\Upsilon}) \in C^\infty(\R)^2 \cap \dot H^6(\R)^2$, we have $\partial_y^k F \in C([\tau_0, \tau_{\max}); H^2(\R)^2)$ ($k \in \{1, 4\}$), so testing $\partial_y^k$\eqref{eq:F_pde} against $\psi_L^2 W_{p, M}\partial_y^k F$ and integrating on $[\tau_1, \tau_2]$ is justified pointwise. Integrating transport by parts leaves cutoff errors with factors $|\bar{V}(y)\psi_L'(y)| \lesssim \mathbf{1}_{L \le |y| \le 2L}$ and $|U[f](y)\psi_L'(y)| \lesssim L^{-\frac{1-\gamma}{2}}\norm{f}_{L^2(W_0)}\mathbf{1}_{L \le |y| \le 2L}$, which vanish as $L \to \infty$ by dominated convergence since $W_{p, M} \in L^\infty(\R)$ and $\partial_y^k F \in L^2(\R)^2$. For the nonlocal fractional dissipation terms ($r \in \{\alpha, \beta\} \subset (0, 2)$), since $\partial_y^k F \in C([\tau_1, \tau_2]; H^2(\R)^2)$ gives $(-\Delta)^{r/2}\partial_y^k F \in C([\tau_1, \tau_2]; L^2(\R)^2)$ and $W_{p, M} \in C_b^\infty(\R)$, we have $\psi_L^2 W_{p, M}\partial_y^k F \to W_{p, M}\partial_y^k F$ strongly in $L^2(\R)^2$ uniformly on $[\tau_1, \tau_2]$ as $L \to \infty$; hence for $h \in \{f, g\}$,
  \[
    \int_{\R} \bigl((-\Delta)^{r/2}\partial_y^k h\bigr)\,\psi_L^2 W_{p, M}\partial_y^k h\,dy
    \longrightarrow
    \int_{\R} \bigl((-\Delta)^{r/2}\partial_y^k h\bigr)\,W_{p, M}\partial_y^k h\,dy
    = \mathcal{Q}_{r, M}(\partial_y^k h)
  \]
  uniformly on $[\tau_1, \tau_2]$, where the equality holds by symmetrization since $\partial_y^k h \in H^2(\R)$ and $W_{p, M}\partial_y^k h \in H^1(\R)$. Every remaining linear, nonlinear, and viscous-forcing integrand lies in $L^1([\tau_1, \tau_2] \times \R)$ for fixed finite $M$ (using $W_{p, M} \in L^\infty(\R)$ and Lemma~\ref{lem:vel_nl}(5)), so dominated convergence passes $L \to \infty$ directly to the un-cutoff integral identity at finite $M$. We now estimate the resulting integrands uniformly in $M \ge 1$ for both $p \in \{p_1, p_1'\}$:

  \textbf{1. Proof of \eqref{eq:E1_ineq}:}
  As $|y| \to \infty$, $D_{f, 1, p}(y) \to 1 + (\frac{1}{2} - p)\bar{c}_l \ge \frac{7}{8}$ and $D_{g, 1, p}(y) \to 2 + (\frac{1}{2} - p)\bar{c}_l \ge \frac{15}{8}$ (since $\varepsilon'\bar{c}_l \le \frac{1}{8}$). Subtracting the cross-coupling $-g_y f_y W_{p, M}$ via $|g_y f_y| \le \frac{1}{2\sqrt{M_4}}(f_y^2 + M_4 g_y^2)$ with $M_4 \ge 16$ (so $\frac{1}{2\sqrt{M_4}} \le \frac{1}{8}$) leaves far-field damping $\ge \frac{3}{4} = 2\delta_1^\infty$. Hence there exists $R_* \ge 1$ independent of $M$ such that the local damping plus $-g_y f_y$ gives $\ge \delta_1^\infty E_{1, M} - C(R_*)\norm{F}_{\mathcal{X}}^2$ (since $W_{p, M} \lesssim_{R_*} W_0$ on $[-R_*, R_*]$).

  For the remaining linear terms in $\partial_y(\mathcal{L}_* F)$:
  \begin{itemize}
    \item $\bar{U}'' g$, $\bar{\Omega}'\Hilb(f)$, $\bar{\Upsilon}'\Hilb(f)$: because $p_1' + \frac{\gamma}{2} - \alpha_* - 1 = \varepsilon' - \frac{1-\gamma}{2} - \alpha_* < -\alpha_* < 0$ by \eqref{eq:p1_def}, we have $W_{p, M}^{1/2} W_0^{-1/2}(|\bar{U}''| + |\bar{\Omega}'| + |\bar{\Upsilon}'|) \in L^\infty(\R)$ uniformly in $M$, so each term has $L^2(W_{p, M})$-norm $\lesssim \norm{F}_{\mathcal{X}}$ (using $W_0 \in A_2(\R)$).
    \item $\bar{\Omega}'' U[f], \bar{\Upsilon}'' U[f]$: by \eqref{eq:U_W0_bound}, $W_{p, M}^{1/2}|\bar{\Omega}''||U[f]| \lesssim \langle y\rangle^{p_1' - \alpha_* - 2 + \frac{1+\gamma}{2}}\norm{f}_{L^2(W_0)} \in L^2(\R)$.
    \item Top linear Hilbert term $-M_4\int W_{p, M}\bar{\Upsilon}\Hilb(f_y) g_y\,dy$: split $\bar{\Upsilon} = \chi_{R_{\mathrm{cut}, 1}}\bar{\Upsilon} + (1 - \chi_{R_{\mathrm{cut}, 1}})\bar{\Upsilon}$. On $|y| \ge R_{\mathrm{cut}, 1}$, applying Lemma~\ref{lem:A2_unif} with $\widetilde{W}_M = \langle y\rangle^{-2\sigma_A} W_{p, M}$ ($\sigma_A = \frac{\alpha_*}{2}$) yields
    \begin{align*}
      \left|M_4\int_{\R} (1 - \chi_{R_{\mathrm{cut}, 1}}) W_{p, M}\bar{\Upsilon}\Hilb(f_y) g_y\,dy\right|
      &\le C_{A_2} M_4^{1/2}\norm{(1 - \chi_{R_{\mathrm{cut}, 1}})\langle y\rangle^{2\sigma_A}\bar{\Upsilon}}_{L^\infty} E_{1, M} \\
      &\lesssim R_{\mathrm{cut}, 1}^{-\alpha_*} E_{1, M}
      \le \frac{\delta_1^\infty}{8} E_{1, M}
    \end{align*}
    for large $R_{\mathrm{cut}, 1}$ independent of $M$; on $[-2R_{\mathrm{cut}, 1}, 2R_{\mathrm{cut}, 1}]$, $W_{p, M} \lesssim_{R_{\mathrm{cut}, 1}} W_0$, giving $\le C(R_{\mathrm{cut}, 1})\norm{F}_{\mathcal{X}}^2$.
  \end{itemize}
  By Lemma~\ref{lem:frac_comm}(1) (valid since $p_1' < \frac{1 + \alpha_{\min}}{2}$ by \eqref{eq:p1_def}), the dissipation terms obey
  \[
    \nu_1 e^{-\kappa_1\tau}\mathcal{Q}_{\alpha, M}(f_y) + M_4\nu_2 e^{-\kappa_2\tau}\mathcal{Q}_{\beta, M}(g_y)
    \ge -C_{\mathrm{diss}}\,\nu_{\mathrm{eff}}(\tau)\, E_{1, M},
  \]
  and viscous forcing is bounded by $C\nu_{\mathrm{eff}}(\tau) E_{1, M}^{1/2}$ via Lemma~\ref{lem:vel_nl}(5).

  For the nonlinear terms
  \[
    \partial_y\mathcal{N}(f, g)
    = \bigl(-U[f] f_{yy} - \Hilb(f) f_y,\;\; -U[f] g_{yy} - 2\Hilb(f) g_y - \Hilb(f_y) g\bigr),
  \]
  integrating $-U[f] f_{yy}$ and $-U[f] g_{yy}$ by parts and using Lemma~\ref{lem:vel_nl}(1) gives $\le C(\norm{\Hilb(f)}_{L^\infty} + \norm{F}_{\mathcal{X}}) E_{1, M}$; the local stretching terms give $\le 2\norm{\Hilb(f)}_{L^\infty} E_{1, M}$; and the nonlocal stretching term $-M_4\int W_{p, M} g\Hilb(f_y) g_y\,dy$ uses the uniform-$A_2$ weight $\widehat{W}_M = \langle y\rangle^{-\frac{1-\gamma}{4}} W_{p, M}$ from \eqref{eq:A2_weights} to yield
  \[
    \left|M_4\int_{\R} W_{p, M} g\Hilb(f_y) g_y\,dy\right|
    \le M_4^{1/2} C_{A_2}\norm{\langle y\rangle^{\frac{1-\gamma}{4}} g}_{L^\infty} E_{1, M}.
  \]
  Absorbing the linear error terms into $\frac{\delta_1^\infty}{2} E_{1, M}$ proves \eqref{eq:E1_ineq}.

  \textbf{2. Proof of \eqref{eq:E4_ineq}:}
  \begin{itemize}
    \item \emph{Local linear terms:} Expanding $\partial_y^4(\bar{V} f_y + f - g)$ and $\partial_y^4(\bar{V} g_y + (2 + \bar{U}') g)$, the top transport-damping terms plus $-(\partial_y^4 g)(\partial_y^4 f)$ yield at least
    \[
      2\delta_4 E_{4, M}
      + \varepsilon_4\norm{W_{p, M}^{1/2}\partial_y^4 f}_{L^2}^2
      + M_4\int_{\R} \frac{M_4}{4\varepsilon_4}\bar{\Upsilon}^2 W_{p, M}(\partial_y^4 g)^2\,dy
    \]
    by Lemma~\ref{lem:rho}(3). Every lower-order Leibniz coefficient $b_j$ ($1 \le j \le 4$) is a linear combination of $\partial_y^j\bar{U}'$, obeying $|b_j(y)| \lesssim \langle y\rangle^{-\alpha_* - j}$: for $j \in \{2, 3, 4\}$, $W_{p, M}^{1/2} W_0^{-1/2}|b_j| \in L^\infty(\R)$ gives $\le C\norm{F}_{\mathcal{X}} E_{4, M}^{1/2}$; for $j = 1$, $b_1 \in L^\infty(\R)$ and weighted interpolation \eqref{eq:w_interp} ($\mathcal{I}_3 \lesssim \mathcal{I}_1^{1/3} \mathcal{I}_4^{2/3} + \mathcal{I}_1$) give $\le \frac{\delta_4}{20} E_{4, M} + C E_{1, M}$.
    \item \emph{Non-skew-adjoint top linear coupling:} Consider $-M_4\int W_{p, M}\bar{\Upsilon}\Hilb(\partial_y^4 f)(\partial_y^4 g)\,dy$ and split $\bar{\Upsilon} = \chi_{R_{\mathrm{cut}}}\bar{\Upsilon} + (1 - \chi_{R_{\mathrm{cut}}})\bar{\Upsilon}$. On $|y| \ge R_{\mathrm{cut}}$, Lemma~\ref{lem:A2_unif} with $\widetilde{W}_M = \langle y\rangle^{-2\sigma_A} W_{p, M}$ gives
    \begin{align*}
      \left|M_4\int_{\R} (1 - \chi_{R_{\mathrm{cut}}}) W_{p, M}\bar{\Upsilon}\Hilb(\partial_y^4 f)(\partial_y^4 g)\,dy\right|
      &\le C_{A_2} M_4^{1/2}\norm{(1 - \chi_{R_{\mathrm{cut}}})\langle y\rangle^{2\sigma_A}\bar{\Upsilon}}_{L^\infty} E_{4, M} \\
      &\lesssim R_{\mathrm{cut}}^{-\alpha_*} E_{4, M}
      \le \frac{\delta_4}{20} E_{4, M}
    \end{align*}
    for fixed large $R_{\mathrm{cut}}$ independent of $M$. On $[-2R_{\mathrm{cut}}, 2R_{\mathrm{cut}}]$, write
    \[
      W_{p, M}^{1/2}\Hilb(\partial_y^4 f) = \Hilb(W_{p, M}^{1/2}\partial_y^4 f) + [W_{p, M}^{1/2}, \Hilb](\partial_y^4 f).
    \]
    By $L^2$-isometry of $\Hilb$ and Young's inequality, the principal part satisfies
    \[
      \left|M_4\int_{\R} \chi_{R_{\mathrm{cut}}}\bar{\Upsilon}\,\Hilb\bigl(W_{p, M}^{1/2}\partial_y^4 f\bigr)\,\bigl(W_{p, M}^{1/2}\partial_y^4 g\bigr)\,dy\right|
      \le \varepsilon_4\norm{W_{p, M}^{1/2}\partial_y^4 f}_{L^2}^2 + M_4\int_{\R} \frac{M_4}{4\varepsilon_4}\bar{\Upsilon}^2 W_{p, M}(\partial_y^4 g)^2\,dy,
    \]
    which is absorbed directly by the reserved margin from Lemma~\ref{lem:rho}(3). For the commutator $\chi_{R_{\mathrm{cut}}}\bar{\Upsilon}[W_{p, M}^{1/2}, \Hilb](\partial_y^4 f)$, split $f = \chi_{4R_{\mathrm{cut}}} f + f_{\mathrm{far}}$ with $f_{\mathrm{far}} := (1 - \chi_{4R_{\mathrm{cut}}}) f$:
    \begin{itemize}
      \item on $\chi_{4R_{\mathrm{cut}}} f$ (supported in $[-8R_{\mathrm{cut}}, 8R_{\mathrm{cut}}]$), replace $W_{p, M}^{1/2}$ by $h_{R_{\mathrm{cut}}, M} := \chi_{8R_{\mathrm{cut}}} W_{p, M}^{1/2}$, which lies in $C_c^\infty([-16R_{\mathrm{cut}}, 16R_{\mathrm{cut}}])$ and is uniformly bounded in $H^5(\R)$ for all $M \ge 1$, and apply Lemma~\ref{lem:comm} ($m = 4$) to obtain
      \[
        \norm{\chi_{R_{\mathrm{cut}}}\bar{\Upsilon}[h_{R_{\mathrm{cut}}, M}, \Hilb]\partial_y^4(\chi_{4R_{\mathrm{cut}}} f)}_{L^2}
        \le C(R_{\mathrm{cut}})\norm{\chi_{4R_{\mathrm{cut}}} f}_{L^2}
        \le C'(R_{\mathrm{cut}})\norm{f}_{L^2(W_0)};
      \]
      \item on $f_{\mathrm{far}}$ (supported in $\{|s| \ge 4R_{\mathrm{cut}}\}$), for $y \in [-2R_{\mathrm{cut}}, 2R_{\mathrm{cut}}]$ we have $|y - s| \ge \frac{1}{2}|s| \ge 2R_{\mathrm{cut}}$; since $\partial_s^r f_{\mathrm{far}}(s) \to 0$ as $|s| \to \infty$ ($0 \le r \le 3$), integrating by parts four times in $s$ yields
      \[
        \bigl([W_{p, M}^{1/2}, \Hilb]\partial_y^4 f_{\mathrm{far}}\bigr)(y)
        = \frac{1}{\pi}\int_{|s| \ge 4R_{\mathrm{cut}}} \partial_s^4\!\left(\frac{W_{p, M}(y)^{1/2} - W_{p, M}(s)^{1/2}}{y - s}\right) f_{\mathrm{far}}(s)\,ds.
      \]
      Because $|\partial_s^r(W_{p, M}(s)^{1/2})| \lesssim \langle s\rangle^{p - r}$ uniformly in $M \ge 1$, the kernel is bounded uniformly by $C(R_{\mathrm{cut}})|s|^{p - 5}$, and multiplying by $W_0(s)^{-1/2} \asymp |s|^{\gamma/2}$ gives $|s|^{p + \frac{\gamma}{2} - 5} \in L^2(|s| \ge 4R_{\mathrm{cut}})$ (as $p + \frac{\gamma}{2} - 5 < -3$). Cauchy--Schwarz yields
      \[
        \norm{\chi_{R_{\mathrm{cut}}}\bar{\Upsilon}[W_{p, M}^{1/2}, \Hilb]\partial_y^4 f_{\mathrm{far}}}_{L^2}
        \le C''(R_{\mathrm{cut}})\norm{f}_{L^2(W_0)}
      \]
      uniformly in $M \ge 1$.
    \end{itemize}
    Thus the commutator contributes $\le \frac{\delta_4}{20} E_{4, M} + C(R_{\mathrm{cut}})\norm{F}_{\mathcal{X}}^2$.
    \item \emph{Lower linear nonlocal terms:} In $\partial_y^4(\bar{\Omega}' U[f])$, $\partial_y^4(\bar{\Upsilon}' U[f])$, and $\sum_{j=1}^4 \binom{4}{j}(\partial_y^j\bar{\Upsilon})\Hilb(\partial_y^{4-j} f)$, every term with derivative order $\le 2$ on $f$ has $L^2(W_{p, M})$-norm $\lesssim \norm{F}_{\mathcal{X}}$ (by $W_{p, M}^{1/2} W_0^{-1/2}(|\bar{\Omega}'| + |\bar{\Upsilon}'|) \in L^\infty$ and \eqref{eq:U_W0_bound}). The three order-$3$ terms $\bar{\Omega}'\Hilb(\partial_y^3 f)$, $\bar{\Upsilon}'\Hilb(\partial_y^3 f)$, and $4\bar{\Upsilon}'\Hilb(\partial_y^3 f)$ obey $|\bar{\Omega}'| + |\bar{\Upsilon}'| \lesssim \langle y\rangle^{-2\sigma_A}$, so Lemma~\ref{lem:A2_unif} with $\widetilde{W}_M$ and \eqref{eq:w_interp} bound them by $C \mathcal{I}_3 \mathcal{I}_4 \le \frac{\delta_4}{20} E_{4, M} + C E_{1, M}$.
    \item \emph{Dissipation and viscous forcing:} Because $p_1 < p_1' < \frac{1 + \alpha_{\min}}{2}$ by \eqref{eq:p1_def}, Lemma~\ref{lem:frac_comm}(1) applied to $\partial_y^4 f, \partial_y^4 g \in H^1(\R)$ gives the uniform-in-$M$ lower bound
    \[
      \nu_1 e^{-\kappa_1\tau}\mathcal{Q}_{\alpha, M}(\partial_y^4 f)
      + M_4\nu_2 e^{-\kappa_2\tau}\mathcal{Q}_{\beta, M}(\partial_y^4 g)
      \ge -C_{\mathrm{diss}}\,\nu_{\mathrm{eff}}(\tau)\, E_{4, M}.
    \]
    For the viscous forcing $\partial_y^4\mathcal{F}_{\mathrm{visc}}(\tau)$, Cauchy--Schwarz, $W_{p, M} \le W_{p_1', \infty}$, and Lemma~\ref{lem:vel_nl}(5) yield uniformly in $M \ge 1$:
    \begin{align*}
      &\left|\int_{\R} W_{p, M}\Bigl(\nu_1 e^{-\kappa_1\tau}\bigl((-\Delta)^{\alpha/2}\partial_y^4\bar{\Omega}\bigr)\,\partial_y^4 f
        + M_4\nu_2 e^{-\kappa_2\tau}\bigl((-\Delta)^{\beta/2}\partial_y^4\bar{\Upsilon}\bigr)\,\partial_y^4 g\Bigr)\,dy\right| \\
      &\qquad \le C\,\nu_{\mathrm{eff}}(\tau)\,E_4'\bigl[(-\Delta)^{\alpha/2}\bar{\Omega},\, (-\Delta)^{\beta/2}\bar{\Upsilon}\bigr]^{1/2} E_{4, M}^{1/2}
      \le C'\,\nu_{\mathrm{eff}}(\tau)\, E_{4, M}^{1/2}.
    \end{align*}
    \item \emph{Nonlinear terms ($A_2$-free middle closure):} In $\partial_y^4\mathcal{N}(f, g)$, the top transport terms $-U[f]\partial_y^5 f$ and $-U[f]\partial_y^5 g$ integrate by parts to at most $C(\norm{\Hilb(f)}_{L^\infty} + \norm{F}_{\mathcal{X}}) E_{4, M}$; the local top terms $-4\Hilb(f)\partial_y^4 f$ and $-5\Hilb(f)\partial_y^4 g$ contribute at most $C\norm{\Hilb(f)}_{L^\infty} E_{4, M}$; and the nonlocal top stretching term uses $\widehat{W}_M$ from \eqref{eq:A2_weights} to yield
    \[
      \left|M_4\int_{\R} W_{p, M}\,g\,\Hilb(\partial_y^4 f)\,(\partial_y^4 g)\,dy\right|
      \le C\norm{\langle y\rangle^{\frac{1-\gamma}{4}} g}_{L^\infty} E_{4, M}.
    \]

    Every remaining middle nonlinear term has one of the three forms $\Hilb(f') h^{(3)}$, $\Hilb(f'') h''$, or $\Hilb(f^{(3)}) h'$ ($h \in \{f, g\}$). Write $\mathcal{I}_j := \norm{W_{p, M}^{1/2}\partial_y^j F}_{L^2}$ ($j = 1, 2, 3, 4$), so $W_{p, M} \ge c_\rho > 0$ implies $\norm{\partial_y^j h}_{L^2} \lesssim \mathcal{I}_j$ and unweighted $L^2$-isometry of $\Hilb$ applies with \emph{zero} $A_2$ weights:
    \begin{itemize}
      \item \emph{Form $\Hilb(f') h^{(3)}$:} $\norm{\Hilb(f')}_{L^\infty} \lesssim \norm{\Hilb(f')}_{L^2}^{1/2}\norm{\Hilb(f'')}_{L^2}^{1/2} = \norm{f'}_{L^2}^{1/2}\norm{f''}_{L^2}^{1/2} \lesssim \mathcal{I}_1^{1/2} \mathcal{I}_2^{1/2}$, giving $\bigl|\int W_{p, M}\Hilb(f') h^{(3)} h^{(4)}\,dy\bigr| \lesssim \mathcal{I}_1^{1/2} \mathcal{I}_2^{1/2} \mathcal{I}_3 \mathcal{I}_4$.
      \item \emph{Form $\Hilb(f'') h''$:} Weighted 1D Sobolev on $W_{p, M}^{1/2} h''$ (using $|(W_{p, M}^{1/2})'/W_{p, M}^{1/2}| \lesssim 1$) gives $\norm{W_{p, M}^{1/2} h''}_{L^\infty} \lesssim \mathcal{I}_2^{1/2}(\mathcal{I}_3^{1/2} + \mathcal{I}_2^{1/2})$, so placing $\Hilb(f'')$ in unweighted $L^2(\R)$ yields $\bigl|\int W_{p, M}\Hilb(f'') h'' h^{(4)}\,dy\bigr| \le \norm{W_{p, M}^{1/2} h''}_{L^\infty}\norm{\Hilb(f'')}_{L^2} \mathcal{I}_4 \lesssim \mathcal{I}_2^{3/2}(\mathcal{I}_3^{1/2} + \mathcal{I}_2^{1/2}) \mathcal{I}_4$.
      \item \emph{Form $\Hilb(f^{(3)}) h'$:} Weighted 1D Sobolev gives $\norm{W_{p, M}^{1/2} h'}_{L^\infty} \lesssim \mathcal{I}_1^{1/2}(\mathcal{I}_2^{1/2} + \mathcal{I}_1^{1/2})$, and placing $\Hilb(f^{(3)})$ in unweighted $L^2(\R)$ yields $\bigl|\int W_{p, M}\Hilb(f^{(3)}) h' h^{(4)}\,dy\bigr| \lesssim \mathcal{I}_1^{1/2}(\mathcal{I}_2^{1/2} + \mathcal{I}_1^{1/2}) \mathcal{I}_3 \mathcal{I}_4$.
    \end{itemize}
    Substituting \eqref{eq:w_interp} ($\mathcal{I}_2 \lesssim \mathcal{I}_1^{2/3}(\mathcal{I}_1 + \mathcal{I}_4)^{1/3}$, $\mathcal{I}_3 \lesssim \mathcal{I}_1^{1/3}(\mathcal{I}_1 + \mathcal{I}_4)^{2/3}$) reduces every single one of these products to
    \[
      \mathcal{I}_1^{7/6}(\mathcal{I}_1 + \mathcal{I}_4)^{5/6} \mathcal{I}_4 + \mathcal{I}_1^{4/3}(\mathcal{I}_1 + \mathcal{I}_4)^{2/3} \mathcal{I}_4
      \lesssim \mathcal{I}_1(\mathcal{I}_1 + \mathcal{I}_4)^2
      \lesssim E_{1, M}^{1/2}\bigl(E_{1, M} + E_{4, M}\bigr).
    \]
  \end{itemize}
  Collecting all contributions---the four explicitly allocated $\frac{\delta_4}{20} E_{4, M}$ terms consume $\frac{1}{5}\delta_4 E_{4, M}$, and absorbing the remaining lower-order linear terms bounded by $C\norm{F}_{\mathcal{X}} E_{4, M}^{1/2}$ via Young's inequality consumes an additional $\frac{1}{5}\delta_4 E_{4, M}$ (total damping spent $\frac{2}{5}\delta_4 < \frac{3}{2}\delta_4$, leaving more than $\frac{\delta_4}{2} E_{4, M}$)---yields \eqref{eq:E4_ineq}.

  \textbf{3. Sequential linear Gr\"onwall persistence and strong weighted continuity:}
  On any compact $[\tau_0, \tau_1] \subset [\tau_0, \tau_{\max})$, $(\Omega, \Upsilon) \in C([\tau_0, \tau_1]; H^6(\R)^2) \cap L^\infty([\tau_0, \tau_1]; \mathcal{Y}_6)$ gives $|\Upsilon(y, \tau)| \lesssim_{\tau_1} \langle y\rangle^{-1/2}$ (by 1D Sobolev on $\langle x\rangle^{1/2}\upsilon$), while $|\bar{\Upsilon}(y)| \lesssim \langle y\rangle^{-2\alpha_*}$ and $\frac{1-\gamma}{4} < \frac{\alpha_*}{2} < \min(\frac{1}{2}, 2\alpha_*)$; hence $\sup_{\tau \in [\tau_0, \tau_1]}\Lambda_{\mathrm{nl}}(\tau) \le \Lambda_0(\tau_1) < \infty$ uniformly in $M \ge 1$. Applying $E_{k, M}^{1/2} \le 1 + E_{k, M}$ to \eqref{eq:E1_ineq} yields a strictly linear uniform-in-$M$ Gr\"onwall bound $\sup_{M \ge 1}\sup_{[\tau_0, \tau_1]} E_{1, M}(\tau) \le B_1(\tau_1) < \infty$. Substituting $E_{1, M}^{1/2} \le B_1(\tau_1)^{1/2}$ into \eqref{eq:E4_ineq} turns \eqref{eq:E4_ineq} into a strictly linear uniform-in-$M$ Gr\"onwall inequality for $E_{4, M}$, giving $\sup_{M \ge 1}\sup_{[\tau_0, \tau_1]} E_{4, M}(\tau) < \infty$. Monotone convergence as $M \to \infty$ gives finiteness of $E_1, E_4$ and the integral inequalities at $M = \infty$. Repeating the identical argument at $p = p_1'$ yields $\sup_{[\tau_0, \tau_1]}(E_1'(\tau) + E_4'(\tau)) < \infty$, hence uniform tail tightness $\sup_{[\tau_0, \tau_1]}\int_{|y| \ge R_{\mathrm{tail}}} W(y)|\partial_y^k F(y, \tau)|^2\,dy \lesssim R_{\mathrm{tail}}^{-2\varepsilon'} \to 0$ as $R_{\mathrm{tail}} \to \infty$ ($k \in \{1, 4\}$). Combined with $(\Omega, \Upsilon) \in C([\tau_0, \tau_1]; H^6(\R)^2)$, this proves strong continuity in $L^2(\R)^4$.
\end{proof}

\section{Brouwer Shooting, Globally Nonnegative Data, and Proofs of Main Results}\label{sec:shooting}

The local well-posedness, continuation criterion, continuous dependence, vanishing-viscosity convergence, and exact Duhamel recovery of $\theta$ for \eqref{eq:fhl}--\eqref{eq:fhl_uv} are established in full detail in Appendix~\ref{app:lwp} (Lemma~\ref{lem:lwp}). Here we combine Proposition~\ref{prop:spectral}, Proposition~\ref{prop:energies}, and Lemma~\ref{lem:lwp} to prove Theorem~\ref{thm:transfer} and Corollaries~\ref{cor:hqww}--\ref{cor:chh}.

\subsection{Proof of Theorem~\ref{thm:transfer}}

Fix the decay rate
\[
  \gamma_0 := \frac{1}{8}\min\!\bigl(\mu_*,\; \delta_1^\infty,\; \delta_4,\; \kappa_1,\; \kappa_2\bigr) > 0,
\]
where $\mu_*$ is from Proposition~\ref{prop:spectral}, $\delta_1^\infty, \delta_4$ are from Proposition~\ref{prop:energies}, and $\kappa_1 = 1 - \alpha\bar{c}_l > 0$, $\kappa_2 = 1 - \beta\bar{c}_l > 0$. Let $\ip{\cdot}{\cdot}_u$ be the inner product on $\mathcal{X}_u$ from Proposition~\ref{prop:spectral}(3) for this $\gamma_0$, satisfying \eqref{eq:lyap_u}.

\textbf{Step 1: Two-scale globally nonnegative shooting family.}
By Proposition~\ref{prop:spectral}(2), $2 \le d = \dim\mathcal{X}_u < \infty$. Let $\{e_1, \dots, e_d\}$ be an orthonormal basis of $(\mathcal{X}_u, \ip{\cdot}{\cdot}_u)$. By density of $C_{c,\mathrm{odd}}^\infty(\R)^2$ in $\mathcal{X}$, fix $\tilde{\phi}_1, \dots, \tilde{\phi}_d \in C_{c,\mathrm{odd}}^\infty(\R)^2$ so close to $e_1, \dots, e_d$ in $\mathcal{X}$ that $\Pi_{\mathrm{proj}}(c) := \sum_{j=1}^d c_j P_u\tilde{\phi}_j$ is invertible with $\norm{\Pi_{\mathrm{proj}}^{-1}} \le 2$. Choose $R_\phi \ge 1$ (independent of $\tau_0$) so $\bigcup_{j=1}^d \operatorname{supp}(\tilde{\phi}_j) \subset [-R_\phi, R_\phi]$, set $V_u := \operatorname{span}\{\tilde{\phi}_1, \dots, \tilde{\phi}_d\} \subset C_{c,\mathrm{odd}}^\infty([-R_\phi, R_\phi])^2$, and pick $C_{\mathrm{eq}} \ge 1$ such that $\norm{v}_{\mathcal{X}} \le C_{\mathrm{eq}}\norm{v}_u$ and $\norm{P_u w}_u \le C_{\mathrm{eq}}\norm{w}_{\mathcal{X}}$ for all $v \in \mathcal{X}_u, w \in \mathcal{X}$.

Fix smooth even cutoffs $\chi, \zeta \in C_c^\infty([-2, 2])$ with $0 \le \chi, \zeta \le 1$, $\chi \equiv \zeta \equiv 1$ on $[-1, 1]$, and $\chi, \zeta$ nonincreasing on $[0, \infty)$. Because $(\bar{\Omega}, \bar{\Upsilon}) \in \mathcal{X}$ with $E_1'[\bar{\Omega}, \bar{\Upsilon}], E_4'[\bar{\Omega}, \bar{\Upsilon}] < \infty$ (since $-\frac{\gamma}{2} - \alpha_* < -\frac{1}{2}$ and $p_1' - \alpha_* - 1 < -\frac{1}{2}$), for every $\tau_0 \ge 1$ we may fix $R = R(\tau_0) > 2R_\phi$ large enough that the truncation error $r_R := \bigl((\chi(\cdot/R) - 1)\bar{\Omega},\; (\chi(\cdot/R) - 1)\bar{\Upsilon}\bigr)$ obeys
\[
  \norm{r_R}_{\mathcal{X}} + E_1'[r_R]^{1/2} + E_4'[r_R]^{1/2} \le \frac{1}{8(1 + C_{\mathrm{eq}})}\, e^{-\gamma_0\tau_0}.
\]
To obtain a globally nonnegative even primitive $\theta_0 \ge 0$ despite $\bar{\Upsilon} > 0$ on $(0, \infty)$, define the positive even plateau
\[
  \Theta_{\mathrm{plat}, R}(y) := 1 + \int_0^y \chi(s/R)\,\bar{\Upsilon}(s)\,ds,
\]
which satisfies $\Theta_{\mathrm{plat}, R}(y) \ge 1$ for all $y \in \R$ and equals the constant height
\[
  H(R) := 1 + \int_0^{2R}\chi(s/R)\bar{\Upsilon}(s)\,ds
\]
on $\{|y| \ge 2R\}$. For $R_2 > 4R$, define $\Theta_{\mathrm{bg}}(y) := \zeta(y/R_2)\,\Theta_{\mathrm{plat}, R}(y)$, which lies in $C_{c,\mathrm{even}}^\infty([-2R_2, 2R_2])$. Because $\zeta(y/R_2) \equiv 1$ on $[-2R, 2R]$ and $\Theta_{\mathrm{plat}, R} \equiv H(R)$ on $\operatorname{supp}(\zeta'(\cdot/R_2))$, we have the exact derivative identity
\[
  \Theta_{\mathrm{bg}}'(y) = \chi(y/R)\,\bar{\Upsilon}(y) + r_{R_2}^{\mathrm{ramp}}(y),
  \qquad
  r_{R_2}^{\mathrm{ramp}}(y) := \frac{H(R)}{R_2}\,\zeta'(y/R_2),
\]
where $r_{R_2}^{\mathrm{ramp}}$ is odd and supported in $R_2 \le |y| \le 2R_2$. Direct scaling gives
\begin{align*}
  &\norm{(0, r_{R_2}^{\mathrm{ramp}})}_{\mathcal{X}} + E_1'\bigl[(0, r_{R_2}^{\mathrm{ramp}})\bigr]^{1/2} + E_4'\bigl[(0, r_{R_2}^{\mathrm{ramp}})\bigr]^{1/2} \\
  &\qquad \lesssim H(R)\bigl(R_2^{-(1+\gamma)/2} + R_2^{p_1' - 3/2}\bigr) \to 0
  \qquad (R_2 \to \infty),
\end{align*}
because $p_1' < 1 < \frac{3}{2}$. Fixing $R_2 = R_2(\tau_0, R) > 4R$ sufficiently large ensures that the combined background error $r_{\mathrm{tot}} := r_R + (0, r_{R_2}^{\mathrm{ramp}})$ obeys
\begin{equation}\label{eq:R_tail}
  \norm{r_{\mathrm{tot}}}_{\mathcal{X}} + E_1'[r_{\mathrm{tot}}]^{1/2} + E_4'[r_{\mathrm{tot}}]^{1/2}
  \le \frac{1}{4(1 + C_{\mathrm{eq}})}\, e^{-\gamma_0\tau_0}.
\end{equation}

Now fix any $v_s = (v_{s, f}, v_{s, g}) \in C_{c,\mathrm{odd}}^\infty([-R_\phi, R_\phi])^2$ obeying $\norm{v_s}_{\mathcal{X}} + E_1'[v_s]^{1/2} + E_4'[v_s]^{1/2} \le \eta_0 := \frac{1}{4(1 + C_{\mathrm{eq}})}$. For each $b_0 \in \overline{B}_u(0, 1) := \{b \in \mathcal{X}_u : \norm{b}_u \le 1\}$, set
\begin{align*}
  \Psi(b_0) = \bigl(\Psi_f(b_0), \Psi_g(b_0)\bigr) &:= v_s + \sum_{j=1}^d c_j(b_0)\,\tilde{\phi}_j \in C_{c,\mathrm{odd}}^\infty([-R_\phi, R_\phi])^2, \\
  c(b_0) &:= \Pi_{\mathrm{proj}}^{-1}\bigl(b_0 - P_u v_s - e^{\gamma_0\tau_0} P_u r_{\mathrm{tot}}\bigr).
\end{align*}
Then $P_u\Psi(b_0) = b_0 - e^{\gamma_0\tau_0} P_u r_{\mathrm{tot}}$, and there is a constant $C_\Psi > 0$ independent of $\tau_0, R, R_2, v_s, b_0$ such that
\begin{equation}\label{eq:Psi_bounds}
  \norm{\Psi(b_0)}_{\mathcal{X}} + E_1'[\Psi(b_0)]^{1/2} + E_4'[\Psi(b_0)]^{1/2} \le C_\Psi
  \qquad (\forall\, b_0 \in \overline{B}_u(0, 1)).
\end{equation}
Setting $T := e^{-\tau_0}$, $y := x T^{-\bar{c}_l}$, and $\Phi_g(y; b_0) := -\int_y^\infty \Psi_g(b_0)(s)\,ds$ in $C_{c,\mathrm{even}}^\infty([-R_\phi, R_\phi])$, define the physical initial data $(\omega_0, \theta_0)(\cdot; b_0)$ by \eqref{eq:init_data} (with $\psi_u := \sum_{j=1}^d c_j(b_0)\tilde{\phi}_j$). Then $\theta_{0, x}(x; b_0) = T^{-2}\bigl(\bar{\Upsilon}(y) + g_0(y; b_0)\bigr)$ where $F_0(y; b_0) := r_{\mathrm{tot}}(y) + e^{-\gamma_0\tau_0}\Psi(b_0)(y)$ satisfies $b(\tau_0; b_0) = e^{\gamma_0\tau_0} P_u F_0(\cdot; b_0) = b_0$. Furthermore, for $|y| \ge R_\phi$ we have $\Phi_g(y; b_0) = 0$ and $\Theta_{\mathrm{bg}}(y) \ge 0$, while for $|y| \le R_\phi$ we have $\Theta_{\mathrm{bg}}(y) \ge 1$ and $|\Phi_g(y; b_0)| \le C_\Phi$ independently of $\tau_0, R, R_2, b_0$; taking $\tau_0$ large enough that $C_\Phi e^{-\gamma_0\tau_0} \le \frac{1}{2}$ guarantees $\theta_0(x; b_0) \ge 0$ everywhere on $\R$ for every $b_0 \in \overline{B}_u(0, 1)$.

\textbf{Step 2: Cutoff-regularized Duhamel representation in $\mathcal{X}$.}
Let $(\omega, \upsilon)(\cdot, t; b_0)$ be the maximal solution of \eqref{eq:fhl_uv} from Lemma~\ref{lem:lwp}(1), belonging to
\[
  C\bigl([0, T_{\max}(b_0)); H^6_{\mathrm{odd}}(\R)^2\bigr) \cap L^\infty_{\mathrm{loc}}\bigl([0, T_{\max}(b_0)); \mathcal{Y}_6\bigr),
\]
and write \eqref{eq:F_pde} as $\partial_\tau F + \mathcal{L}_* F = \mathcal{G}(\tau)$, where $\mathcal{G}(\tau) := \mathcal{N}(F(\tau)) - \mathcal{D}_\nu(\tau) F(\tau) + \mathcal{F}_{\mathrm{visc}}(\tau)$. By Proposition~\ref{prop:energies} and Lemma~\ref{lem:vel_nl}(4)--(5), $\mathcal{G}$ lies in $C([\tau_0, \tau_{\max}(b_0)); \mathcal{X})$. For any compact interval $[\tau_0, \tau_1] \subset [\tau_0, \tau_{\max}(b_0))$ and cutoff $\psi_L(y) = \psi(y/L)$, the localized perturbation $F_L := \psi_L F$ lies in $C^1([\tau_0, \tau_1]; \mathcal{X}) \cap C([\tau_0, \tau_1]; D(\mathcal{L}_*))$ and solves
\[
  \partial_\tau F_L + \mathcal{L}_* F_L = \psi_L\mathcal{G} + [\mathcal{L}_*, \psi_L] F,
\]
giving
\[
  F_L(\tau) = S(\tau - \tau_0) F_L(\tau_0) + \int_{\tau_0}^\tau S(\tau - s)\bigl(\psi_L\mathcal{G}(s) + [\mathcal{L}_*, \psi_L] F(s)\bigr)\,ds.
\]
As $L \to \infty$, $F_L \to F$ and $\psi_L\mathcal{G} \to \mathcal{G}$ in $\mathcal{X}$ uniformly on $[\tau_0, \tau_1]$, while $[\mathcal{L}_*, \psi_L] F \to 0$ in $\mathcal{X}$ uniformly on $[\tau_0, \tau_1]$ (using $|\bar{V}\psi_L^{(j)}| \lesssim L^{1-j}\mathbf{1}_{L \le |y| \le 2L}$, $W_0 \in A_2(\R)$ for $[\Hilb, \psi_L] f = (1 - \psi_L)\Hilb(f) - \Hilb((1 - \psi_L) f)$, and the tail decay of $\bar{\Omega}' U[\cdot], \bar{\Upsilon}' U[\cdot]$). Passing $L \to \infty$ and projecting onto $\mathcal{X}_s$ and $\mathcal{X}_u$ gives
\begin{align}
  F_s(\tau) &:= P_s F(\tau) = S(\tau - \tau_0) P_s F(\tau_0) + \int_{\tau_0}^\tau S(\tau - s) P_s\mathcal{G}(s)\,ds, \label{eq:Fs_duhamel}\\
  \frac{d}{d\tau} b(\tau) &= (-\mathcal{L}_u + \gamma_0 I) b(\tau) + e^{\gamma_0\tau} P_u\mathcal{G}(\tau), \qquad b(\tau) := e^{\gamma_0\tau} P_u F(\tau). \label{eq:bu_ode}
\end{align}

\textbf{Step 3: Bootstrap closure.}
Define the bootstrap constants sequentially:
\begin{enumerate}
  \item $K_s := 4 C_S\norm{P_s}_{\mathcal{B}(\mathcal{X})}(C_\Psi + 1) + 1$, \quad $K_{\mathcal{X}} := C_{\mathrm{eq}} + K_s$,
  \item $K_1 := 4(C_\Psi + 1) + 4\left(\frac{8 C_1}{\delta_1^\infty}\right)^{1/2} K_{\mathcal{X}} + 4\frac{4 C_1(1 + \nu_1 + \nu_2)}{\delta_1^\infty} + 1$,
  \item $K_4 := 4(C_\Psi + 1) + 4\left(\frac{8 C_4}{\delta_4}(K_{\mathcal{X}}^2 + K_1^2)\right)^{1/2} + 4\frac{4 C_4(1 + \nu_1 + \nu_2)}{\delta_4} + 1$.
\end{enumerate}
Define the bootstrap conditions on $[\tau_0, \tau_1] \subset [\tau_0, \tau_{\max}(b_0))$:
\begin{equation}\label{eq:boot}
  \norm{b(\tau)}_u \le 1,
  \qquad
  \norm{F_s(\tau)}_{\mathcal{X}} \le K_s e^{-\gamma_0\tau},
  \qquad
  E_1[F(\tau)]^{1/2} \le K_1 e^{-\gamma_0\tau},
  \qquad
  E_4[F(\tau)]^{1/2} \le K_4 e^{-\gamma_0\tau}.
\end{equation}
Under \eqref{eq:boot}, $\norm{F(\tau)}_{\mathcal{X}} \le K_{\mathcal{X}} e^{-\gamma_0\tau}$, Lemma~\ref{lem:vel_nl}(2) gives $\Lambda_{\mathrm{nl}}(\tau) \le C_\Lambda e^{-\gamma_0\tau}$ (with $C_\Lambda$ depending on $K_{\mathcal{X}}, K_1$, since $\norm{F}_{\mathcal{X}}^{1/2} E_1^{1/4} \le K_{\mathcal{X}}^{1/2} K_1^{1/2} e^{-\gamma_0\tau}$), and Lemma~\ref{lem:vel_nl}(4)--(5) with $\min(\kappa_1, \kappa_2) \ge 8\gamma_0$ yield $\norm{\mathcal{G}(\tau)}_{\mathcal{X}} \le C_{\mathcal{G}} e^{-2\gamma_0\tau}$ ($C_{\mathcal{G}}$ independent of $\tau_0$). For $\tau_0$ sufficiently large:
\begin{itemize}
  \item \emph{Stable component:} By \eqref{eq:Fs_duhamel}, \eqref{eq:semigroup_decay}, \eqref{eq:R_tail}, \eqref{eq:Psi_bounds}, and $\mu_* \ge 8\gamma_0$,
  \[
    \norm{F_s(\tau)}_{\mathcal{X}}
    \le \frac{1}{4} K_s e^{-\gamma_0\tau} + \frac{C_S\norm{P_s} C_{\mathcal{G}}}{\mu_* - 2\gamma_0} e^{-2\gamma_0\tau}
    \le \frac{1}{2} K_s e^{-\gamma_0\tau}.
  \]
  \item \emph{Weighted energies $E_1, E_4$:} Take $\tau_0$ large enough that
  \begin{align*}
    C_1\bigl(C_\Lambda e^{-\gamma_0\tau_0} + (\nu_1 + \nu_2) e^{-8\gamma_0\tau_0}\bigr) &\le \frac{\delta_1^\infty}{100}, \\
    C_4\bigl((C_\Lambda + K_1) e^{-\gamma_0\tau_0} + (\nu_1 + \nu_2) e^{-8\gamma_0\tau_0}\bigr) &\le \min\!\left(\frac{\delta_4}{100},\; \frac{C_4}{10}\right).
  \end{align*}
  Write $\delta_1^{\mathrm{en}} := \delta_1^\infty$ and $\delta_4^{\mathrm{en}} := \delta_4$. Applying Young's inequality $C_k\nu_{\mathrm{eff}} E_{k, M}^{1/2} \le \frac{\delta_k^{\mathrm{en}}}{8} E_{k, M} + \frac{2 C_k^2\nu_{\mathrm{eff}}^2}{\delta_k^{\mathrm{en}}}$, using $E_{1, M}(s) \le E_1(s) \le K_1^2 e^{-2\gamma_0 s}$ (so $C_4(\Lambda_{\mathrm{nl}} + E_{1, M}^{1/2}) E_{1, M} \le \frac{C_4}{10} E_{1, M}$, giving combined $E_{1, M}$ forcing $\le \frac{11}{10} C_4 E_{1, M}$, well within the factor-$\frac{1}{2}$ margin since $\frac{\sqrt{11/10}}{4} < \frac{1}{2}$) and $\nu_{\mathrm{eff}}(s)^2 \le (\nu_1 + \nu_2)^2 e^{-14\gamma_0\tau_0} e^{-2\gamma_0 s}$, multiplying the finite-$M$ integral inequalities \eqref{eq:E1_ineq}--\eqref{eq:E4_ineq} by the integrating factor $e^{\frac{\delta_k^{\mathrm{en}}}{2} s}$ (noting $\frac{\delta_k^{\mathrm{en}}}{2} - 2\gamma_0 \ge \frac{\delta_k^{\mathrm{en}}}{4} > 0$), and passing $M \to \infty$ by monotone convergence yields
  \[
    E_1(\tau)^{1/2} \le \frac{1}{2} K_1 e^{-\gamma_0\tau},
    \qquad
    E_4(\tau)^{1/2} \le \frac{1}{2} K_4 e^{-\gamma_0\tau}
    \qquad (\forall\, \tau \in [\tau_0, \tau_1]).
  \]
  \item \emph{Strict outward drift on $\partial B_u(0, 1)$:} Taking $\tau_0$ large enough that $C_{\mathrm{eq}} C_{\mathcal{G}} e^{-\gamma_0\tau_0} \le \frac{\gamma_0}{4}$, whenever \eqref{eq:boot} holds at $\tau$ and $\norm{b(\tau)}_u = 1$, \eqref{eq:bu_ode} and \eqref{eq:lyap_u} yield
  \begin{equation}\label{eq:transverse}
    \frac{1}{2}\frac{d}{d\tau}\norm{b(\tau)}_u^2
    = \ip{(-\mathcal{L}_u + \gamma_0 I)b(\tau)}{b(\tau)}_u + \ip{e^{\gamma_0\tau} P_u\mathcal{G}(\tau)}{b(\tau)}_u
    \ge \frac{\gamma_0}{2} - C_{\mathrm{eq}} C_{\mathcal{G}} e^{-\gamma_0\tau_0}
    \ge \frac{\gamma_0}{4} > 0.
  \end{equation}
\end{itemize}
Finally, require $\tau_0$ large enough that $C_0 K_{\mathcal{X}} e^{-\gamma_0\tau_0} \le \frac{1}{2} I_0$, where $I_0 := \int_0^1 \bar{\Upsilon}(y)\,dy > 0$ and $C_0 := (\Lambda M_g)^{-1/2}\bigl(\int_0^1 W_0(y)^{-1}\,dy\bigr)^{1/2}$ (so that $\bigl|\int_0^1 g(y, \tau)\,dy\bigr| \le \bigl(\int_0^1 W_0^{-1}\,dy\bigr)^{1/2}\norm{g}_{L^2(W_0)} \le C_0\norm{F(\tau)}_{\mathcal{X}}$ by \eqref{eq:X_ip}).

\textbf{Step 4: Brouwer retraction and continuity of the exit map.}
Suppose for contradiction that for every $b_0 \in \overline{B}_u(0, 1)$, \eqref{eq:boot} fails before $\tau_{\max}(b_0)$, and let $\tau^*(b_0) := \sup\{\tau_1 \in [\tau_0, \tau_{\max}(b_0)) : \text{\eqref{eq:boot} holds on } [\tau_0, \tau_1]\}$. Note first that if \eqref{eq:boot} held on all of $[\tau_0, \tau_{\max}(b_0))$ with $\tau_{\max}(b_0) < \infty$ (i.e., $T_{\max}(b_0) < T$), then by Lemma~\ref{lem:vel_nl}(2) and weighted Sobolev $\norm{f_y}_{L^\infty} + \norm{g_y}_{L^\infty} \lesssim E_1^{1/2} + E_4^{1/2}$, all four physical norms
\[
  \norm{\Hilb(\omega)(t)}_{L^\infty} + \norm{\omega_x(t)}_{L^\infty} + \norm{\upsilon(t)}_{L^\infty} + \norm{\upsilon_x(t)}_{L^\infty}
  \lesssim (T - t)^{-2 - \bar{c}_l}\bigl(1 + K_{\mathcal{X}} + K_1 + K_4\bigr)
\]
would stay uniformly bounded on $[0, T_{\max}(b_0))$, contradicting the continuation criterion of Lemma~\ref{lem:lwp}(1). Hence $\tau^*(b_0) < \tau_{\max}(b_0)$ is finite for every $b_0 \in \overline{B}_u(0, 1)$; by the strict factor-$\frac{1}{2}$ slack in $F_s, E_1, E_4$ and strong continuity (Proposition~\ref{prop:energies}), the sole condition saturating at $\tau^*(b_0)$ is $\norm{b(\tau^*(b_0); b_0)}_u = 1$.

To verify continuity of $\tau^* : \overline{B}_u(0, 1) \to [\tau_0, \infty)$ without invoking continuous dependence of the weighted energies $E_1, E_4$, fix $b_0 \in \overline{B}_u(0, 1)$. For upper semicontinuity, pick any small $\varepsilon > 0$ with $\tau^*(b_0) + \varepsilon < \tau_{\max}(b_0)$; strict outward transversality \eqref{eq:transverse} at $\tau^*(b_0)$ implies $\norm{b(\tau^*(b_0) + \varepsilon; b_0)}_u > 1$ (shrinking $\varepsilon$ if needed). Because $W_0 \le 1$, we have $\norm{F(\tau; b_0') - F(\tau; b_0)}_{\mathcal{X}} \lesssim \norm{(\Omega, \Upsilon)(\tau; b_0') - (\Omega, \Upsilon)(\tau; b_0)}_{H^2(\R)^2}$, so Lemma~\ref{lem:lwp}(2) yields $\tau_{\max}(b_0') > \tau^*(b_0) + \varepsilon$ and uniform convergence $\sup_{[\tau_0, \tau^*(b_0) + \varepsilon]}\norm{b(\tau; b_0') - b(\tau; b_0)}_u \to 0$ as $b_0' \to b_0$. In particular $\norm{b(\tau^*(b_0) + \varepsilon; b_0')}_u > 1$ for $b_0'$ near $b_0$, giving $\limsup_{b_0' \to b_0}\tau^*(b_0') \le \tau^*(b_0)$.

For lower semicontinuity, suppose a sequence $b_n \to b_0$ satisfied $\tilde{\tau} := \lim_{n\to\infty}\tau^*(b_n) < \tau^*(b_0)$. Because Step~3 enforces the factor-$\frac{1}{2}$ slack on $F_s, E_1, E_4$ up to $\tau^*(b_n)$ for every $n$ (forcing $\norm{b(\tau^*(b_n); b_n)}_u = 1$), uniform convergence of $b(\cdot; b_n) \to b(\cdot; b_0)$ on $[\tau_0, \tau^*(b_0)]$ implies $\norm{b(\tilde{\tau}; b_0)}_u = 1$ at $\tilde{\tau} < \tau^*(b_0)$. Since \eqref{eq:boot} holds for $b_0$ on $[\tau_0, \tau^*(b_0)]$, \eqref{eq:transverse} gives $\frac{d}{d\tau}\norm{b(\tau; b_0)}_u^2|_{\tau = \tilde{\tau}} \ge \frac{\gamma_0}{2} > 0$, forcing $\norm{b(\tau; b_0)}_u > 1$ immediately after $\tilde{\tau}$ and contradicting the definition of $\tau^*(b_0)$. Thus $\tau^*$ is continuous on $\overline{B}_u(0, 1)$, and so is the exit map $\mathcal{E}(b_0) := b(\tau^*(b_0); b_0) \in \partial B_u(0, 1)$. On $\partial B_u(0, 1)$, $b(\tau_0; b_0) = b_0$ and \eqref{eq:transverse} force $\tau^*(b_0) = \tau_0$ and $\mathcal{E}(b_0) = b_0$, contradicting Brouwer's no-retraction theorem.

\textbf{Step 5: Conclusions of Theorem~\ref{thm:transfer} and Corollaries~\ref{cor:hqww}--\ref{cor:chh}.}
Therefore there exists $b_* \in \overline{B}_u(0, 1)$ for which \eqref{eq:boot} holds on $[\tau_0, \tau_{\max}(b_*))$, forcing $\tau_{\max}(b_*) = \infty$ ($T_{\max}(b_*) \ge T$) by Lemma~\ref{lem:lwp}(1). This yields Conclusion~(1). Since $W_0(y) \asymp 1$ on $[-1, 1]$, 1D Sobolev embedding $H^2([-1, 1]) \hookrightarrow C^1([-1, 1])$ gives $|f_y(0, \tau)| + |g_y(0, \tau)| \lesssim \norm{F(\tau)}_{\mathcal{X}} \lesssim (T - t)^{\gamma_0}$, whence
\begin{align*}
  \omega_x(0, t) &= (T - t)^{-1 - \bar{c}_l}\bigl(\bar{\Omega}'(0) + O((T - t)^{\gamma_0})\bigr) \to +\infty, \\
  \theta_{xx}(0, t) &= (T - t)^{-2 - \bar{c}_l}\bigl(\bar{\Upsilon}'(0) + O((T - t)^{\gamma_0})\bigr) \to +\infty
\end{align*}
(confirming $T_{\max}(b_*) = T$). By Step~1 and Lemma~\ref{lem:lwp}(4), $\theta \in C([0, T); H^7_{\mathrm{even}}(\R))$ solves \eqref{eq:fhl} classically with $\theta_x = \upsilon$ and $0 \le \theta(x, t) \le \norm{\theta_0}_{L^\infty(\R)}$ on $\R \times [0, T)$ (and enjoys strong vanishing-viscosity convergence in $C([0, T_1]; H^4_{\mathrm{odd}}(\R) \times H^5_{\mathrm{even}}(\R))$ on every $[0, T_1] \subset [0, T)$ by Lemma~\ref{lem:lwp}(3)--(4)). Finally, setting $x_1(t) := (T - t)^{\bar{c}_l}$,
\begin{align*}
  \theta(x_1(t), t) - \theta(0, t)
  &= (T - t)^{\bar{c}_l - 2}\int_0^1 \bigl(\bar{\Upsilon}(y) + g(y, \tau)\bigr)\,dy \\
  &\ge (T - t)^{\bar{c}_l - 2}\bigl(I_0 - C_0 K_{\mathcal{X}} e^{-\gamma_0\tau_0}\bigr)
  \ge \frac{I_0}{2}(T - t)^{\bar{c}_l - 2}.
\end{align*}
Dividing by $x_1(t)^s = (T - t)^{s\bar{c}_l}$ yields $[\theta(\cdot, t)]_{\dot C^{0, s}(\R)} \ge \frac{I_0}{2}(T - t)^{-\bar{c}_l(s - (1 - 2/\bar{c}_l))} \to +\infty$ for every $s \in (1 - 2/\bar{c}_l, 1]$, completing Conclusion~(2) and Theorem~\ref{thm:transfer}.

\subsection{Proof of Corollaries~\ref{cor:hqww} and~\ref{cor:chh}}

By Proposition~\ref{prop:reg}(2a), the smooth profile of \cite{HQWW2025} ($\bar{c}_l \in (2, 4.53)$, so $1/\bar{c}_l > 1/4.53 > 0.2207$) is admissible in the sense of Definition~\ref{def:admissible}; applying Theorem~\ref{thm:transfer} immediately yields Corollary~\ref{cor:hqww}. Likewise, under the hypotheses of Corollary~\ref{cor:chh}, Proposition~\ref{prop:reg}(2b) upgrades the rescaled steady state ($\bar{c}_l \in [2.99864, 2.99876]$, so $1/\bar{c}_l > 0.333471 > 0.33347$ and $1 - 2/\bar{c}_l < 0.33306 < \frac{1}{3}$) to full admissibility, and applying Theorem~\ref{thm:transfer} yields Corollary~\ref{cor:chh}. \qed

\begin{remark}[Authorship and AI-provenance disclosure]
  This manuscript was produced under Whetstone Math. The analytic arguments, proofs, and exposition were derived, drafted, and iteratively stress-tested with AI reasoning systems under human direction, and have not yet undergone an independent line-by-line human mathematical audit. All proofs in Sections~\ref{sec:reg}--\ref{sec:shooting} and Appendix~\ref{app:lwp} are written out in full detail to facilitate direct human verification.
\end{remark}

\appendix

\section{Coupled Two-Field $\mathcal{Y}_6$ Local Well-Posedness, Vanishing Viscosity, and Primitive Recovery}\label{app:lwp}

To handle the algebraically growing velocity $U[\omega](x) = \int_0^x \Hilb(\omega)(s)\,ds = O(|x|^{1/2}\norm{\omega}_{L^2})$ in uniqueness, approximation, and primitive $\theta$-recovery, define the weighted space
\[
  \mathcal{Y}_6 := \left\{(\omega, \upsilon) \in H^6_{\mathrm{odd}}(\R)^2 : \sum_{m=0}^5\Bigl(\norm{\langle x\rangle^{1/2}\partial_x^m\omega}_{L^2(\R)} + \norm{\langle x\rangle^{1/2}\partial_x^m\upsilon}_{L^2(\R)}\Bigr) < \infty\right\},
\]
which contains $C_{c,\mathrm{odd}}^\infty(\R)^2$.

\begin{lemma}[Weighted $\mathcal{Y}_6$ Local Well-Posedness, Vanishing Viscosity, and Primitive $\theta$ Recovery]\label{lem:lwp}
  Fix $\alpha, \beta \in (0, 2]$ and $\nu_1, \nu_2 \ge 0$.
  \begin{enumerate}
    \item \emph{Local well-posedness and continuation in $\mathcal{Y}_6$:} For every $(\omega_0, \upsilon_0) \in \mathcal{Y}_6$, system \eqref{eq:fhl_uv} admits a unique maximal classical solution
    \[
      (\omega, \upsilon) \in C\bigl([0, T_{\max}); H^6_{\mathrm{odd}}(\R)^2\bigr) \cap L^\infty_{\mathrm{loc}}\bigl([0, T_{\max}); \mathcal{Y}_6\bigr)
    \]
    with blow-up criterion
    \begin{equation}\label{eq:cont_crit}
      \int_0^{T_{\max}} \Bigl(\norm{\Hilb(\omega)(t)}_{L^\infty} + \norm{\omega_x(t)}_{L^\infty} + \norm{\upsilon(t)}_{L^\infty} + \norm{\upsilon_x(t)}_{L^\infty}\Bigr)\,dt = \infty
      \qquad \text{whenever } T_{\max} < \infty.
    \end{equation}
    \item \emph{Lifespan openness and $H^4$ continuous dependence:} Let $(\omega_0, \upsilon_0) \in \mathcal{Y}_6$ and $T_1 \in (0, T_{\max})$. There exist $\eta_6 > 0$ and $B_6 < \infty$ such that every $(\widetilde{\omega}_0, \widetilde{\upsilon}_0) \in \mathcal{Y}_6$ with $\norm{\widetilde{\omega}_0 - \omega_0}_{H^6} + \norm{\widetilde{\upsilon}_0 - \upsilon_0}_{H^6} < \eta_6$ has maximal lifespan $\widetilde{T}_{\max} > T_1$, satisfies $\sup_{[0, T_1]}(\norm{\widetilde{\omega}}_{H^6} + \norm{\widetilde{\upsilon}}_{H^6}) \le B_6$, and obeys $\sup_{[0, T_1]}(\norm{\widetilde{\omega} - \omega}_{H^4} + \norm{\widetilde{\upsilon} - \upsilon}_{H^4}) \to 0$ as $\norm{\widetilde{\omega}_0 - \omega_0}_{H^6} + \norm{\widetilde{\upsilon}_0 - \upsilon_0}_{H^6} \to 0$.
    \item \emph{Vanishing-viscosity ($\varepsilon\partial_{xx}$) convergence for $(\omega, \upsilon)$:} For $(\omega_0, \upsilon_0) \in \mathcal{Y}_6$ and any $T_1 \in (0, T_{\max})$, the $\varepsilon\partial_{xx}$-regularized system
    \[
    \begin{aligned}
      \partial_t\omega^\varepsilon + U[\omega^\varepsilon]\omega_x^\varepsilon &= \upsilon^\varepsilon - \nu_1(-\Delta)^{\alpha/2}\omega^\varepsilon + \varepsilon\omega_{xx}^\varepsilon, \\
      \partial_t\upsilon^\varepsilon + U[\omega^\varepsilon]\upsilon_x^\varepsilon &= -\Hilb(\omega^\varepsilon)\upsilon^\varepsilon - \nu_2(-\Delta)^{\beta/2}\upsilon^\varepsilon + \varepsilon\upsilon_{xx}^\varepsilon
    \end{aligned}
    \]
    with $(\omega^\varepsilon, \upsilon^\varepsilon)(\cdot, 0) = (\omega_0, \upsilon_0)$ admits a unique solution in $C([0, T_1]; H^6_{\mathrm{odd}}(\R)^2) \cap L^\infty([0, T_1]; \mathcal{Y}_6)$ for all sufficiently small $\varepsilon > 0$, satisfying $\sup_{t \in [0, T_1]}(\norm{\omega^\varepsilon(t) - \omega(t)}_{H^4} + \norm{\upsilon^\varepsilon(t) - \upsilon(t)}_{H^4}) \to 0$ as $\varepsilon \to 0^+$.
    \item \emph{Classical primitive $\theta$ recovery, maximum principle, and $H^5$ vanishing-viscosity convergence:} Suppose in addition $(\omega_0, \theta_0) \in C_{c,\mathrm{odd}}^\infty(\R) \times C_{c,\mathrm{even}}^\infty(\R)$ with $\theta_{0, x} = \upsilon_0$. Then \eqref{eq:fhl} admits a unique classical solution
    \[
      \theta \in C\bigl([0, T_{\max}); H^7_{\mathrm{even}}(\R)\bigr) \cap C^1\bigl([0, T_{\max}); H^5_{\mathrm{even}}(\R)\bigr)
    \]
    on the same interval $[0, T_{\max})$, satisfying $\theta_x = \upsilon$, $\theta(x, t) = -\int_x^\infty \upsilon(s, t)\,ds$ (as an improper integral), and $0 \le \theta(x, t) \le \norm{\theta_0}_{L^\infty(\R)}$ on $\R \times [0, T_{\max})$ whenever $\theta_0 \ge 0$. Moreover, for every $T_1 \in (0, T_{\max})$ and all sufficiently small $\varepsilon > 0$, the regularized equation $\partial_t\theta^\varepsilon + U[\omega^\varepsilon]\theta_x^\varepsilon + \nu_2(-\Delta)^{\beta/2}\theta^\varepsilon = \varepsilon\theta_{xx}^\varepsilon$ with $\theta^\varepsilon(\cdot, 0) = \theta_0$ admits a unique solution $\theta^\varepsilon \in C([0, T_1]; H^7_{\mathrm{even}}(\R))$ with $\theta_x^\varepsilon = \upsilon^\varepsilon$ and $\sup_{t \in [0, T_1]}\norm{\theta^\varepsilon(t) - \theta(t)}_{H^5(\R)} \to 0$ as $\varepsilon \to 0^+$.
  \end{enumerate}
\end{lemma}

\begin{proof}
  \textbf{Step 1: Spatially cut-off parabolic regularization and uniform $H^6$ + weighted $H^5$ bounds.}
  Fix an even cutoff $\psi_{R_a}(x) := \psi(x/R_a)$ ($R_a \ge 1$, $\psi \in C_c^\infty([-2, 2])$, $\psi \equiv 1$ on $[-1, 1]$). For $R_a \ge 1$ and $\varepsilon \in (0, 1]$, consider
  \begin{equation}\label{eq:reg_hl}
  \begin{cases}
    \partial_t\omega + \psi_{R_a} U[\omega]\omega_x = \upsilon - \nu_1(-\Delta)^{\alpha/2}\omega + \varepsilon\omega_{xx}, \\
    \partial_t\upsilon + \psi_{R_a} U[\omega]\upsilon_x = -\Hilb(\omega)\upsilon - \nu_2(-\Delta)^{\beta/2}\upsilon + \varepsilon\upsilon_{xx}.
  \end{cases}
  \end{equation}
  For fixed $R_a, \varepsilon > 0$, $\psi_{R_a} U[\omega]$ maps $H^6_{\mathrm{odd}}(\R)$ smoothly into $H^6_{\mathrm{odd}}(\R)$, so the analytic parabolic semigroup yields by Picard iteration a unique maximal smooth odd solution $(\omega^{R_a, \varepsilon}, \upsilon^{R_a, \varepsilon}) \in C([0, T_{\max}^{R_a, \varepsilon}); H^6_{\mathrm{odd}}(\R)^2) \cap C^\infty((0, T_{\max}^{R_a, \varepsilon}); H^\infty_{\mathrm{odd}}(\R)^2)$.

  Testing $\partial_x^k$\eqref{eq:reg_hl} ($k \in \{0, 6\}$) against $(\partial_x^k\omega, \partial_x^k\upsilon)$, the dissipation terms are nonnegative, $\ip{\partial_x^k\upsilon}{\partial_x^k\omega}_{L^2} \le \frac{1}{2}(\norm{\partial_x^k\omega}_{L^2}^2 + \norm{\partial_x^k\upsilon}_{L^2}^2)$, and integrating the top transport terms by parts uses $|\psi_{R_a}' U[\omega]| \lesssim R_a^{-1/2}\norm{\omega}_{L^2}$ uniformly in $R_a \ge 1$. For the lower-order transport Leibniz terms $\partial_x^j(\psi_{R_a} U[\omega])\partial_x^{7-j} h$ ($1 \le j \le 6$, $h \in \{\omega, \upsilon\}$), expand
  \[
    \partial_x^j(\psi_{R_a} U[\omega])
    = (\partial_x^j\psi_{R_a}) U[\omega]
      + \sum_{r=0}^{j-1}\binom{j}{r}(\partial_x^r\psi_{R_a})\,\partial_x^{j-1-r}\Hilb(\omega).
  \]
  The pure cutoff-on-$U$ subterm obeys $|\partial_x^j\psi_{R_a}(x) U[\omega](x)| \lesssim R_a^{1/2 - j}\norm{\omega}_{L^2} \le R_a^{-1/2}\norm{\omega}_{L^2}$, giving $\lesssim R_a^{-1/2}\norm{\omega}_{L^2}\norm{h}_{H^6}$. For each Hilbert subterm $(\partial_x^r\psi_{R_a})\,\partial_x^a\Hilb(\omega)\,\partial_x^b(h_x)$ with $a := j - 1 - r \ge 0$, $b := 6 - j \ge 0$, and $m_0 := a + b = 5 - r \le 5$, $|\partial_x^r\psi_{R_a}| \lesssim R_a^{-r} \le 1$; when $a = 0$ or $b = 0$ we place the zero-derivative factor in $L^\infty$ and the other in $L^2$, while for $a, b \ge 1$ H\"older's inequality with $(2m_0/a, 2m_0/b)$ (specifically $(10/a, 10/b)$ at $r = 0$) and 1D Gagliardo--Nirenberg interpolation give
  \begin{align*}
    \norm{\partial_x^a\Hilb(\omega)\,\partial_x^b(h_x)}_{L^2}
    &\le \norm{\partial_x^a\Hilb(\omega)}_{L^{2m_0/a}}\norm{\partial_x^b(h_x)}_{L^{2m_0/b}} \\
    &\lesssim \norm{\Hilb(\omega)}_{L^\infty}^{1 - a/m_0}\norm{\omega}_{H^6}^{a/m_0}\norm{h_x}_{L^\infty}^{1 - b/m_0}\norm{h}_{H^6}^{b/m_0} \\
    &\le \bigl(\norm{\Hilb(\omega)}_{L^\infty} + \norm{h_x}_{L^\infty}\bigr)\bigl(\norm{\omega}_{H^6} + \norm{h}_{H^6}\bigr),
  \end{align*}
  using $L^2$-isometry of $\Hilb$ and Young's inequality. Likewise, for the stretching terms $\partial_x^j\Hilb(\omega)\,\partial_x^{6-j}\upsilon$ ($1 \le j \le 5$), H\"older's inequality with $(12/j, 12/(6-j))$ and 1D Gagliardo--Nirenberg interpolation yield
  \[
    \norm{\partial_x^j\Hilb(\omega)\,\partial_x^{6-j}\upsilon}_{L^2}
    \lesssim \norm{\Hilb(\omega)}_{L^\infty}^{1 - j/6}\norm{\omega}_{H^6}^{j/6}\norm{\upsilon}_{L^\infty}^{j/6}\norm{\upsilon}_{H^6}^{1 - j/6}
    \le \bigl(\norm{\Hilb(\omega)}_{L^\infty} + \norm{\upsilon}_{L^\infty}\bigr)\bigl(\norm{\omega}_{H^6} + \norm{\upsilon}_{H^6}\bigr)
  \]
  (with the endpoints $j \in \{0, 6\}$ immediate by $L^\infty \times L^2$). Collecting all terms gives, uniformly in $R_a \ge 1$ and $\varepsilon \in (0, 1]$,
  \begin{equation}\label{eq:H6_apriori_hl}
  \begin{aligned}
    &\frac{1}{2}\frac{d}{dt}\bigl(\norm{\omega}_{H^6}^2 + \norm{\upsilon}_{H^6}^2\bigr)
     + \nu_1\norm{(-\Delta)^{\alpha/4}\omega}_{H^6}^2 + \nu_2\norm{(-\Delta)^{\beta/4}\upsilon}_{H^6}^2
     + \varepsilon\bigl(\norm{\omega_x}_{H^6}^2 + \norm{\upsilon_x}_{H^6}^2\bigr) \\
    &\quad \le C_*\Bigl(1 + \norm{\Hilb(\omega)}_{L^\infty} + \norm{\omega_x}_{L^\infty} + \norm{\upsilon}_{L^\infty} + \norm{\upsilon_x}_{L^\infty} + R_a^{-1/2}\norm{\omega}_{L^2}\Bigr)\bigl(\norm{\omega}_{H^6}^2 + \norm{\upsilon}_{H^6}^2\bigr),
  \end{aligned}
  \end{equation}
  where the $R_a^{-1/2}\norm{\omega}_{L^2}$ term vanishes when $R_a = \infty$. In particular, there is a uniform existence time $T_0 > 0$ (depending only on $\norm{\omega_0}_{H^6} + \norm{\upsilon_0}_{H^6}$) on which $\sup_{[0, T_0]}(\norm{\omega^{R_a, \varepsilon}}_{H^6} + \norm{\upsilon^{R_a, \varepsilon}}_{H^6}) \le 2(\norm{\omega_0}_{H^6} + \norm{\upsilon_0}_{H^6})$.

  On any interval $[0, T_1]$ where $H_6 := \sup_{[0, T_1]}(\norm{\omega}_{H^6} + \norm{\upsilon}_{H^6}) < \infty$ uniformly in $(R_a, \varepsilon)$, we propagate weighted $H^5$ norms using $w_{p, M}(x) = \bigl(\frac{1+x^2}{1+M^{-2}x^2}\bigr)^p$ ($M \ge 1$, $\tilde{\rho} \equiv 1$):
  \begin{itemize}
    \item \emph{Step A ($p = \frac{1}{4}$):} For $m \in \{0, \dots, 5\}$, test $\partial_x^m$\eqref{eq:reg_hl} against $w_{1/4, M}(\partial_x^m\omega, \partial_x^m\upsilon)$. Both fractional and $\varepsilon\partial_{xx}$ dissipation forms are bounded below by
    \[
      -C(\nu_1 + \nu_2 + 1)\norm{w_{1/4, M}^{1/2}\partial_x^m(\omega, \upsilon)}_{L^2}^2
    \]
    uniformly in $M \ge 1, \varepsilon \in (0, 1]$ by Lemma~\ref{lem:frac_comm}(1) (at $p = \frac{1}{4}$). Transport terms give at most $C H_6 \sum_{r=0}^m \norm{w_{1/4, M}^{1/2}\partial_x^r(\omega, \upsilon)}_{L^2}^2$ (using $|U[\omega] w_{p, M}'/w_{p, M}| \lesssim \norm{\omega}_{L^2}$), and stretching terms $\partial_x^j\Hilb(\omega)\partial_x^{m-j}\upsilon$ use Lemma~\ref{lem:A2_unif} at $p = \frac{1}{4}$ when $j = m$ and $H^1 \hookrightarrow L^\infty$ when $j < m$. Linear Gr\"onwall and $M \to \infty$ yield
    \[
      \sup_{t \in [0, T_1]}\sum_{m=0}^5\norm{\langle x\rangle^{1/4}\partial_x^m(\omega, \upsilon)}_{L^2} \le C_A,
      \qquad
      \sup_{t \in [0, T_1]}\norm{\langle x\rangle^{1/4}\upsilon}_{L^\infty} \le C_A'.
    \]
    \item \emph{Step B ($p = \frac{1}{2}$):} Repeat with $w_{1/2, M}$ (using Lemma~\ref{lem:frac_comm}(1) at $p = \frac{1}{2} < \frac{1+r}{2}$ for all $r > 0$). In the coupled top stretching term $-\int w_{1/2, M}\upsilon\Hilb(\partial_x^m\omega)\partial_x^m\upsilon\,dx$, factor $w_{1/2, M} = w_{1/4, M}^{1/2}\cdot w_{1/4, M}^{1/2}\cdot w_{1/2, M}^{1/2}$ and apply Lemma~\ref{lem:A2_unif} at $p = \frac{1}{4}$:
    \[
      \left|\int_{\R} w_{1/2, M}\upsilon\Hilb(\partial_x^m\omega)\partial_x^m\upsilon\,dx\right|
      \le C_{A_2(\frac{1}{4})}\norm{\langle x\rangle^{1/4}\upsilon}_{L^\infty}\norm{\langle x\rangle^{1/4}\partial_x^m\omega}_{L^2}\norm{w_{1/2, M}^{1/2}\partial_x^m\upsilon}_{L^2}.
    \]
    In every lower-order stretching or transport term for $m \le 5$, the $\Hilb(\omega)$-factor carries at most $4$ derivatives and is therefore bounded in $L^\infty$ by $H_6$ (avoiding any weighted $L^2(w_{1/2, M})$ bound on $\Hilb$). By Step~A, the prefactor above is uniformly bounded in $t \in [0, T_1], M, R_a, \varepsilon$. Linear Gr\"onwall and $M \to \infty$ yield
    \begin{equation}\label{eq:Y6_unif_hl}
      \sup_{t \in [0, T_1]} \sum_{m=0}^5\Bigl(\norm{\langle x\rangle^{1/2}\partial_x^m\omega^{R_a, \varepsilon}(t)}_{L^2} + \norm{\langle x\rangle^{1/2}\partial_x^m\upsilon^{R_a, \varepsilon}(t)}_{L^2}\Bigr) \le C_B < \infty
    \end{equation}
    uniformly in $R_a \ge 1$ and $\varepsilon \in (0, 1]$ (which by 1D weighted Sobolev embedding also gives $\sup_{[0, T_1]}\sum_{a=0}^4\norm{\langle x\rangle^{1/2}\partial_x^a(\omega^{R_a, \varepsilon}, \upsilon^{R_a, \varepsilon})}_{L^\infty} \lesssim C_B$). Letting $\alpha_{\min}$ denote the minimum over active dissipation orders ($\min(\alpha, \beta)$ if $\nu_1, \nu_2 > 0$; $\alpha$ if $\nu_1 > 0, \nu_2 = 0$; $\beta$ if $\nu_1 = 0, \nu_2 > 0$; $\frac{1}{2}$ if $\nu_1 = \nu_2 = 0$), when $(\omega_0, \upsilon_0) \in C_{c,\mathrm{odd}}^\infty(\R)^2$ the identical two-step argument with $p_A = \frac{1}{4} + \frac{\delta_{\mathrm{w}}}{2}$ and $p_B = \frac{1}{2} + \delta_{\mathrm{w}}$, $\delta_{\mathrm{w}} := \frac{1}{4}\min(\alpha_{\min}, 1)$, propagates $\sum_{m=0}^5\norm{\langle x\rangle^{1/2 + \delta_{\mathrm{w}}}\partial_x^m(\omega, \upsilon)}_{L^2} \le C_B'$ uniformly in $R_a, \varepsilon$, since $p_A \le \frac{3}{8} < \frac{1}{2}$ and $p_B < \frac{1 + \alpha_{\min}}{2}$.
  \end{itemize}

  \textbf{Step 2: $H^4$ difference inequality, limits $R_a \to \infty, \varepsilon \to 0^+$, and weighted Bona--Smith.}
  Suppose $(\widetilde{\omega}, \widetilde{\upsilon})$ and $(\omega, \upsilon)$ solve \eqref{eq:reg_hl} on $[0, T_{\mathrm{boot}}]$ with parameters $(\widetilde{R}_a, \widetilde{\varepsilon})$ and $(R_a, \varepsilon)$ (allowing $R_a = \infty$, $\varepsilon = 0$), with $\sup_{[0, T_{\mathrm{boot}}]}(\norm{\widetilde{\omega}, \widetilde{\upsilon}}_{H^6} + \norm{\omega, \upsilon}_{H^6}) \le 2 B_6$ and $\sup_{[0, T_{\mathrm{boot}}]}\sum_{m=1}^5\norm{\langle x\rangle^{1/2}\partial_x^m(\omega, \upsilon)}_{L^2} \le B_w$ (weighted bound required on \emph{only one} solution). Setting $(\delta\omega, \delta\upsilon) := (\widetilde{\omega} - \omega, \widetilde{\upsilon} - \upsilon)$ and $R_{\min} := \min(\widetilde{R}_a, R_a)$, testing $\partial_x^k$ ($0 \le k \le 4$) of the difference system against $(\partial_x^k\delta\omega, \partial_x^k\delta\upsilon)$ (using $\norm{\psi_{\widetilde{R}_a} U[\delta\omega]\partial_x^{k+1}(\omega, \upsilon)}_{L^2} \le B_w\norm{\delta\omega}_{L^2}$ and supporting the cutoff-mismatch remainder on $\{|x| \ge R_{\min}\}$) gives
  \begin{equation}\label{eq:H4_diff_hl}
  \begin{aligned}
    \frac{d}{dt}\bigl(\norm{\delta\omega}_{H^4}^2 + \norm{\delta\upsilon}_{H^4}^2\bigr)
    &\le 2 \Gamma_1(B_6, B_w)\bigl(\norm{\delta\omega}_{H^4}^2 + \norm{\delta\upsilon}_{H^4}^2\bigr) \\
    &\quad + C(B_6)\Bigl(|\widetilde{\varepsilon} - \varepsilon| + \sup_{1 \le m \le 5}\norm{\mathbf{1}_{|x| \ge R_{\min}}\langle x\rangle^{1/2}\partial_x^m(\omega, \upsilon)}_{L^2}\Bigr) \\
    &\qquad \times\bigl(\norm{\delta\omega}_{H^4} + \norm{\delta\upsilon}_{H^4}\bigr).
  \end{aligned}
  \end{equation}
  Passing $R_a \to \infty$ at fixed $\varepsilon \in (0, 1]$: the uniform Step~B bound \eqref{eq:Y6_unif_hl} implies \emph{unweighted} $H^5$-tail tightness $\sup_{R_a, t}\int_{|x| \ge R_{\mathrm{tail}}}|\partial_x^m(\omega^{R_a, \varepsilon}, \upsilon^{R_a, \varepsilon})|^2\,dx \le R_{\mathrm{tail}}^{-1} C_B^2 \to 0$ as $R_{\mathrm{tail}} \to \infty$ ($0 \le m \le 5$), which combines with the uniform local $H^4$ time-derivative bound from \eqref{eq:reg_hl} (interpolated against $H^6$) and Arzel\`a--Ascoli in $H^5_{\mathrm{loc}}$ to yield strong convergence in $C([0, T_0]; H^4_{\mathrm{odd}}(\R)^2)$ to a limit $(\omega^\varepsilon, \upsilon^\varepsilon)$, while the weighted $\mathcal{Y}_6$ norm bound \eqref{eq:Y6_unif_hl} passes to $(\omega^\varepsilon, \upsilon^\varepsilon)$ by weak-$*$ lower semicontinuity (without claiming strong convergence in the weighted norm itself). Uniqueness follows from \eqref{eq:H4_diff_hl} at $R_a = \widetilde{R}_a = \infty$; passing $\varepsilon \to 0^+$ via \eqref{eq:H4_diff_hl} then yields the unique un-cutoff solution $(\omega, \upsilon) \in L^\infty([0, T_0]; \mathcal{Y}_6) \cap C([0, T_0]; H^4_{\mathrm{odd}}(\R)^2)$.

  To upgrade $(\omega, \upsilon)$ to $C([0, T_0]; H^6_{\mathrm{odd}}(\R)^2)$ and pass the un-cutoff integral form of \eqref{eq:H6_apriori_hl}, we perform a weighted Bona--Smith regularization \cite{BonaSmith1975} directly in $\mathcal{Y}_6$. Fix an even $\phi \in C_c^\infty(\R)$ with $\phi \equiv 1$ on $[-1, 1]$ and, for $\varrho \in (0, 1]$, define $\widehat{(\omega_0^\varrho, \upsilon_0^\varrho)}(\xi) := \phi(\varrho\xi)\widehat{(\omega_0, \upsilon_0)}(\xi)$, i.e., $(\omega_0^\varrho, \upsilon_0^\varrho) = \phi_\varrho^\vee * (\omega_0, \upsilon_0)$ where
  \[
    \phi_\varrho^\vee(z) := \frac{1}{2\pi}\int_{\R} e^{iz\xi}\phi(\varrho\xi)\,d\xi = \varrho^{-1}\phi_1^\vee(z/\varrho) \in \mathcal{S}(\R).
  \]
  Then $\norm{(\omega_0^\varrho, \upsilon_0^\varrho)}_{H^{6+r}} \lesssim_r \varrho^{-r}$ ($r \ge 0$). For any $m \ge 6$ and $h \in \{\omega_0, \upsilon_0\}$, write $\partial_x^m(\phi_\varrho^\vee * h) = K_{\varrho, m} * (\partial_x^5 h)$ with kernel
  \[
    K_{\varrho, m}(z) := \partial_z^{m-5}\phi_\varrho^\vee(z) = \varrho^{4 - m}(\partial_z^{m-5}\phi_1^\vee)(z/\varrho),
  \]
  which satisfies $\norm{K_{\varrho, m}}_{L^1} = \varrho^{5 - m}\norm{\partial^{m-5}\phi_1^\vee}_{L^1}$ and
  \[
    \norm{|z|^{1/2} K_{\varrho, m}}_{L^1} = \varrho^{11/2 - m}\norm{|z|^{1/2}\partial^{m-5}\phi_1^\vee}_{L^1} \lesssim_m \varrho^{5 - m}
    \qquad (\varrho \in (0, 1]).
  \]
  Using the subadditive inequality $\langle x\rangle^{1/2} \le \langle x - z\rangle^{1/2} + |z|^{1/2}$ and Young's convolution inequality yields
  \begin{align*}
    \norm{\langle x\rangle^{1/2}\partial_x^m(\phi_\varrho^\vee * h)}_{L^2}
    &\le \norm{K_{\varrho, m}}_{L^1}\norm{\langle x\rangle^{1/2}\partial_x^5 h}_{L^2}
       + \norm{|z|^{1/2} K_{\varrho, m}}_{L^1}\norm{\partial_x^5 h}_{L^2} \\
    &\lesssim_m \varrho^{5 - m}\norm{\langle x\rangle^{1/2}\partial_x^5 h}_{L^2}
  \end{align*}
  for every $m \ge 6$ (in particular $\lesssim \varrho^{-2}$ at $m = 7$). Moreover, for $0 < \varrho_2 \le \varrho_1 \le 1$, dominated convergence on the Fourier side gives $\norm{(\omega_0^{\varrho_1} - \omega_0^{\varrho_2}, \upsilon_0^{\varrho_1} - \upsilon_0^{\varrho_2})}_{L^2} = o(\varrho_1^6)$ and $\norm{(\omega_0^{\varrho_1} - \omega_0^{\varrho_2}, \upsilon_0^{\varrho_1} - \upsilon_0^{\varrho_2})}_{H^6} \to 0$ as $\varrho_1 \to 0^+$.

  \emph{High-order tame and weighted propagation:} Let $(\omega^{\varrho, R_a, \varepsilon}, \upsilon^{\varrho, R_a, \varepsilon})$ solve \eqref{eq:reg_hl} with data $(\omega_0^\varrho, \upsilon_0^\varrho)$ on the uniform interval $[0, T_0]$ where the $H^6$ and Step~A/B weighted $H^5$ norms are bounded uniformly in $(\varrho, R_a, \varepsilon)$ by $H_6$ and $C_B$ (so in particular $\sup_{[0, T_0]}\sum_{a=0}^4\norm{w_{1/2, M}^{1/2}\partial_x^a(\omega, \upsilon)}_{L^\infty} \lesssim C_B$ uniformly in $M \ge 1$). Testing $\partial_x^k$\eqref{eq:reg_hl} ($k \in \{7, 8, 9\}$) against $\partial_x^k(\omega, \upsilon)$, the $j = 0$ top transport term $\psi_{R_a} U[\omega]\partial_x^{k+1} h$ ($h \in \{\omega, \upsilon\}$) is handled by integration by parts (contributing at most $C\norm{\omega}_{H^2}\norm{h}_{H^k}^2$), while the differentiated transport terms ($1 \le j \le k$) and all stretching terms ($0 \le j \le k$) obey standard Gagliardo--Nirenberg tame product bounds
  \begin{align*}
    \norm{\partial_x^j(\psi_{R_a} U[\omega])\partial_x^{k+1-j} h}_{L^2} &\lesssim \norm{(\omega, \upsilon)}_{H^2}\norm{(\omega, \upsilon)}_{H^k} && (1 \le j \le k), \\
    \norm{\partial_x^j\Hilb(\omega)\partial_x^{k-j}\upsilon}_{L^2} &\lesssim \norm{(\omega, \upsilon)}_{H^2}\norm{(\omega, \upsilon)}_{H^k} && (0 \le j \le k),
  \end{align*}
  which yields by linear Gr\"onwall that $\sup_{[0, T_0]}\norm{(\omega^{\varrho, R_a, \varepsilon}, \upsilon^{\varrho, R_a, \varepsilon})}_{H^k} \lesssim_k \varrho^{6 - k}$ uniformly in $(R_a, \varepsilon)$ for $k \in \{7, 8, 9\}$. Inductively on $m = 6, 7$, we next test $\partial_x^m$\eqref{eq:reg_hl} against $w_{1/2, M}\partial_x^m(\omega, \upsilon)$ directly at $p = \frac{1}{2}$ without ever invoking $L^2(w_{1/2, M})$-boundedness of $\Hilb$:
  \begin{itemize}
    \item \emph{Dissipation, linear coupling, and top transport:} By Lemma~\ref{lem:frac_comm}(1) at $p = \frac{1}{2} < \frac{1 + r}{2}$, dissipation is bounded below by $-C\norm{w_{1/2, M}^{1/2}\partial_x^m(\omega, \upsilon)}_{L^2}^2$, linear coupling $\partial_x^m\upsilon$ contributes at most $\norm{w_{1/2, M}^{1/2}\partial_x^m(\omega, \upsilon)}_{L^2}^2$, and top transport $\psi_{R_a} U[\omega]\partial_x^{m+1} h$ integrates by parts with rate $C H_6$.
    \item \emph{Stretching terms $\partial_x^j\Hilb(\omega)\,\partial_x^{m-j}\upsilon$ ($0 \le j \le m$):} When $0 \le j \le 4$, unweighted Sobolev embedding gives $\norm{\partial_x^j\Hilb(\omega)}_{L^\infty} \lesssim \norm{\omega}_{H^5} \le H_6$, while $\norm{w_{1/2, M}^{1/2}\partial_x^{m-j}\upsilon}_{L^2}$ is either the Gr\"onwall energy ($j = 0$) or controlled inductively by $\lesssim \varrho^{\min(0, 5-(m-j))} \le \varrho^{5 - m}$ ($1 \le j \le 4$). When $5 \le j \le m$ (covering $(m, j) = (6, 5), (6, 6), (7, 5), (7, 6), (7, 7)$), the accompanying factor has order $a := m - j \in \{0, 1, 2\} \le 4$; placing $w_{1/2, M}^{1/2}$ on $\partial_x^a\upsilon$ and using unweighted $L^2$-isometry of $\Hilb$ yields
    \[
      \norm{w_{1/2, M}^{1/2}\Hilb(\partial_x^j\omega)\,\partial_x^a\upsilon}_{L^2}
      \le \norm{w_{1/2, M}^{1/2}\partial_x^a\upsilon}_{L^\infty}\norm{\Hilb(\partial_x^j\omega)}_{L^2}
      \lesssim C_B\norm{\omega}_{H^j}
      \lesssim C_B\varrho^{\min(0, 6 - j)} \le C_B\varrho^{5 - m}.
    \]
    \item \emph{Lower-order transport terms $\partial_x^j(\psi_{R_a} U[\omega])\partial_x^{m+1-j} h$ ($1 \le j \le m$, $h \in \{\omega, \upsilon\}$):} Expanding $\partial_x^j(\psi_{R_a} U[\omega]) = (\partial_x^j\psi_{R_a}) U[\omega] + \sum_{r=0}^{j-1}\binom{j}{r}(\partial_x^r\psi_{R_a})\Hilb(\partial_x^b\omega)$ with $b := j - 1 - r \in \{0, \dots, m - 1\}$ and $a := m + 1 - j \in \{1, \dots, m\}$:
    \begin{itemize}
      \item the pure cutoff term obeys $|\partial_x^j\psi_{R_a} U[\omega]| \lesssim R_a^{1/2 - j}\norm{\omega}_{L^2} \le H_6$, multiplying the weighted norm $\norm{w_{1/2, M}^{1/2}\partial_x^a h}_{L^2}$, which is absorbed into Gr\"onwall at $j = 1$ and bounded inductively by $O(\varrho^{5 - (m-1)}) \le O(\varrho^{5 - m})$ for $j \ge 2$;
      \item for Hilbert subterms with $0 \le b \le 4$, the factor $|\partial_x^r\psi_{R_a}|\norm{\Hilb(\partial_x^b\omega)}_{L^\infty} \lesssim H_6$ multiplies $\norm{w_{1/2, M}^{1/2}\partial_x^a h}_{L^2}$, which is absorbed into Gr\"onwall at $j = 1$ and bounded inductively by $O(\varrho^{5 - m})$ for $j \ge 2$;
      \item for Hilbert subterms with $5 \le b \le m - 1$, the only index tuples $(m, j, r, b, a)$ are $(6, 6, 0, 5, 1)$, $(7, 6, 0, 5, 2)$, $(7, 7, 1, 5, 1)$, and $(7, 7, 0, 6, 1)$; in every case $j = b + 1 + r \ge 6$, hence $a = m + 1 - j \le m - 5 \le 2 \le 4$ and $b \le 6$. Placing $w_{1/2, M}^{1/2}$ on $\partial_x^a h$ and using unweighted $L^2$-isometry of $\Hilb$ gives
      \begin{align*}
        \norm{w_{1/2, M}^{1/2}(\partial_x^r\psi_{R_a})\Hilb(\partial_x^b\omega)\,\partial_x^a h}_{L^2}
        &\lesssim \norm{w_{1/2, M}^{1/2}\partial_x^a h}_{L^\infty}\norm{\Hilb(\partial_x^b\omega)}_{L^2} \\
        &\lesssim C_B\norm{\omega}_{H^b} \le C_B H_6 \le C_B H_6\varrho^{5 - m}.
      \end{align*}
    \end{itemize}
  \end{itemize}
  Linear Gr\"onwall and $M \to \infty$ therefore preserve the $\varrho^{5 - m}$ scaling uniformly in $(R_a, \varepsilon)$:
  \[
    \sup_{t \in [0, T_0]}\norm{\langle x\rangle^{1/2}\partial_x^m(\omega^{\varrho, R_a, \varepsilon}, \upsilon^{\varrho, R_a, \varepsilon})}_{L^2} \lesssim \varrho^{5 - m}
    \qquad (m \in \{6, 7\}).
  \]
  Passing $R_a \to \infty$ (and $\varepsilon \to 0^+$ when considering the un-regularized flow) via strong $H^4$ convergence interpolated against the uniform $H^9$ bound produces smooth un-cutoff solutions $(\omega^\varrho, \upsilon^\varrho) \in C([0, T_0]; H^8_{\mathrm{odd}}(\R)^2)$ obeying (for every $\varepsilon \in [0, 1]$)
  \[
    \sup_{t \in [0, T_0]}\norm{(\omega^\varrho, \upsilon^\varrho)}_{H^7} \lesssim \varrho^{-1},
    \qquad
    \sup_{t \in [0, T_0]}\norm{\langle x\rangle^{1/2}\partial_x^m(\omega^\varrho, \upsilon^\varrho)}_{L^2} \lesssim \varrho^{\min(0, 5 - m)}
    \quad (0 \le m \le 7).
  \]

  \emph{Strong time continuity of $\partial_t(\omega^\varrho, \upsilon^\varrho)$ in $H^6$, closed $L^2$ difference bound, $H^6$ Cauchy property, and integral energy passage:}
  Fix $\varrho \in (0, 1]$. Because $(\omega^\varrho, \upsilon^\varrho) \in C([0, T_0]; H^8_{\mathrm{odd}}(\R)^2)$, the continuous curve $\{\Hilb(\omega^\varrho(\cdot, t)) : t \in [0, T_0]\}$ is compact in $L^2(\R)$, hence has uniformly vanishing tails: for every $\eta > 0$ there exists $L_\eta \ge 1$ such that $\sup_{t \in [0, T_0]}\norm{\mathbf{1}_{|s| \ge L_\eta}\Hilb(\omega^\varrho(\cdot, t))}_{L^2} < \eta$. Splitting $U[\omega^\varrho](x, t) = \int_0^{\operatorname{sgn}(x) L_\eta} \Hilb(\omega^\varrho)\,ds + \int_{\operatorname{sgn}(x) L_\eta}^x \Hilb(\omega^\varrho)\,ds$ for $|x| > L_\eta$ gives
  \[
    \frac{|U[\omega^\varrho](x, t)|}{\langle x\rangle^{1/2}}
    \le \frac{L_\eta^{1/2}}{\langle x\rangle^{1/2}}\sup_{t \in [0, T_0]}\norm{\omega^\varrho(t)}_{L^2} + \eta,
    \qquad\text{whence}\qquad
    \lim_{|x|\to\infty}\sup_{t \in [0, T_0]}\frac{|U[\omega^\varrho](x, t)|}{\langle x\rangle^{1/2}} = 0.
  \]
  Combining this uniform little-$o$ decay with the uniform weighted bound
  \[
    \sup_{t \in [0, T_0]}\norm{\langle x\rangle^{1/2}\partial_x^r(\omega^\varrho, \upsilon^\varrho)(t)}_{L^2} < \infty
    \qquad (1 \le r \le 7)
  \]
  yields uniform $L^2$-tail tightness of $U[\omega^\varrho]\partial_x^r(\omega^\varrho, \upsilon^\varrho)$; together with local strong continuity on every $[-L, L]$ (from $(\omega^\varrho, \upsilon^\varrho) \in C([0, T_0]; H^8(\R)^2)$), this proves $U[\omega^\varrho]\partial_x^r(\omega^\varrho, \upsilon^\varrho) \in C([0, T_0]; L^2(\R)^2)$ for $1 \le r \le 7$, and hence $\partial_t(\omega^\varrho, \upsilon^\varrho) \in C([0, T_0]; H^6_{\mathrm{odd}}(\R)^2)$.

  Now let $0 < \varrho_2 \le \varrho_1 \le 1$ and set $(\delta\omega, \delta\upsilon) := (\omega^{\varrho_1} - \omega^{\varrho_2}, \upsilon^{\varrho_1} - \upsilon^{\varrho_2})$. Testing the un-cutoff difference system directly in $L^2(\R)^2$ (with $R_a = \infty$, same $\varepsilon \in [0, 1]$) gives the self-contained $k = 0$ inequality
  \[
    \frac{1}{2}\frac{d}{dt}\bigl(\norm{\delta\omega}_{L^2}^2 + \norm{\delta\upsilon}_{L^2}^2\bigr)
    \le C(H_6, C_B)\bigl(\norm{\delta\omega}_{L^2}^2 + \norm{\delta\upsilon}_{L^2}^2\bigr),
  \]
  using $\norm{U[\delta\omega]\partial_x(\omega^{\varrho_1}, \upsilon^{\varrho_1})}_{L^2} \le C_B\norm{\delta\omega}_{L^2}$, integration by parts on $U[\omega^{\varrho_2}]\partial_x(\delta\omega, \delta\upsilon)$, and $\norm{\Hilb(\delta\omega)\upsilon^{\varrho_1}}_{L^2} \le H_6\norm{\delta\omega}_{L^2}$. Gr\"onwall yields $\sup_{[0, T_0]}(\norm{\delta\omega}_{L^2} + \norm{\delta\upsilon}_{L^2}) = o(\varrho_1^6)$. Next, since $(\omega^\varrho, \upsilon^\varrho)$ belongs to $C([0, T_0]; H^8_{\mathrm{odd}}(\R)^2) \cap C^1([0, T_0]; H^6_{\mathrm{odd}}(\R)^2)$, testing $\partial_x^6$ of the difference system against $\partial_x^6(\delta\omega, \delta\upsilon)$ (justified via a smooth spatial cutoff $\psi_L \to 1$ as in Proposition~\ref{prop:energies}) bounds every lower-order term by $C(H_6)(\norm{\delta\omega}_{H^6}^2 + \norm{\delta\upsilon}_{H^6}^2)$, leaving the three top-derivative terms on $(\omega^{\varrho_1}, \upsilon^{\varrho_1})$ (including both the stretching term $\Hilb(\delta\omega)\partial_x^6\upsilon^{\varrho_1}$ and the transport term $6\Hilb(\delta\omega)\partial_x^6(\omega^{\varrho_1}, \upsilon^{\varrho_1})$):
  \begin{align*}
    \norm{U[\delta\omega]\partial_x^7(\omega^{\varrho_1}, \upsilon^{\varrho_1})}_{L^2}
      &\le \norm{\delta\omega}_{L^2}\norm{\langle x\rangle^{1/2}\partial_x^7(\omega^{\varrho_1}, \upsilon^{\varrho_1})}_{L^2}
      \lesssim o(\varrho_1^6)\cdot\varrho_1^{-2} = o(\varrho_1^4), \\
    \norm{\Hilb(\delta\omega)\partial_x^6(\omega^{\varrho_1}, \upsilon^{\varrho_1})}_{L^2}
      &\lesssim \norm{\delta\omega}_{H^1}\norm{(\omega^{\varrho_1}, \upsilon^{\varrho_1})}_{H^6}
      \lesssim o(\varrho_1^5), \\
    \norm{(\partial_x\Hilb(\delta\omega))\partial_x^5(\omega^{\varrho_1}, \upsilon^{\varrho_1})}_{L^2}
      &\lesssim \norm{\delta\omega}_{H^2}\norm{(\omega^{\varrho_1}, \upsilon^{\varrho_1})}_{H^5}
      \lesssim o(\varrho_1^4),
  \end{align*}
  where the second and third lines interpolate $L^2$ ($o(\varrho_1^6)$) against $H^6$ ($O(1)$). Gr\"onwall proves that $\{(\omega^\varrho, \upsilon^\varrho)\}$ is Cauchy in $C([0, T_0]; H^6_{\mathrm{odd}}(\R)^2)$, so its limit satisfies $(\omega, \upsilon) \in C([0, T_0]; H^6_{\mathrm{odd}}(\R)^2)$. Finally, for each fixed $\varrho > 0$, $(\omega^{\varrho, R_a, \varepsilon}, \upsilon^{\varrho, R_a, \varepsilon})$ satisfies the integral form of \eqref{eq:H6_apriori_hl} on every $[t_1, t_2] \subset [0, T_0]$; passing $R_a \to \infty$ (and $\varepsilon \to 0^+$) using strong $C([0, T_0]; H^6)$ convergence for fixed $\varrho > 0$ (interpolated from $H^4$ convergence and the uniform $H^8$ bound) eliminates the $R_a^{-1/2}\norm{\omega}_{L^2}$ term and retains the nonnegative dissipation integrals by weak lower semicontinuity (Fatou). Passing $\varrho \to 0^+$ via strong $C([0, T_0]; H^6)$ convergence transfers the exact un-cutoff integral form of \eqref{eq:H6_apriori_hl} to $(\omega, \upsilon)$, yielding the continuation criterion \eqref{eq:cont_crit} and completing Part~(1).

  For Parts~(2) and~(3), fix $T_1 \in (0, T_{\max})$, set
  \begin{align*}
    I_{\mathrm{ref}} &:= \int_0^{T_1}\Bigl(1 + \norm{\Hilb(\omega)}_{L^\infty} + \norm{\omega_x}_{L^\infty} + \norm{\upsilon}_{L^\infty} + \norm{\upsilon_x}_{L^\infty}\Bigr)\,ds < \infty, \\
    B_6 &:= 2\bigl(\norm{\omega_0}_{H^6} + \norm{\upsilon_0}_{H^6} + 1\bigr) e^{C_* I_{\mathrm{ref}} + 1}, \\
    B_w &:= \sup_{t \in [0, T_1]}\sum_{m=1}^5\Bigl(\norm{\langle x\rangle^{1/2}\partial_x^m\omega(t)}_{L^2} + \norm{\langle x\rangle^{1/2}\partial_x^m\upsilon(t)}_{L^2}\Bigr) < \infty.
  \end{align*}
  By the un-cutoff integral form of \eqref{eq:H6_apriori_hl}, the reference solution satisfies $\sup_{[0, T_1]}(\norm{\omega}_{H^6} + \norm{\upsilon}_{H^6}) \le \sqrt{2}(\norm{\omega_0}_{H^6} + \norm{\upsilon_0}_{H^6}) e^{C_* I_{\mathrm{ref}}} < B_6$. Consider any perturbed or $\varepsilon\partial_{xx}$-regularized solution $(\widetilde{\omega}, \widetilde{\upsilon})$ (with $\varepsilon = 0$ in Part~(2), and $(\widetilde{\omega}_0, \widetilde{\upsilon}_0) = (\omega_0, \upsilon_0)$ in Part~(3)) obeying $\norm{\widetilde{\omega}_0 - \omega_0}_{H^6} + \norm{\widetilde{\upsilon}_0 - \upsilon_0}_{H^6} \le \eta_6 \le 1$ and $\varepsilon \in [0, \varepsilon_1]$, and write $D_4(t) := (\norm{\widetilde{\omega}(t) - \omega(t)}_{H^4}^2 + \norm{\widetilde{\upsilon}(t) - \upsilon(t)}_{H^4}^2)^{1/2}$. On any interval $[0, T_*] \subset [0, \min(\widetilde{T}_{\max}, T_1))$ where the bootstrap bound $\norm{\widetilde{\omega}(t)}_{H^6} + \norm{\widetilde{\upsilon}(t)}_{H^6} \le B_6$ holds, \eqref{eq:H4_diff_hl} (at $R_a = \widetilde{R}_a = \infty$, with $\Gamma_1 := \Gamma_1(B_6, B_w)$ and $C_d := C(B_6)$) yields by Gr\"onwall
  \[
    D_4(t) \le e^{\Gamma_1 T_1}\bigl(D_4(0) + C_d T_1\varepsilon\bigr)
    \qquad (\forall\, t \in [0, T_*]).
  \]
  By 1D Sobolev embedding $H^4(\R) \hookrightarrow W^{1, \infty}(\R)$ and $L^2$-isometry of $\Hilb$, the $W^{1,\infty} + \Hilb$ integrand for $(\widetilde{\omega}, \widetilde{\upsilon})$ exceeds the reference integrand by at most $C_{\mathrm{S}} D_4(s)$ for a universal constant $C_{\mathrm{S}} \ge 1$. Choosing $\eta_6 \in (0, 1]$ and $\varepsilon_1 > 0$ small enough that $C_* C_{\mathrm{S}} T_1 e^{\Gamma_1 T_1}(\eta_6 + C_d T_1\varepsilon_1) \le \frac{1}{2}$, the un-cutoff integral form of \eqref{eq:H6_apriori_hl} bounds the perturbed exponential factor by $e^{C_* I_{\mathrm{ref}} + 1/2}$ and yields
  \[
    \norm{\widetilde{\omega}(t)}_{H^6} + \norm{\widetilde{\upsilon}(t)}_{H^6}
    \le \sqrt{2}\bigl(\norm{\widetilde{\omega}_0}_{H^6} + \norm{\widetilde{\upsilon}_0}_{H^6}\bigr) e^{C_* I_{\mathrm{ref}} + 1/2}
    \le \sqrt{2}\,e^{-1/2}\cdot\frac{B_6}{2}
    < \frac{B_6}{2}
  \]
  for all $t \in [0, T_*]$ (since $\sqrt{2}\,e^{-1/2} < 1$). By continuity of $t \mapsto \norm{\widetilde{\omega}(t)}_{H^6} + \norm{\widetilde{\upsilon}(t)}_{H^6}$ on $[0, \widetilde{T}_{\max})$, this bootstrap remains valid on the entire half-open interval $[0, \min(\widetilde{T}_{\max}, T_1))$. If $\widetilde{T}_{\max} \le T_1$, then $\sup_{[0, \widetilde{T}_{\max})}(\norm{\widetilde{\omega}}_{H^6} + \norm{\widetilde{\upsilon}}_{H^6}) \le \frac{1}{2} B_6 < \infty$, contradicting the continuation criterion \eqref{eq:cont_crit}; hence $\widetilde{T}_{\max} > T_1$, $\sup_{[0, T_1]}(\norm{\widetilde{\omega}}_{H^6} + \norm{\widetilde{\upsilon}}_{H^6}) \le B_6$, and the $D_4$ Gr\"onwall bound holds on $[0, T_1]$, closing both Parts~(2) and~(3).

  \textbf{Step 3: Exact fractional-heat Duhamel recovery of $\theta$, maximum principle, and $H^5$ vanishing viscosity.}
  Suppose $(\omega_0, \theta_0) \in C_{c,\mathrm{odd}}^\infty(\R) \times C_{c,\mathrm{even}}^\infty(\R)$ with $\theta_{0, x} = \upsilon_0$. By Step~1 (the $\delta_{\mathrm{w}}$-primed Step~B bound) and $(\omega, \upsilon) \in C([0, T_{\max}); H^6_{\mathrm{odd}}(\R)^2)$, we have genuine weighted tail tightness $\sup_{[0, T_1]}\sum_{m=0}^5\norm{\langle x\rangle^{1/2 + \delta_{\mathrm{w}}}\partial_x^m\upsilon}_{L^2} < \infty$ on every $[0, T_1] \subset [0, T_{\max})$, whence $\upsilon \in C([0, T_{\max}); H^5(\langle x\rangle^1))$ and therefore $u\upsilon \in C([0, T_{\max}); H^5_{\mathrm{even}}(\R))$ (since $|u| \le |x|^{1/2}\norm{\omega}_{L^2}$ and $\partial_x^k(u\upsilon) = u\partial_x^k\upsilon + \sum_{j=1}^k\binom{k}{j}(\partial_x^{j-1}\Hilb(\omega))(\partial_x^{k-j}\upsilon)$). Define the even scalar field via the exact fractional-heat Duhamel formula in $H^5_{\mathrm{even}}(\R)$:
  \begin{equation}\label{eq:theta_duhamel}
    \theta(\cdot, t) := e^{-t\nu_2(-\Delta)^{\beta/2}}\theta_0 - \int_0^t e^{-(t - s)\nu_2(-\Delta)^{\beta/2}}\bigl(u(\cdot, s)\upsilon(\cdot, s)\bigr)\,ds
    \in C\bigl([0, T_{\max}); H^5_{\mathrm{even}}(\R)\bigr).
  \end{equation}
  Differentiating \eqref{eq:theta_duhamel} in $x$ matches the unique $L^2$-mild solution of $\partial_t\upsilon + \nu_2(-\Delta)^{\beta/2}\upsilon = -\partial_x(u\upsilon)$ with $\upsilon(\cdot, 0) = \upsilon_0$, forcing $\theta_x = \upsilon$ in $C([0, T_{\max}); H^6_{\mathrm{odd}}(\R))$. Hence $\theta \in C([0, T_{\max}); H^7_{\mathrm{even}}(\R))$, which implies $\nu_2(-\Delta)^{\beta/2}\theta \in C([0, T_{\max}); H^5_{\mathrm{even}}(\R))$. Differentiating \eqref{eq:theta_duhamel} in $t$ therefore yields $\theta \in C^1([0, T_{\max}); H^5_{\mathrm{even}}(\R))$, solving $\partial_t\theta + u\theta_x + \nu_2(-\Delta)^{\beta/2}\theta = 0$ classically on $\R \times [0, T_{\max})$ with $\theta(x, t) = -\int_x^\infty \upsilon(s, t)\,ds$ (as an improper integral, since $\theta(\cdot, t) \in C_0(\R)$).

  For the maximum and minimum principles, fix $T_1 \in (0, T_{\max})$ and $\eta > 0$: since $\theta$ lies in $C([0, T_1]; C_0^2(\R)) \cap C^1([0, T_1]; C_0(\R))$, any positive maximum of $\theta(x, t) - \eta t$ on $\R \times [0, T_1]$ is attained at some $(x_*, t_*)$; if $t_* > 0$, then $\partial_t\theta(x_*, t_*) \ge \eta > 0$, $\theta_x(x_*, t_*) = 0$, and $(-\Delta)^{\beta/2}\theta(x_*, t_*) \ge 0$ (cf.\ \cite{CordobaCordoba2004}), contradicting \eqref{eq:fhl}. Letting $\eta \to 0^+$ yields $\theta \le \norm{\theta_0}_{L^\infty}$; repeating for $-\theta(x, t) - \eta t$ yields $\theta \ge 0$ whenever $\theta_0 \ge 0$.

  Finally, defining $\theta^\varepsilon \in C([0, T_1]; H^7_{\mathrm{even}}(\R))$ by the same Duhamel formula with the semigroup $\exp\bigl(-r(\nu_2(-\Delta)^{\beta/2} - \varepsilon\partial_{xx})\bigr)$ and forcing $u^\varepsilon\upsilon^\varepsilon$ gives $\theta_x^\varepsilon = \upsilon^\varepsilon$ and the classical difference equation
  \[
    \partial_t(\theta^\varepsilon - \theta) + u^\varepsilon\partial_x(\theta^\varepsilon - \theta) + \nu_2(-\Delta)^{\beta/2}(\theta^\varepsilon - \theta)
    = -(u^\varepsilon - u)\upsilon + \varepsilon\upsilon_x^\varepsilon.
  \]
  Fix a smooth even cutoff $\psi_L(x) = \psi(x/L)$ as in Proposition~\ref{prop:energies}, test against $\psi_L^2(\theta^\varepsilon - \theta)$ on $[0, t] \subset [0, T_1]$, and integrate the transport term by parts:
  \[
    \int_{\R} \psi_L^2 u^\varepsilon\partial_x(\theta^\varepsilon - \theta)(\theta^\varepsilon - \theta)\,dx
    = -\frac{1}{2}\int_{\R} \bigl(\psi_L^2\Hilb(\omega^\varepsilon) + 2\psi_L\psi_L' u^\varepsilon\bigr)(\theta^\varepsilon - \theta)^2\,dx.
  \]
  As $L \to \infty$, we have $|\psi_L' u^\varepsilon| \lesssim L^{-1/2}\norm{\omega^\varepsilon}_{L^2}\mathbf{1}_{L \le |x| \le 2L} \to 0$ uniformly on $[0, T_1]$, while $\theta^\varepsilon - \theta \in C([0, T_1]; H^7(\R))$ and $\psi_L^2(\theta^\varepsilon - \theta) \to \theta^\varepsilon - \theta$ strongly in $L^2(\R)$ uniformly on $[0, T_1]$ (so the dissipation integral converges to $\norm{(-\Delta)^{\beta/4}(\theta^\varepsilon - \theta)}_{L^2}^2 \ge 0$). Sending $L \to \infty$ by dominated convergence and using
  \[
    \norm{(u^\varepsilon - u)\upsilon}_{L^2}
    \le \norm{\omega^\varepsilon - \omega}_{L^2}\norm{\langle x\rangle^{1/2}\upsilon}_{L^2}
    \le C_B\norm{\omega^\varepsilon - \omega}_{L^2}
  \]
  yields by Gr\"onwall and Part~(3) that $\sup_{t \in [0, T_1]}\norm{\theta^\varepsilon(t) - \theta(t)}_{L^2} \to 0$ as $\varepsilon \to 0^+$. Combining with $\norm{\partial_x(\theta^\varepsilon - \theta)}_{H^4} = \norm{\upsilon^\varepsilon - \upsilon}_{H^4} \to 0$ gives $\sup_{t \in [0, T_1]}\norm{\theta^\varepsilon(t) - \theta(t)}_{H^5(\R)} \to 0$.
\end{proof}

\bibliographystyle{plain}
\bibliography{references}

\end{document}